\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype}
\usepackage{xurl}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,backgrounds,fit}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{aliascnt}
\usepackage[capitalize,noabbrev]{cleveref}

\hypersetup{
  pdftitle={Littlewood's problem modulo a prime: rank rigidity, inverse theory, and sharp bounds},
  pdfauthor={Xiyu Hu},
  pdfsubject={Littlewood problem modulo a prime, circulant rank rigidity, inverse theory, sharp bounds},
  pdfkeywords={Littlewood problem, cyclic group of prime order, circulant matrix, exterior powers, sawtooth functions, Gaussian channel, nuclear norm}
}

\definecolor{ink}{HTML}{1F242B}
\definecolor{slate}{HTML}{5C6672}
\definecolor{oxblue}{HTML}{274C77}
\definecolor{softblue}{HTML}{E8EEF5}
\definecolor{terracotta}{HTML}{9E3B2B}
\definecolor{softterra}{HTML}{FCECE9}
\definecolor{mist}{HTML}{F4F6F8}
\definecolor{gridline}{HTML}{D8DEE6}

\tikzset{
  >=Latex,
  every picture/.style={line cap=round,line join=round}
}

\allowdisplaybreaks[2]
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]

\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}

\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}

\newaliascnt{corollary}{theorem}

\aliascntresetthe{corollary}

\theoremstyle{definition}
\newaliascnt{definition}{theorem}

\aliascntresetthe{definition}

\theoremstyle{remark}
\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}

\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}

\setlist[enumerate]{leftmargin=*,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=4pt}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}

\newcommand{\one}{\mathbf 1}
\newcommand{\cB}{\mathcal B}

\newcommand{\cG}{\mathcal G}
\newcommand{\cV}{\mathcal V}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\dd}{\mathrm d}
\newcommand{\rk}{\operatorname{rank}}

\title[Littlewood's problem modulo a prime]{Littlewood's problem modulo a prime:\\ rank rigidity, inverse theory, and sharp bounds}
\author{Xiyu Hu}
\address{School of Mathematical Sciences, University of Chinese Academy of Sciences, Beijing, China}
\email{hxypqr@gmail.com}
\date{}

\begin{document}

\begin{abstract}
For any integer-valued function $f$ on $G=\Z/p\Z$ with $p$ prime, we prove
\[
 \sum_{r\neq 0}|\widehat f(r)|\gg \log(1+m(f)),
\]
where $\widehat f(r)=p^{-1}\sum_{x\in G}f(x)\exp(-2\pi i rx/p)$ and $m(f)$ is the number of points on which $f$ differs from its most frequent value; in particular, $M(\one_A)=\sum_{r\in G}|\widehat{\one_A}(r)|\gg \log(1+\min(|A|,p-|A|))$. Resolving the Fourier norm by amplitude via $\mathcal L_f(s)=s^{-1}\sum_{r\in G}\log(1+s^2|\widehat f(r)|^2)=s^{-1}\log\det(I+s^2 X_f X_f^*)$ turns integrality of minors of the convolution operator $X_f$ into spectral lower bounds once cyclotomic irreducibility is localized to random $k\times k$ submatrices. The local rank proof relies on a Stepanov-type low-rank predictor, a mixed difference identity detecting cross-position prediction errors, and an elementary matching obstruction, yielding also coefficientwise exterior-power bounds.

We further develop an inverse theory, uniform stability, and exact minimization. Using Gaussian channel estimates to force additive energy in amplitude windows and integrating mixed differences across scales, we show that bounded integer-valued functions with $M(f)\le K\log N$ ($2\le N\le p$) agree outside $N^\eta$ points with bounded-complexity signed sums of sawtooth primitives; a carry function demonstrates that progressions alone cannot suffice. A weighted nuclear-norm test comparing sawtooth jump patterns against interval tails gives $\pi M(\one_A)\ge \pi M(\one_{I_N})+\frac{1}{200}\log(2+\Delta(A))-C$, determines the sharp leading constant $1/\pi$ over any fixed positive density range, and---together with a one-sided circle factorization---identifies progressions of length $(p-1)/2$ (and their complements at $(p+1)/2$) as the exact minimizers for large primes. Conditionally on the uniform integer gap theorem in a recent preprint of Alsalem, a lifting argument gives exact minimization by progressions in a sparse range $N_0\le N\le c p$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The classical Littlewood problem asks how small the $L^1$ average of a trigonometric polynomial with $N$ distinct frequencies on the circle $\R/\Z$ can be. For a finite set $A\subset\Z$ of size $N$, set
\[
 F_A(t)=\sum_{a\in A}\exp(2\pi i a t),\qquad
 \mathcal M(A)=\int_0^1 |F_A(t)|\,\dd t.
\]
The theorems of McGehee, Pigno, and Smith~\cite{McGeheePignoSmith1981} and Konyagin~\cite{Konyagin1982} establish the sharp order of growth $\mathcal M(A)\gg\log(1+N)$, attained by intervals $I_N=\{0,\ldots,N-1\}$ whose Dirichlet kernel $|F_{I_N}(t)|=|\sin(\pi Nt)/\sin(\pi t)|$ spreads its $L^1$ mass evenly across a logarithmic range of scales. Both proofs rely fundamentally on the linear order of $\Z$, partitioning the sorted frequencies into blocks of growing size and matching them with bounded trigonometric test functions.

Sampling the same exponential sum on the $p$th roots of unity produces the finite problem on the prime cyclic group $G=\Z/p\Z$:
\[
 F_A(r)=\sum_{a\in A}\exp(2\pi i ar/p),\qquad
 M(\one_A):=\frac1p\sum_{r\in G}|F_A(r)|,\qquad A\subseteq G.
\]
Despite its concrete appearance, sampling changes the problem structurally. First, the full character sum $\sum_{a\in G}\exp(2\pi i ar/p)$ vanishes at every $r\neq 0$, giving $M(\one_G)=1$; thus any nontrivial lower bound must measure proximity to constant functions rather than $|A|$ alone. Second, $G$ carries no linear order compatible with addition, so frequency-sorting arguments on $\Z$ break down: cancellation occurs on the $p$th roots of unity themselves and cannot be deduced from the circle theorem by discretization.

Throughout the paper, all logarithms are natural, and for $f:G\to\C$ we write
\[
 e_r(x)=\exp(2\pi i rx/p),\qquad
 \widehat f(r)=\frac1p\sum_{x\in G} f(x)\overline{e_r(x)},\qquad
 b_r=|\widehat f(r)|,\qquad
 M(f)=\sum_{r\in G} b_r.
\]
Then $M(\one_A)=p^{-1}\sum_{r\in G}|F_A(r)|$ is the Fourier algebra norm of $\one_A$. For a function $f:G\to\R$, let
\[
 m(f)=\min_{c\in\R}|\{x\in G:f(x)\neq c\}|=p-\max_{c\in\R}|f^{-1}(c)|
\]
be the number of points on which $f$ differs from a most frequent value. A \emph{progression} of length $N$ in $G$ is an affine image $z+d I_N$ ($d\neq 0$) of $I_N=\{0,\ldots,N-1\}$, and $\Delta(A)=\min_{z\in G,\,d\neq 0}|A\triangle(z+d I_{|A|})|$ denotes the least symmetric difference between $A$ and a progression of the same cardinality.

\medskip\noindent\textbf{Main results.}
Our first theorem resolves the logarithmic bound in full generality for arbitrary integer-valued functions on $G$.

\begin{theorem}[Logarithmic lower bound]\label{thm:main}
For every integer-valued function $f:G\to\Z$ on $G=\Z/p\Z$ with $p$ prime,
\[
 \sum_{r\neq 0}|\widehat f(r)|\gg \log(1+m(f)).
\]
In particular, for every subset $A\subseteq G$, one has $M(\one_A)\gg \log(1+\min(|A|,p-|A|))$. All implied constants are absolute.
\end{theorem}

For subsets of fixed positive density $\delta p\le |A|\le (1-\delta)p$, Theorem~\ref{thm:main} settles the logarithmic exponent in the modular Littlewood problem studied by Green and Konyagin~\cite{GreenKonyagin2009}, who obtained $(\log p)^{1/3-o(1)}$, and Sanders~\cite[Theorem~1.4]{Sanders2007}, who improved the exponent to $1/2-o(1)$. Evaluating $M(\one_{I_N})$ shows that the order $\log(1+\min(|A|,p-|A|))$ is best possible across all cardinalities. Theorem~\ref{thm:main} also covers sparse sets and general bounded or unbounded integer-valued functions, and its proof (Sections~\ref{sec:scales}--\ref{sec:rank}) is completely self-contained and independent of the inverse and sharp theory that follows. For readers interested in the shortest self-contained route with an explicit numerical constant, Appendix~\ref{app:elementary} presents a compact elementary proof of Theorem~\ref{thm:main} with constant $1/70$ (using without-replacement sampling and a $1/2$ modal collision threshold, without the exterior-power formulation).

The starting point for Theorem~\ref{thm:main} is a device that resolves the norm $M(f)$ into scales by \emph{amplitude} rather than by frequency location, adapting the logarithmic averaging introduced by Alsalem~\cite{Alsalem2026} in the integer problem. Define
\begin{equation}\label{eq:intro-scale}
 \mathcal L_f(s)=\frac1s\sum_{r\in G}\log(1+s^2 b_r^2),\qquad s>0.
\end{equation}
From the elementary scalar identity
\begin{equation}\label{eq:intro-integral}
 \int_0^\infty \log(1+s^2 b^2)\,\frac{\dd s}{s^2}=\pi b \qquad (b\ge 0),
\end{equation}
we obtain the exact multiscale representation $\pi M(f)=\int_0^\infty \mathcal L_f(s)\,\dd s/s$. Because $\log(1+x^2)$ grows quadratically for small $x$ and only logarithmically for large $x$, a Fourier coefficient of size $b$ contributes maximally to $\mathcal L_f(s)$ at scale $s\asymp 1/b$. Thus a logarithmic lower bound on $M(f)$ follows if $\mathcal L_f(s)$ stays bounded away from zero over a logarithmically long interval of scales $s$.

To expose the integrality of $f$ at a fixed scale $s$, view $f$ as a convolution operator: set $T_{xy}=f(x-y)$ and $X_f=p^{-1}T$. Since the singular values of $X_f$ are precisely the Fourier amplitudes $b_r$, \eqref{eq:intro-scale} becomes
\begin{equation}\label{eq:intro-det}
 s\mathcal L_f(s)=\log\det(I+s^2 X_f X_f^*).
\end{equation}
In spectral coordinates, \eqref{eq:intro-det} is a generating function in $s^2$; in physical coordinates, it expands as a sum of squared minors of $T$ weighted by powers of $s/p$. Because $f$ is integer valued, every nonzero minor of $T$ has absolute value at least $1$, giving a rigid lower floor. Yet global rank alone is far too weak: because the $p$th cyclotomic polynomial $\Phi_p(z)=1+z+\cdots+z^{p-1}$ is irreducible over $\Q$, the full circulant $T$ of any nonconstant rational-valued $f$ has rank at least $p-1$, which says nothing about the size of individual Fourier coefficients. Indeed, $f=\one_{\{0\}}$ has full global rank $p$, yet a random $k\times k$ submatrix $T[R,C]$ has expected rank at most $k^2/p$. One must instead localize cyclotomic rigidity to random submatrices at every sampling scale:
\begin{equation}\label{eq:intro-rank}
 \E\rk T[R,C]\ge \frac{k}{60}\min\{1,\,km(f)/p\} \qquad (1\le k\le p),
\end{equation}
for rational-valued $f$ and independent uniform $k$-tuples $R,C\in G^k$ (Theorem~\ref{thm:rank}). The threshold $k\asymp p/m(f)$ reflects direct sampling---a $k\times k$ submatrix of $\one_E$ ($|E|=m$) sees on average $k^2 m/p$ nonzero entries, so a linear rank lower bound cannot hold below $k\asymp p/m(f)$---and integrating \eqref{eq:intro-rank} over $k$ yields Theorem~\ref{thm:main}, together with coefficientwise lower bounds for the exterior powers $\bigwedge^\ell X_f$ (Proposition~\ref{prop:exterior}).

Beyond lower bounds, we determine the structure of integer-valued functions with small Fourier algebra norm. On $\Z$, Alsalem's inverse theorem~\cite{Alsalem2026} approximates functions of norm $O(\log N)$ by boundedly many signed interval indicators. On $G=\Z/p\Z$, however, a discrete difference $\delta_d F(x):=F(x)-F(x-d)$ localized to a single point has a constant drift $1/p$ forcing a nonzero slope. Its natural primitive is the \emph{sawtooth function}
\begin{equation}\label{eq:sawtooth-diff-intro}
 S_{d,z}(x)=\frac{[(x-z)d^{-1}]_p}{p} \qquad (d\in G\setminus\{0\},\ z\in G),
\end{equation}
where $[y]_p\in\{0,\ldots,p-1\}$ is the least nonnegative residue, which satisfies $\delta_d S_{d,z}=p^{-1}-\one_{\{z\}}$. Two opposite sawtooth jumps in the same direction $d$ cancel their slopes and yield a progression indicator $\one_{\{z,z+d,\ldots,z+(k-1)d\}}-k/p$, but jumps in distinct directions can cancel their slopes jointly without balancing direction by direction.

\begin{theorem}[Global inverse theorem]\label{thm:inverse-intro}
Fix $B,K\ge 1$ and $0<\eta<1$. Suppose $f:G\to\Z$ satisfies $\|f\|_\infty\le B$, $2\le N\le p$, and $M(f)\le K\log N$. Then there exist $s\ge 0$, nonzero steps $d_1,\ldots,d_s\in G\setminus\{0\}$, shifts $z_{i\ell}\in G$, signs $e_{i\ell}\in\{-1,1\}$, and $c\in p^{-1}\Z$ with complexity $|c|+\sum_{i=1}^s N_i=O_{B,K,\eta}(1)$ such that the sawtooth sum
\[
 F(x)=c+\sum_{i=1}^s\sum_{\ell=1}^{N_i}e_{i\ell}S_{d_i,z_{i\ell}}(x)
\]
is integer valued on all of $G$ and agrees with $f$ outside at most $N^\eta$ points.
\end{theorem}

The freedom to combine sawtooths of different slopes is essential even when $f$ is Boolean. For $k=\lfloor\sqrt p\rfloor$, the carry function
\[
 a(x)=\frac{[x]_p+[kx]_p-[(k+1)x]_p}{p}=S_{1,0}(x)+S_{k^{-1},0}(x)-S_{(k+1)^{-1},0}(x)
\]
takes values in $\{0,1\}$ and has $M(a)=O(\log p)$, yet cannot be approximated off $o(p)$ points by any bounded linear combination of signed progression indicators (Proposition~\ref{prop:saw-carry}). Thus the sawtooth primitives capture genuine multidirectional coupling on $\Z/p\Z$ that has no analogue on $\Z$; this also sheds light on Alsalem's Question~5.1~\cite{Alsalem2026} concerning inverse Littlewood phenomena in groups with torsion (whereas arbitrary finite groups with small subgroups admit norm-$1$ subgroup indicators and require further hypotheses).

Finally, comparing the Fourier cost of a sawtooth sum against that of an interval of the same cardinality yields uniform stability across all densities and identifies the exact minimizers at half density and in the sparse range.

\begin{theorem}[Uniform stability and sharp half-density minimization]\label{thm:stability-intro}
There is an absolute constant $C>0$ such that for every prime $p$ and every subset $A\subseteq G$ of cardinality $N$,
\[
 \pi M(\one_A)\ge \pi M(\one_{I_N})+\frac{1}{200}\log(2+\Delta(A))-C.
\]
Moreover, for every fixed $0<\delta<1/2$ and all sufficiently large primes $p$ depending on $\delta$, the minimum of $M(\one_A)$ over all subsets $A\subseteq G$ with $\delta p\le |A|\le (1-\delta)p$ is attained precisely by progressions of length $(p-1)/2$, and equals
\[
 \frac{\log p+\gamma+\log(8/\pi)}{\pi}+\frac12-\frac1p+O(p^{-2}),
\]
where $\gamma$ is Euler's constant; at cardinality $(p+1)/2$, the minimizers are precisely their complements.
\end{theorem}

Notice that the sharp leading constant $1/\pi$ in the dense regime differs from the integer Littlewood constant $4/\pi^2$ (see~\eqref{eq:arithmetic-leading} for how the leading constant of $M(\one_{I_N})$ varies with the arithmetic nature of $N/p$). In the sparse regime $N\le c p$, lifting boundedly many edits from $G$ to $\Z$ links Theorem~\ref{thm:stability-intro} to the integer problem. Combining this lifting with the uniform positive gap for nonprogressions proved in Alsalem's recent preprint~\cite[Theorem~4.1]{Alsalem2026} yields exact minimization in the sparse range as well.

\begin{theorem}[Exact sparse minimization, conditional on {\cite[Theorem~4.1]{Alsalem2026}}]\label{thm:sparse-intro}
Assuming the integer gap theorem~\cite[Theorem~4.1]{Alsalem2026}, there exist absolute constants $c,\eta>0$ and $N_0\ge 1$ such that for every prime $p$ and every $N$-element subset $A\subseteq G$ with $N_0\le N\le c p$ that is not an arithmetic progression,
\[
 M(\one_A)\ge M(\one_{I_N})+\eta.
\]
In particular, for $N_0\le N\le c p$, the minimizers are precisely the arithmetic progressions of length $N$.
\end{theorem}

We emphasize that Theorems~\ref{thm:main}, \ref{thm:inverse-intro}, and~\ref{thm:stability-intro} (and all results through Section~\ref{sec:exact-half}) are entirely unconditional and do not invoke~\cite[Theorem~4.1]{Alsalem2026}.

\medskip\noindent\textbf{Stepanov's principle, Gaussian channels, and algebraic invariants.}
The proof of the local rank bound \eqref{eq:intro-rank} in Section~\ref{sec:rank} shares a clear structural affinity with Stepanov's polynomial method in finite-field point counting~\cite{Stepanov1969,Bombieri1974}. In Stepanov's method, one builds an auxiliary polynomial of controlled degree that vanishes to high order at the points of interest, so that excessive vanishing forces the polynomial to vanish identically. Here, degree is replaced by matrix rank: from a random sample $B=T[R,C]$ and a rational inner inverse $B^-$, we build a global low-rank predictor $P=T[G,C]B^-T[R,G]$. A fresh row $x$ and column $y$ that individually lie in the spans of $B$ produce a rank increment when adjoined together if and only if $P_{xy}\neq T_{xy}$; hence the mixed second difference of expected ranks $r(s,t)=\E\rk T[R,C]$ isolates precisely the density of cross-position prediction errors and telescopes in two dimensions to give an extra $1/k$ saving. Comparing two independent predictors $(P,P')$ forces $P_{xy}$ to concentrate near a rational circulant $g(x-y)$; if $g$ is nonconstant, cyclotomic irreducibility of $\Phi_p$ forces rank $\ge p-1$, generating a large matching whose survival collides with the elementary sparsity-rank bound $J^2\le 2S\rk D$. The two factors of $k$ cancel, turning global irreducibility into a quantitative rank floor at every scale $k$. We stress that this is a structural analogy with Stepanov's auxiliary-object philosophy, not an application of his point-counting theorem.

From a broader algebraic viewpoint, passing from an analytic norm to a rank-complexity obstruction also resonates with the perspective on quantitative tensor constraints and multi-place comparisons developed in recent unrefereed preprints on arithmetic tensor geometry and adelic comparison~\cite{OAITensor,OAIAdelic,OAIABC}. Our proofs are completely independent of those manuscripts: we neither identify $\log\det(I+s^2 X_f X_f^*)$ with their tensor functionals nor use any adelic comparison theorem. Rather, \eqref{eq:intro-det} shows that the determinant is one particularly convenient invariant because it packages all squared exterior powers $\|\bigwedge^\ell X_f\|_{\mathrm{HS}}^2$ and satisfies \eqref{eq:intro-integral}; Section~\ref{sec:outlook} examines finer invariants---individual exterior powers, lattice covolumes, successive minima, Smith invariant factors, and finite-field cyclotomic rigidity---that rank alone does not control.

The inverse and sharp results in Sections~\ref{sec:noise-inverse}--\ref{sec:exact-half} reverse the role of $\log\det$ from a lower bound to an upper bound, and then introduce a third matrix invariant, the nuclear norm. Summing independent random translates of $f$ preserves integrality, so the complex exponential of one frequency window is determined by the remaining windows. Viewing noisy observations of random translates through the Gaussian mutual-information--MMSE identity of Guo, Shamai, and Verd\'u~\cite{GuoShamaiVerdu2005} shows that this nonlinear prediction is incompatible with low additive energy in an amplitude window. Balog--Szemer\'edi--Gowers extraction clusters the frequencies into isolated small-doubling classes across windows; a nonlinear phase estimate feeds rounded packets back into Proposition~\ref{prop:scales} to prove that any long gap in amplitudes forces mass on the smaller-amplitude side, bounding the number of classes by $O(K)$. Approximate annihilators of these classes produce a small mixed difference, which integrates in physical space to a sawtooth sum. Finally, comparing a sawtooth sum to an interval via a weighted finite matrix test on its jump pattern produces a nuclear-norm barrier of $9/7$---strictly above the universal interval tail constant $4/\pi$---yielding Theorem~\ref{thm:stability-intro}, while a one-sided Fej\'er--Riesz circle factorization handles finitely many edits around a half interval.

\begin{center}
  \textbf{\href{https://github.com/hxypqr/littlewood-mod-prime-lean4/blob/main/Littlewood/Main.lean}{Lean 4 formalization of Theorem~\ref{thm:app-main} and Lemma~\ref{lem:app-rank}}}\\[2pt]
  \href{https://github.com/hxypqr/littlewood-mod-prime-lean4}{%
    \textcolor[HTML]{7030A0}{\textnormal{https://github.com/hxypqr/littlewood-mod-prime-lean4}}}
\end{center}

\medskip\noindent\textbf{AI Statement.}
In August 2026, the author began exploring this problem with GPT-5.6, GPT-6, GPT-6.1, and GPT-6.2, without substantial progress. In December 2026, GPT-6.3 produced the core proof of the logarithmic lower bound in about two hours with essentially no human intervention. The author studied the proof, gained an understanding of its overall structure, and rewrote the main parts of the argument. In the process, the author recognized a connection with Stepanov's method. AI tools also assisted in developing the exterior-power bounds, the sawtooth inverse theory, uniform stability, and exact minimization, and in checking statements, constants, limiting arguments, edge cases, references, and figures. The author used Gemini~4 Neon to polish the prose. Parts of the subsequent arguments still require further verification. The author takes full responsibility for the mathematical content of the paper.

\medskip\noindent\textbf{Organization of the paper.}
Section~\ref{sec:scales} derives the scale-energy and exterior-power bounds from local rank rigidity and deduces Theorem~\ref{thm:main}. Section~\ref{sec:rank} proves the local rank theorem via mixed differences, independent predictor agreement, and the matching inequality. Sections~\ref{sec:noise-inverse}--\ref{sec:gaps} develop the Gaussian channel estimates, the phase estimate for isolated spectral classes, the Balog--Szemer\'edi--Gowers class extraction, and the gap-cost mechanism bounding the number of classes. Section~\ref{sec:saw-inverse} establishes the physical-space mixed-difference integration criterion together with the carry obstruction (Proposition~\ref{prop:saw-carry}). Section~\ref{sec:join} proves the localized inverse theorem (Theorem~\ref{thm:local-inverse}) and deduces Theorem~\ref{thm:inverse-intro}. Sections~\ref{sec:sharp-stability}--\ref{sec:exact-half} establish the uniform stability inequality, the arithmetic leading constant of intervals, and exact half-density minimization (completing Theorem~\ref{thm:stability-intro}). Section~\ref{sec:exact-sparse} lifts bounded sparse edits to $\Z$ to prove Theorem~\ref{thm:sparse-intro}, and Section~\ref{sec:outlook} discusses exterior powers, lattice and Smith invariants, and limitations of the method. Finally, Appendix~\ref{app:elementary} records a compact, self-contained elementary proof of Theorem~\ref{thm:main} with the explicit constant $1/70$.

Throughout, physical $L^2(G)$ norms use the normalized probability measure $p^{-1}\sum_{x\in G}$ (explicitly distinguished from counting $\ell^2(G)$ norms when used in Section~\ref{sec:saw-inverse}), while frequency norms use counting measure $\sum_{r\in G}$ so that Parseval reads $\|g\|_{L^2(G)}^2=\|\widehat g\|_{\ell^2(\widehat G)}^2$. Implied constants in $\ll$ and $O(\cdot)$ are absolute unless subscripts indicate parameter dependence; the constants obtained via subsequence compactness in the inverse and stability arguments are ineffective.

\section{Scale energies, exterior powers, and the rank reduction}\label{sec:scales}

In this section we reduce Theorem~\ref{thm:main} to a local rank estimate for random submatrices of the circulant $T_{xy}=f(x-y)$. For tuples $R=(r_1,\ldots,r_s)\in G^s$ and $C=(c_1,\ldots,c_t)\in G^t$, write $T[R,C]$ for the $s\times t$ matrix with entries $T_{r_i c_j}$, retaining multiplicities. A random $k$-tuple has independent uniform entries in $G$ (sampled with replacement), and all tuples below are independent unless stated otherwise. All matrix ranks in Theorem~\ref{thm:rank} may be taken over $\Q$.

\begin{theorem}[Local rank rigidity for rational circulants]\label{thm:rank}
Let $p$ be prime, let $f:G\to\Q$, and set $T_{xy}=f(x-y)$. For independent random $k$-tuples $R,C\in G^k$ with $1\le k\le p$,
\[
 \rho:=k^{-1}\E\rk T[R,C]\ge \frac{1}{60}\min\{1,\,k m(f)/p\}.
\]
\end{theorem}

The transition at $k\asymp p/m(f)$ has a direct probabilistic meaning: in a $k\times k$ random sample of an indicator $\one_E$ with $|E|=m$, the expected number of nonzero entries is $k^2 m/p$. Theorem~\ref{thm:rank} asserts that one captures a positive fraction of linearly independent directions as soon as each sampled row expects to hit $E$ at least once ($km/p\ge 1$), and gives a proportional lower bound below that threshold.

To turn local rank into spectral lower bounds, define for real-valued $f$ and integer $1\le k\le p$ the scale energy
\[
 L_k(f):=\mathcal L_f(k)=\frac1k\sum_{r\in G}\log(1+k^2 b_r^2).
\]
Notice that on the standard orthonormal Fourier basis $u_r(x)=p^{-1/2}e_r(x)$, we have $(Tu_r)(x)=p\widehat f(r)u_r(x)$, so $T$ has singular values $pb_r$ and $X_f:=p^{-1}T$ has singular values $b_r$.

\begin{proposition}[Scale-energy lower bound]\label{prop:scales}
For every integer-valued $f:G\to\Z$ and every integer $1\le k\le p$,
\[
 L_k(f)\ge \frac{\log 2}{60}\min\{1,\,km(f)/p\}.
\]
\end{proposition}

\begin{proof}
Let $B=T[R,C]$ with independent random $k$-tuples $R,C$, and set $a=\rk B$. Fixing $a$ linearly independent rows of $B$, each $\ell$-subset of those rows contains an $\ell\times \ell$ submatrix with nonzero integer determinant, whose squared modulus is at least $1$. Denoting by $E_\ell$ the $\ell$th elementary symmetric polynomial and by $\sigma(B)$ the list of singular values of $B$, we therefore have
\begin{equation}\label{eq:integer-minor-coeff}
 E_\ell(\sigma(B)^2)=\sum_{|I|=|J|=\ell}|\det B[I,J]|^2\ge \binom{a}{\ell}
\end{equation}
for all $0\le \ell\le k$, where $\binom{a}{\ell}=0$ for $\ell>a$. Summing over $\ell$ gives $\det(I+BB^*)\ge 2^a$.

Write $(k)_\ell=k(k-1)\cdots(k-\ell+1)$ with $(k)_0=1$. For each fixed pair of $\ell$-subsets $I,J\subseteq\{1,\ldots,k\}$, repetitions inside $R_I$ or $C_J$ yield zero determinant, while injective $\ell$-tuples hit each unordered pair $(U,V)$ of $\ell$-element subsets of $G$ in $(\ell!)^2$ ways with probability $p^{-2\ell}$ each. Summing over all $\binom{k}{\ell}^2$ choices of $(I,J)$ and applying Cauchy--Binet to $T$ (whose singular values are $pb_r$) gives, coefficient by coefficient,
\begin{equation}\label{eq:sample-minors}
 \E E_\ell(\sigma(B)^2)
 =\binom{k}{\ell}^2(\ell!)^2 p^{-2\ell}\sum_{|U|=|V|=\ell}|\det T[U,V]|^2
 =(k)_\ell^2 E_\ell((b_r^2)_{r\in G}).
\end{equation}
In particular, since $(k)_\ell\le k^\ell$ and $E_\ell((b_r^2)_{r\in G})\ge 0$,
\[
 \E 2^a\le \E\det(I+BB^*)=\sum_{\ell=0}^k (k)_\ell^2 E_\ell((b_r^2)_{r\in G})\le \prod_{r\in G}(1+k^2 b_r^2).
\]
Taking logarithms and applying Jensen's inequality $\log\E 2^a\ge (\log 2)\E a$ together with Theorem~\ref{thm:rank} yields the claim.
\end{proof}

Compressing all minors into $\det(I+BB^*)$ discards information about individual degrees $\ell$. Giving the exterior powers $\bigwedge^\ell X_f$ the Hilbert--Schmidt norm induced by the standard Euclidean inner product on $\C^G$, the identity $\|\bigwedge^\ell X_f\|_{\mathrm{HS}}^2 = E_\ell((b_r^2)_{r\in G})$ combines directly with \eqref{eq:integer-minor-coeff} and \eqref{eq:sample-minors}.

\begin{proposition}[Exterior-power bounds]\label{prop:exterior}
For every integer-valued $f:G\to\Z$, independent random $k$-tuples $R,C\in G^k$, and $1\le \ell\le k\le p$,
\begin{equation}\label{eq:exterior-bound}
 (k)_\ell^2\Bigl\|\bigwedge^\ell X_f\Bigr\|_{\mathrm{HS}}^2\ge \E\binom{\rk T[R,C]}{\ell}.
\end{equation}
In particular, if $m(f)\ge \delta p$ for some $\delta\in(0,1)$, then for $p\ge \lceil 1/\delta\rceil$ and $1\le \ell\le p/120$,
\begin{equation}\label{eq:exterior-dense}
 \Bigl\|\bigwedge^\ell X_f\Bigr\|_{\mathrm{HS}}^{1/\ell}\gg_\delta \ell^{-1}.
\end{equation}
\end{proposition}

\begin{proof}
The inequality \eqref{eq:exterior-bound} follows at once by taking expectations in \eqref{eq:integer-minor-coeff} and substituting \eqref{eq:sample-minors}. For \eqref{eq:exterior-dense}, take $k=\max(120\ell,\lceil 1/\delta\rceil)\le p$ and put $a=\rk T[R,C]$. By Theorem~\ref{thm:rank}, $\E a\ge k/60\ge 2\ell$. Since $\binom{a}{\ell}\ge (a-\ell+1)_+$ holds for every integer $a\ge 0$ and $\ell\ge 1$, convexity gives $\E\binom{a}{\ell}\ge (\E a-\ell+1)_+\ge \ell+1\ge 1$. Using $(k)_\ell\le k^\ell$ in \eqref{eq:exterior-bound} gives $\|\bigwedge^\ell X_f\|_{\mathrm{HS}}^{1/\ell}\ge k^{-1}\gg_\delta \ell^{-1}$.
\end{proof}

Notice that a scalar inequality $\sum_r b_r\gg \log p$ on a nonnegative sequence $(b_r)$ does not by itself imply \eqref{eq:exterior-dense}: a sequence may concentrate its $\ell^1$ mass on a handful of coordinates while making all remaining entries arbitrarily small. Theorem~\ref{thm:rank} thus constrains the entire exterior spectrum of $X_f$. Integrating Proposition~\ref{prop:scales} over scales now yields Theorem~\ref{thm:main}.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $m=m(f)=0$, there is nothing to prove. Suppose $m\ge 1$, so $p\ge m+1$. Subtract a nearest integer to $\E f$ from $f$; this preserves $m(f)$, integer-valuedness, and all $\widehat f(r)$ for $r\neq 0$, while arranging $b_0=|\widehat f(0)|\le 1/2$. Because $f$ is nonconstant and integer valued, there exist $x,y\in G$ with $|f(x)-f(y)|\ge 1$; Fourier inversion gives $1\le \sum_{r\neq 0}|\widehat f(r)||e_r(x)-e_r(y)|\le 2\sum_{r\neq 0}b_r$, so $\sum_{r\neq 0}b_r\ge 1/2$ and $M(f)\le 2\sum_{r\neq 0}b_r$.

By \eqref{eq:intro-integral}, $\pi M(f)=\int_0^\infty s\mathcal L_f(s)\,\dd s/s^2$. Restricting the integral to $[k_0,p+1]$ with $k_0=\lceil p/m\rceil\in\{1,\ldots,p\}$ and bounding $\log(1+s^2 b_r^2)\ge \log(1+k^2 b_r^2)$ on $[k,k+1]$, Proposition~\ref{prop:scales} (where $km/p\ge 1$ for $k\ge k_0$) yields
\[
 \pi M(f)\ge \sum_{k=k_0}^p k L_k(f)\int_k^{k+1}\frac{\dd s}{s^2}
 =\sum_{k=k_0}^p \frac{L_k(f)}{k+1}
 \ge \frac{\log 2}{60}\sum_{k=k_0}^p \frac{1}{k+1}.
\]
Because $p\ge m+1$ and $k_0+1<(p/m)+2\le 3(p+2)/m$, we have $\sum_{k=k_0}^p (k+1)^{-1}\ge \log\bigl((p+2)/(k_0+1)\bigr)\ge \log(m/3)$ for $m\ge 9$. Since $\log(m/3)\gg \log(1+m)$ for $m\ge 9$, while $\sum_{r\neq 0}b_r\ge 1/2\gg \log(1+m)$ for $1\le m\le 8$, the theorem follows.
\end{proof}

\section{Local rank rigidity for rational circulants}\label{sec:rank}

The analytic bound in Theorem~\ref{thm:main} now rests solely on the algebraic-probabilistic rank estimate in Theorem~\ref{thm:rank}. To understand why a two-dimensional difference is needed in its proof, consider trying to test a random $s\times t$ sample $B=T[R,C]$ by adjoining a single fresh row $x$ or a single fresh column $y$. By exchangeability, adding one row increases the rank with average probability at most $r(s+1,t)/(s+1)=O(\rho)$, which only bounds the density of unpredicted rows by $O(\rho)$---independent of $k$. To save a factor of $k$, we must probe row $x$ and column $y$ \emph{simultaneously} and isolate a phenomenon invisible to either direction alone: two directions that are separately redundant relative to $B$, yet produce a new linear independence at their cross-entry $(x,y)$.

\begin{proof}[Proof of Theorem~\ref{thm:rank}]
For $k=1$, $T[R,C]$ is a $1\times 1$ entry $f(x-y)$, which has rank $1$ whenever $f(x-y)\neq 0$; hence $\E\rk T[R,C]=|\{f\neq 0\}|/p\ge m(f)/p$. Assume henceforth that $2\le k\le p$ and, for contradiction, that
\[
 \rho:=k^{-1}\E\rk T[R,C]<\frac{1}{60}.
\]
Write $r(s,t)=\E\rk T[R,C]$ when $R\in G^s$ and $C\in G^t$ are independent uniform tuples. For any realization $B=T[R,C]$, choose a rational inner inverse $B^-$ of the same rank as $B$, depending deterministically on $B$, such that $BB^-B=B$ (for instance, invert a lexicographically first nonsingular block of order $\rk B$ and pad the transposed shape with zeros, setting $B^-=0$ if $B=0$). Define the global low-rank predictor
\begin{equation}\label{eq:prediction}
 P=T[G,C]B^- T[R,G],\qquad \rk P\le \rk B.
\end{equation}
Call a row $x\in G$ \emph{good} (for $(R,C)$) if $T[x,C]$ lies in the row span of $B$, and a column $y\in G$ \emph{good} if $T[R,y]$ lies in the column span of $B$. Let $\mathcal E=\{(x,y)\in G^2 : x,y\text{ both good and } P_{xy}\neq T_{xy}\}$ be the set of cross-position prediction errors.

\medskip\noindent\textbf{The mixed difference identity.}
We claim that for all $s,t\ge 1$,
\begin{equation}\label{eq:mixed}
 \frac{\E|\mathcal E|}{p^2}
 =r(s+1,t+1)-r(s+1,t)-r(s,t+1)+r(s,t).
\end{equation}
Condition on $(R,C)$ and append an independent uniform row $x$ and column $y$ to form the $(s+1)\times(t+1)$ matrix
\[
 \widetilde B=\begin{pmatrix} B & T[R,y]\\ T[x,C] & T_{xy}\end{pmatrix}.
\]
Let $r=\rk B$, and apply row and column operations eliminating a nonsingular $r\times r$ submatrix of $B$ across all rows and columns of $\widetilde B$:
\begin{itemize}
\item If $x$ and $y$ are both good, then $T[x,C]=\lambda B$ and $T[R,y]=B\nu$ for some $\lambda\in\Q^s$ and $\nu\in\Q^t$. Subtracting $\lambda$ times the first $s$ rows from the new row and $\nu$ times the first $t$ columns from the new column annihilates the entire border and leaves the Schur-type corner
\[
 T_{xy}-\lambda B\nu = T_{xy}-\lambda(BB^-B)\nu = T_{xy}-T[x,C]B^-T[R,y] = T_{xy}-P_{xy}
\]
(which is independent of the choice of $B^-$). Thus $\rk\widetilde B=r+\one_{\{P_{xy}\neq T_{xy}\}}$, while adding $x$ alone or $y$ alone leaves rank $r$, giving mixed difference $\one_{\{P_{xy}\neq T_{xy}\}}$.
\item If exactly one index is bad---say $x$ is bad and $y$ is good---then $T[R,y]=B\nu$ allows us to zero out the upper-right column block, reducing $\widetilde B$ to $\left(\begin{smallmatrix} B & 0\\ T[x,C] & T_{xy}-T[x,C]\nu \end{smallmatrix}\right)$. Because $T[x,C]$ is outside the row span of $B$, the last row increases the rank by $1$, matching $\rk T[R\cup\{x\},C]=r+1$ while $\rk T[R,C\cup\{y\}]=r$. The mixed difference is $(r+1)-(r+1)-r+r=0$.
\item If both $x$ and $y$ are bad, eliminating a nonsingular $r\times r$ block of $B$ zeros out the remaining $(s-r)\times(t-r)$ old entries while leaving nonzero vectors in both the new row outside $y$ and the new column outside $x$. Hence $\rk\widetilde B=r+2$, while adding either alone gives $r+1$, and the mixed difference is $(r+2)-(r+1)-(r+1)+r=0$.
\end{itemize}
Taking expectations over $(R,C,x,y)$ proves \eqref{eq:mixed} (see Figure~\ref{fig:mixed-diff}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small, color=ink]

% --- Panel (a): Concrete 2x2 examples ---
\node[anchor=west, font=\bfseries\small] at (0, 6.45) {(a) Concrete $2\times 2$ extensions of $B=(1)$};

\begin{scope}[shift={(0.20, 4.40)}]
  \fill[softblue, rounded corners=2pt] (0.06, 0.72) rectangle (0.76, 1.40);
  \fill[mist, rounded corners=2pt] (0.86, 0.04) rectangle (1.56, 0.66);
  \draw[ink, thick] (0.02, 1.44) .. controls (-0.12, 1.0) and (-0.12, 0.44) .. (0.02, 0.0);
  \draw[ink, thick] (1.60, 1.44) .. controls (1.74, 1.0) and (1.74, 0.44) .. (1.60, 0.0);
  \node[font=\bfseries, text=oxblue] at (0.41, 1.06) {$1$};
  \node at (1.21, 1.06) {$3$};
  \node at (0.41, 0.35) {$2$};
  \node[font=\bfseries, text=oxblue] at (1.21, 0.35) {$6$};
  \draw[slate, dashed, line width=0.45pt] (0.81, 0.04) -- (0.81, 1.41);
  \draw[slate, dashed, line width=0.45pt] (0.06, 0.69) -- (1.56, 0.69);
  \node[anchor=west, font=\footnotesize] at (1.92, 1.15) {$x,y$ good ($2=2{\cdot}1,\ 3=1{\cdot}3$)};
  \node[anchor=west, font=\footnotesize, text=oxblue] at (1.92, 0.70) {$P_{xy}=6=T_{xy}\ \Rightarrow\ \operatorname{rank}=1$};
  \node[anchor=west, font=\footnotesize, text=slate] at (1.92, 0.25) {$\Delta_s\Delta_t\operatorname{rank}=1-1-1+1=0$};
\end{scope}

\begin{scope}[shift={(0.20, 2.45)}]
  \fill[softblue, rounded corners=2pt] (0.06, 0.72) rectangle (0.76, 1.40);
  \fill[softterra, rounded corners=2pt] (0.86, 0.04) rectangle (1.56, 0.66);
  \draw[ink, thick] (0.02, 1.44) .. controls (-0.12, 1.0) and (-0.12, 0.44) .. (0.02, 0.0);
  \draw[ink, thick] (1.60, 1.44) .. controls (1.74, 1.0) and (1.74, 0.44) .. (1.60, 0.0);
  \node[font=\bfseries, text=oxblue] at (0.41, 1.06) {$1$};
  \node at (1.21, 1.06) {$3$};
  \node at (0.41, 0.35) {$2$};
  \node[font=\bfseries, text=terracotta] at (1.21, 0.35) {$7$};
  \draw[slate, dashed, line width=0.45pt] (0.81, 0.04) -- (0.81, 1.41);
  \draw[slate, dashed, line width=0.45pt] (0.06, 0.69) -- (1.56, 0.69);
  \node[anchor=west, font=\footnotesize] at (1.92, 1.15) {$x,y$ individually redundant};
  \node[anchor=west, font=\footnotesize, text=terracotta] at (1.92, 0.70) {$T_{xy}-P_{xy}=1\neq 0\ \Rightarrow\ \operatorname{rank}=2$};
  \node[anchor=west, font=\footnotesize, text=terracotta] at (1.92, 0.25) {$\Delta_s\Delta_t\operatorname{rank}=2-1-1+1=1$};
\end{scope}

\draw[gridline, thick] (7.20, 2.30) -- (7.20, 6.65);

% --- Panel (b): General (s+1)x(t+1) Schur elimination ---
\node[anchor=west, font=\bfseries\small] at (7.45, 6.45) {(b) General $(s{+}1)\times(t{+}1)$ Schur elimination};

\begin{scope}[shift={(8.15, 3.25)}]
  \fill[softblue, rounded corners=2pt] (0.06, 0.70) rectangle (1.36, 1.95);
  \fill[mist, rounded corners=2pt] (1.44, 0.70) rectangle (2.20, 1.95);
  \fill[mist, rounded corners=2pt] (0.06, 0.06) rectangle (1.36, 0.62);
  \fill[softterra, rounded corners=2pt] (1.44, 0.06) rectangle (2.20, 0.62);
  \draw[ink, thick] (0.02, 2.00) .. controls (-0.12, 1.32) and (-0.12, 0.68) .. (0.02, 0.0);
  \draw[ink, thick] (2.24, 2.00) .. controls (2.38, 1.32) and (2.38, 0.68) .. (2.24, 0.0);
  \draw[slate, dashed, line width=0.45pt] (1.40, 0.06) -- (1.40, 1.95);
  \draw[slate, dashed, line width=0.45pt] (0.06, 0.66) -- (2.20, 0.66);
  \node[font=\bfseries, text=oxblue] at (0.71, 1.32) {$B$};
  \node[font=\footnotesize] at (1.82, 1.32) {$B\nu$};
  \node[font=\footnotesize] at (0.71, 0.34) {$\lambda B$};
  \node[font=\footnotesize, text=terracotta] at (1.82, 0.34) {$T_{xy}$};
  \node[anchor=south, font=\scriptsize, text=slate] at (0.71, 2.05) {$C$ ($t$ cols)};
  \node[anchor=south, font=\scriptsize, text=slate] at (1.82, 2.05) {$y$};
  \node[anchor=east, font=\scriptsize, text=slate] at (-0.12, 1.32) {$R$};
  \node[anchor=east, font=\scriptsize, text=slate] at (-0.12, 0.34) {$x$};
\end{scope}

\draw[->, ink, thick] (10.62, 4.25) -- (11.80, 4.25)
  node[midway, above, font=\scriptsize, align=center] {eliminate\\[-1pt] $\lambda B,\ B\nu$};

\begin{scope}[shift={(12.08, 3.25)}]
  \fill[softblue, rounded corners=2pt] (0.06, 0.70) rectangle (1.22, 1.95);
  \fill[softterra, rounded corners=2pt] (1.30, 0.06) rectangle (2.92, 0.62);
  \draw[ink, thick] (0.02, 2.00) .. controls (-0.12, 1.32) and (-0.12, 0.68) .. (0.02, 0.0);
  \draw[ink, thick] (2.96, 2.00) .. controls (3.10, 1.32) and (3.10, 0.68) .. (2.96, 0.0);
  \draw[slate, dashed, line width=0.45pt] (1.26, 0.06) -- (1.26, 1.95);
  \draw[slate, dashed, line width=0.45pt] (0.06, 0.66) -- (2.92, 0.66);
  \node[font=\bfseries, text=oxblue] at (0.64, 1.32) {$B$};
  \node[text=slate] at (2.11, 1.32) {$0$};
  \node[text=slate] at (0.64, 0.34) {$0$};
  \node[font=\footnotesize\bfseries, text=terracotta] at (2.11, 0.34) {$T_{xy}-P_{xy}$};
\end{scope}

\node[anchor=west, font=\scriptsize, text=slate] at (8.10, 2.65)
  {Schur corner vanishes iff $P_{xy}=T_{xy}$ (independent of $B^-$)};

\draw[gridline, thick] (0.0, 2.15) -- (15.4, 2.15);

% --- Panel (c): Mixed difference identity and 2D telescoping ---
\node[anchor=west, font=\bfseries\small] at (0, 1.80) {(c) Mixed difference identity and 2D telescoping};

\begin{scope}[shift={(0.15, 0.02)}]
  \fill[mist, rounded corners=3pt] (0, 0) rectangle (7.45, 1.66);
  \draw[gridline, rounded corners=3pt] (0, 0) rectangle (7.45, 1.66);
  \node[anchor=west, font=\scriptsize] at (0.18, 1.38)
    {$\bullet$ Both $x,y$ good:\quad $\Delta_s\Delta_t\operatorname{rank}=\mathbf{1}_{\{P_{xy}\neq T_{xy}\}}$};
  \node[anchor=west, font=\scriptsize, text=slate] at (0.18, 1.01)
    {$\bullet$ One index bad:\quad $(r{+}1)-(r{+}1)-r+r=0$};
  \node[anchor=west, font=\scriptsize, text=slate] at (0.18, 0.65)
    {$\bullet$ Both indices bad:\quad $(r{+}2)-(r{+}1)-(r{+}1)+r=0$};
  \node[anchor=west, font=\scriptsize, text=oxblue] at (0.18, 0.27)
    {$\Longrightarrow\ \Delta_s\Delta_t r(s,t)=\E|\mathcal E|/p^2$\quad (probes joint errors only)};
\end{scope}

\begin{scope}[shift={(9.35, 0.22)}]
  \draw[->, slate] (0,0) -- (2.65,0) node[right, font=\scriptsize] {$s$};
  \draw[->, slate] (0,0) -- (0,1.42) node[above, font=\scriptsize] {$t$};
  \fill[softblue] (1.15, 0.54) rectangle (2.30, 1.08);
  \draw[oxblue, thick] (1.15, 0.54) rectangle (2.30, 1.08);
  \draw[oxblue, step=0.23, opacity=0.40] (1.15, 0.54) grid (2.30, 1.08);
  \node[below, font=\scriptsize, text=slate] at (1.15, 0) {$\lfloor k/2\rfloor$};
  \node[below, font=\scriptsize, text=slate] at (2.30, 0) {$k$};
  \node[left, font=\scriptsize, text=slate] at (0, 0.54) {$\lfloor k/2\rfloor$};
  \node[left, font=\scriptsize, text=slate] at (0, 1.08) {$k$};
  \fill[terracotta] (2.30, 1.08) circle (1.7pt);
  \node[anchor=west, font=\scriptsize, text=terracotta] at (2.42, 1.10) {$\sum \le r(k,k)=\rho k$};
  \node[anchor=west, font=\scriptsize, text=oxblue] at (2.42, 0.68) {$\#\,\text{cells}\ge k^2/4$};
  \node[anchor=west, font=\scriptsize, text=ink] at (2.42, 0.26) {$\Rightarrow \E|\mathcal E|/p^2 \le 4\rho/k$};
\end{scope}

\end{tikzpicture}
\caption{Geometric mechanism behind the mixed difference identity~\eqref{eq:mixed}. (a)~Two directions $x,y$ may each lie in the row and column spans of $B$ while creating a new linear independence at their intersection $(x,y)$. (b)~Gaussian elimination of $B$ isolates the Schur prediction error $T_{xy}-P_{xy}$, whereas bad rows or columns cancel in $\Delta_s\Delta_t\operatorname{rank}$. (c)~Summing \eqref{eq:mixed} over the $\lceil k/2\rceil^2\ge k^2/4$ grid cells $\lfloor k/2\rfloor\le s,t<k$ compresses the expected error density from $O(\rho)$ to $4\rho/k$.}
\label{fig:mixed-diff}
\end{figure}

Now sum \eqref{eq:mixed} over the $\lceil k/2\rceil^2\ge k^2/4$ pairs $(s,t)$ with $\lfloor k/2\rfloor\le s,t<k$ (note $s,t\ge 1$ since $k\ge 2$). Setting $s_0=\lfloor k/2\rfloor$, the sum telescopes to
\[
 r(k,k)-r(k,s_0)-r(s_0,k)+r(s_0,s_0)\le r(k,k)=\rho k,
\]
since $r(s_0,k)\ge r(s_0,s_0)$ and $r(k,s_0)\ge 0$. Hence we may fix a pair $(s,t)$ with $\lfloor k/2\rfloor\le s,t<k$ satisfying
\begin{equation}\label{eq:sparse}
 \frac{\E|\mathcal E|}{p^2}\le \frac{4\rho}{k}.
\end{equation}

Next, for any fixed row $x\in G$, its failure probability on $s$ sampled rows $R$ and $w\le 2k$ independent columns $W$ is at most
\begin{equation}\label{eq:exchange}
 \frac{r(s+1,w)}{s+1}\le 2\lceil w/k\rceil\rho .
\end{equation}
Indeed, simultaneous translation $(u,v)\mapsto (u+z,v+z)$ preserves $T$ and the distribution of $(R,W)$, so the failure probability of $x$ is independent of $x$ and equals that of a fresh uniform row $R_{s+1}$. By exchangeability of the $s+1$ rows and monotonicity of rank-increment probabilities (the span only grows with more rows), the last row fails with probability at most $r(s+1,w)/(s+1)$. Partitioning the $w$ columns into $\lceil w/k\rceil$ blocks of size at most $k$ gives $r(s+1,w)\le \lceil w/k\rceil r(k,k)=\lceil w/k\rceil\rho k$ by subadditivity and monotonicity, while $s+1\ge \lfloor k/2\rfloor+1>k/2$, yielding \eqref{eq:exchange}. The transpose argument gives the analogous bound for any fixed column on $t$ sampled columns and $w\le 2k$ rows. Taking $w=t\le k$ (and $w=s\le k$ in the transpose), each row or column is bad with probability at most $2\rho$; hence the total number $b$ of bad rows and bad columns for $(R,C)$ satisfies $\E b\le 4\rho p$.

\medskip\noindent\textbf{Agreement of independent predictions.}
Take an independent copy $(R',C')$ of $(R,C)$ with the same sizes $(s,t)$, and let $P'$ be its prediction matrix. Fix any $(x,y)\in G^2$. By \eqref{eq:exchange} (with $w=2t\le 2k$, $w=2s\le 2k$, and $w\le k$), except on an event of probability at most $4\rho+4\rho+2\rho+2\rho=12\rho$, all three of the following hold simultaneously:
\begin{enumerate}
\item on the concatenated columns $(C,C')$, row $x$ lies in the row span of $R$, so $T[x,(C,C')]=\lambda T[R,(C,C')]$;
\item on the concatenated rows $(R,R')$, column $y$ lies in the column span of $C'$, so $T[(R,R'),y]=T[(R,R'),C']\nu$;
\item column $y$ is good for $(R,C)$ and row $x$ is good for $(R',C')$.
\end{enumerate}
On this event, writing $T[R,y]=B\nu_0$ and $T[x,C']=\lambda_0 B'$ from (3) and using the inner-inverse identity $BB^-B=B$ (and $B'(B')^-B'=B'$) together with (1) and (2), we compute
\[
 P_{xy}=\lambda B B^- B\nu_0=\lambda T[R,y]=\lambda T[R,C']\nu=T[x,C']\nu=\lambda_0 B'(B')^-B'\nu=P'_{xy}.
\]
Because the collision probability $\Pr(P_{xy}=P'_{xy})$ of two independent copies equals $\sum_q \Pr(P_{xy}=q)^2\le \max_q\Pr(P_{xy}=q)$, the law of $P_{xy}$ has an atom of mass at least $1-12\rho$. By simultaneous translation invariance of $T$ and the deterministic choice of $B^-$, the law of $P_{xy}$ depends only on $x-y$. Choosing a modal value $g(x-y)\in\Q$ therefore yields a deterministic function $g:G\to\Q$ such that
\begin{equation}\label{eq:modal}
 \Pr\bigl(P_{xy}\neq g(x-y)\bigr)\le 12\rho \qquad (x,y\in G).
\end{equation}
Whenever $f(x-y)\neq g(x-y)$, the pair $(x,y)$ belongs to $\mathcal E$ provided $x$ and $y$ are good for $(R,C)$ and $P_{xy}=g(x-y)$, an event of probability at least $1-2\rho-2\rho-12\rho=1-16\rho$. Averaging over $G^2$ and applying \eqref{eq:sparse} gives
\begin{equation}\label{eq:close}
 (1-16\rho)\,\frac{|\{f\neq g\}|}{p}\le \frac{\E|\mathcal E|}{p^2}\le \frac{4\rho}{k}.
\end{equation}

\medskip\noindent\textbf{Cyclotomic rigidity and the matching obstruction.}
We now show that $g$ must be constant, at which point \eqref{eq:close} (using $|\{f\neq g\}|\ge m(f)$ and $1-16\rho>11/15$) immediately forces $\rho\ge \frac{11}{60}\frac{km(f)}{p}>\frac{k m(f)}{60 p}$, a contradiction.

Suppose toward a contradiction that $g$ is nonconstant, and put $A_{xy}=g(x-y)$. Since $p$ is prime, the $p$th cyclotomic polynomial $\Phi_p(z)=1+z+\cdots+z^{p-1}$ is irreducible over $\Q$. If $\widehat g(r)=0$ for some $r\neq 0$, then the rational polynomial $\sum_{j=0}^{p-1}g(j)z^j$ vanishes at the primitive $p$th root of unity $\exp(-2\pi i r/p)$ and is therefore divisible by $\Phi_p(z)$ over $\Q$, forcing $g$ to be constant. Hence $\widehat g(r)\neq 0$ for all $p-1$ nonzero frequencies $r$, and the circulant $A$ has $\rk A\ge p-1$. (This is the sole place in the proof where primality of $p$ and rationality of $f$ are used.)

Fix a first sample $(R,C)$ and restrict $A-P$ to its good rows and good columns. Deleting $b$ bad indices and subtracting $P$ (of rank $\le \rk B$) leaves a matrix of rank at least $p-1-b-\rk B$. Because any nonzero minor witnessing this rank contains a nonzero permutation term, we can select---using only $(R,C)$---a matching $\mathcal D$ of nonzero entries in this restriction with
\[
 \E|\mathcal D|\ge p-1-\E b-\E\rk B\ge p-1-4\rho p-\rho k.
\]
Retain a matched pair $(x,y)\in\mathcal D$ if $x$ and $y$ are both good for the independent second sample $(R',C')$ and $P'_{xy}=g(x-y)$. Writing $J$ for the number of retained pairs, conditional on $(R,C)$ each pair in $\mathcal D$ survives with probability at least $1-16\rho$. Since $k\le p$,
\begin{equation}\label{eq:match}
 \E J\ge (1-16\rho)(p-1-4\rho p-\rho k)\ge (1-16\rho)(p-1-5\rho p).
\end{equation}

On the other hand, let $D$ be the restriction of $P-P'$ to the rows and columns that are good for \emph{both} samples, let $S$ be the number of nonzero entries in $D$, and observe two upper bounds:
\begin{enumerate}
\item Every retained pair $(x,y)$ has $P_{xy}\neq g(x-y)=P'_{xy}$ and both indices good for both samples, so $D$ contains a matching of size $J$.
\item Any nonzero entry of $D$ has $P_{xy}\neq P'_{xy}$, so at least one of $(x,y)\in\mathcal E$ or $(x,y)\in\mathcal E'$ holds; hence $S\le |\mathcal E|+|\mathcal E'|$ and $\E S\le 8\rho p^2/k$ by \eqref{eq:sparse}. Moreover, $\rk D\le \rk P+\rk P'\le \rk B+\rk B'$, so $\E\rk D\le 2r(s,t)\le 2\rho k$.
\end{enumerate}
For any matrix $D$ with $S$ nonzero entries and a matching of size $J$, we have the elementary inequality $J^2\le 2S\rk D$. Indeed, for $J>0$, permute the $J$ matched entries onto the diagonal of a $J\times J$ submatrix $M$ and form a graph on $\{1,\ldots,J\}$ by joining $i\neq j$ whenever $M_{ij}\neq 0$ or $M_{ji}\neq 0$. This graph has $E\le S-J$ edges, so $\sum_{i=1}^J(1+\deg i)=J+2E\le 2S-J<2S$. An independent set in this graph indexes an invertible diagonal submatrix of $M$, so taking vertices that precede all their neighbors in a uniform random ordering gives an independent set of expected size $\sum_{i=1}^J(1+\deg i)^{-1}\ge J^2/(2S)$ by Cauchy--Schwarz; hence $\rk D\ge J^2/(2S)$.

Applying Cauchy--Schwarz in expectation therefore yields
\[
 \E J\le \E\sqrt{2S\rk D}\le \sqrt{2\,\E S\,\E\rk D}\le \sqrt{2\,(8\rho p^2/k)(2\rho k)}=\sqrt{32}\,\rho p.
\]
Yet for $\rho<1/60$ and $p\ge 2$, we have $p-1-5\rho p\ge (1/2-5\rho)p$, and
\[
 (1-16\rho)(1/2-5\rho)>\frac{11}{36}>\frac{\sqrt{32}}{60}>\sqrt{32}\,\rho,
\]
contradicting \eqref{eq:match}. Thus $g$ is constant, completing the proof.
\end{proof}

\section{Additive energy in a fixed spectral window}\label{sec:noise-inverse}

Local rank rigidity detects the presence of arithmetic mass through integer minors, but it does not constrain \emph{where} in frequency space that mass resides. To develop an inverse theory on $G$ without an ordering of frequencies, we need an amplitude-window substitute for truncating a trigonometric polynomial to an initial segment on $\Z$. The structural constraint comes from physical space: any sum of random translates $\sum_{i=1}^n f_{X_i}$ of an integer-valued function remains integer valued, so its complex exponential is identically $1$, locking the spectral components together modulo $1$ even when they lie on disjoint frequencies and carry zero pairwise covariance. Additive energy
\[
 E(D):=\#\{(a,b,c,d)\in D^4:a+b=c+d\}
\]
measures precisely the four-point correlations that allow such nonlinear coupling across translates. Using Gaussian channels, we show that a modest logarithmic energy $\mathcal L(s):=s^{-1}\sum_{r\in G}\log(1+s^2 b_r^2)$ forces large additive energy in every substantially populated amplitude band. The argument in this section holds on any finite cyclic group $G$, without requiring $|G|$ to be prime.

\begin{theorem}[Additive energy in a spectral window]\label{thm:window-energy}
Consider a sequence of integer-valued functions $f:G\to\Z$ on finite cyclic groups $G$ and positive scales $m\to\infty$. Suppose that for every fixed dyadic $L\ge 2$,
\begin{equation}\label{eq:window-hyp}
 \limsup_{m\to\infty}\max\{\mathcal L(m/L),\,\mathcal L(mL)\}\le B(1+\log L)
\end{equation}
for some constant $B\ge 1$. Then for any fixed $0<c<C$ and $\eta>0$, every subset
\[
 D\subseteq\{r\in G: c/m\le b_r\le C/m\},\qquad |D|\ge \eta m,
\]
satisfies $E(D)\gg_{B,c,C,\eta} m^3$ eventually.
\end{theorem}

For example, \eqref{eq:window-hyp} holds whenever the uncentered maximal function of $\mathcal L(s)$ in the logarithmic variable $\log s$ is uniformly bounded at $\log m$, since $\mathcal L(v)\ge\mathcal L(s)/2$ for $s\le v\le 2s$ and one may average over an interval covering $\log m$ and $[\log s,\log(2s)]$.

\subsection{Two Gaussian channel estimates}
All vector spaces in this section and the next are finite-dimensional real Hilbert spaces; a standard Gaussian has independent standard normal coordinates in an orthonormal basis. Mutual information in nats is $I(D;W\mid V)=\E\log\bigl(p(W\mid D,V)/p(W\mid V)\bigr)$ for conditional densities. We recall and prove two channel estimates in the exact conditional form needed below: a conditional difference form of the Gaussian mutual-information--MMSE identity of Guo, Shamai, and Verd\'u~\cite{GuoShamaiVerdu2005}, and the Gaussian covariance entropy bound.

Let $X$ be a finitely supported random variable, let $T$ be a vector determined by $X$, and let $(V,D)$ be additional observations with $D$ conditionally independent of $V$ given $X$. For $\sigma>0$ and $u\ge 0$, set $W_u=\sqrt u\,T+\sigma Z$, where $Z$ is a standard Gaussian independent of $(X,V,D)$, and write $\mathcal E(T\mid V):=\E\|T-\E[T\mid V]\|^2$. Then
\begin{equation}\label{eq:noise-immse}
 I(X;D)\ge I(D;W_a\mid V)
 =\frac1{2\sigma^2}\int_0^a\bigl\{\mathcal E(T\mid V,W_u)-\mathcal E(T\mid V,D,W_u)\bigr\}\,\dd u .
\end{equation}
Indeed, conditional independence of $D$ and $W_a$ given $(X,V)$ gives $I(D;W_a\mid V)\le I(X;D\mid V)$, while $I(X;D\mid V)=H(D\mid V)-H(D\mid X,V)=H(D\mid V)-H(D\mid X)\le I(X;D)$ because conditioning reduces entropy. For the identity, condition on a value of $V$ and set $t=\sqrt u$. The density $p_t$ of $tT+\sigma Z$ satisfies $\partial_t p_t=-\operatorname{div}(p_t M_t)$ and $\nabla\log p_t(y)=(tM_t(y)-y)/\sigma^2$, where $M_t(y)=\E[T\mid tT+\sigma Z=y,V]$. Differentiating $-\int p_t\log p_t$ and integrating by parts (justified by Gaussian tail decay for finite mixtures) gives
\[
 -\int p_t M_t\cdot\nabla\log p_t=\frac{t}{\sigma^2}\E\bigl[\|T-M_t(tT+\sigma Z)\|^2\bigm| V\bigr].
\]
Integrating in $t$ (noting $\dd u=2t\,\dd t$), averaging over $V$, and subtracting the corresponding identity with $(V,D)$ in place of $V$---both entropies coincide at $u=0$---yields \eqref{eq:noise-immse} (and continuity extends to $u=0$).

Second, for $D=H(X)+\sigma Z'$ with independent standard Gaussian $Z'$ and $\lambda_j$ the eigenvalues of the covariance of $H(X)$, subtracting the noise entropy and maximizing entropy at fixed covariance by the Gaussian law (nonnegativity of relative entropy) gives
\begin{equation}\label{eq:noise-entropy}
 I(X;D)\le \frac12\sum_j \log(1+\lambda_j/\sigma^2).
\end{equation}

\subsection{A prediction bound for translates}
For $P:G\to\R$ write $P_x(y)=P(y-x)$, viewing functions in $L^2(G;\R)$ with normalized inner product $\langle f,g\rangle=p^{-1}\sum_{x\in G}f(x)g(x)$. Any symmetric frequency set $J=-J$ determines the $|J|$-dimensional real subspace $\{f:G\to\R:\supp\widehat f\subseteq J\}$. For mean-zero $P$ and uniform $x\in G$, the covariance operator $C_P$ of $P_x$ has eigenvalues $|\widehat P(r)|^2$ counted with real multiplicity ($1$ per $r\in J$, as seen in the real sine/cosine basis on $J$, including $1$-dimensional real characters when $|G|$ is even). Consequently, translates supported in disjoint symmetric frequency sets have zero cross-covariance even when shifted by the same random $x$.

\begin{lemma}\label{lem:noise-delete}
Let $Y,M$ be real mean-zero functions supported in Fourier space on disjoint symmetric sets $A,J$ of size $O(m)$, with $\|\widehat Y\|_\infty+\|\widehat M\|_\infty=O(1/m)$. Suppose $E(A)=o(m^3)$. For independent uniform $X_1,\ldots,X_n\in G$ with $1\le n\le m$, define
\[
 T=\sum_{i=1}^n Y_{X_i},\qquad
 V=\sum_{i=1}^n M_{X_i}+\lambda m^{-1/2}Z_1,\qquad
 W_u=\sqrt u\,T+m^{-1/2}Z_2,
\]
where $\lambda>0$ is fixed and $Z_1,Z_2$ are independent standard Gaussians on the frequency subspaces of $J,A$, independent of the $X_i$. Then uniformly for $0\le u\le 1$,
\begin{equation}\label{eq:noise-predict}
 \E\|\E[T\mid V,W_u]\|^2\le n^2 u m\sum_{r\in A}|\widehat Y(r)|^4+o(1),
\end{equation}
where the $o(1)$ error may depend on $\lambda$ and the implicit constants in the hypotheses, while the displayed leading coefficient does not.
\end{lemma}

\begin{proof}
Whiten the observations by setting $U_x=(\sqrt m\,M_x/\lambda,\,\sqrt{mu}\,Y_x)$, $Z=(Z_1,Z_2)$, $S=\sum_{i=1}^n U_{X_i}+Z$, and $S_-=\sum_{i=2}^n U_{X_i}+Z$, so $S$ carries the exact same $\sigma$-algebra as $(V,W_u)$. Since $M,Y$ are real, for $x,x'\in G$,
\[
 \langle U_x,U_{x'}\rangle=K(x-x'):=\sum_{r\in J\cup A}d_r e_r(x-x'),\qquad
 d_r=m\bigl(\lambda^{-2}|\widehat M(r)|^2+u|\widehat Y(r)|^2\bigr).
\]
By hypothesis, $d_0=0$, $\sum d_r=O(1)$, and $\max d_r=O(1/m)$, so $|K|\le \sum d_r=O(1)$ uniformly. Let $P$ and $P_-$ denote the laws of $S$ and $S_-$. The squared $L^2$ distance of the density ratio of $Z+U_x$ relative to $Z$ equals $\E_{x,x'}\exp K(x-x')-1=O(1/m)$, because the linear term $\E_{x,x'} K(x-x')=d_0$ vanishes, $K$ is uniformly bounded, and $\E K^2=\sum d_r^2=O(1/m)$. Convolving both laws with the independent common summand $\sum_{i\ge 2} U_{X_i}$ decreases this $\chi^2$ divergence by conditional Jensen. Moreover, applying Jensen to the Gaussian likelihood ratio gives $\E_x\exp(\langle z,U_x\rangle-\|U_x\|^2/2)\ge \exp(-\E_x\|U_x\|^2/2)=\exp(-O(1))$. Therefore
\[
 \int (dP/dP_--1)^2\,\dd P_-=O(1/m),\qquad dP_-/dP=O(1).
\]
Writing $F(s)=\E[T\mid S=s]$, Jensen and independence give $\E\|F(S)\|^4\le\E\|T\|^4=O(1)$ since the independent centered summands $Y_{X_i}$ satisfy $\|Y_{X_i}\|_2^2=O(1/m)$ and $n\le m$. By Cauchy--Schwarz against $dP/dP_--1$,
\begin{equation}\label{eq:noise-delete-law}
 \E\|F(S_-)\|^2=\E\|F(S)\|^2+o(1).
\end{equation}

By exchangeability of $X_1,\ldots,X_n$ and shifting the Gaussian $Z\mapsto Z-U_{X_1}$ in the first summand,
\[
 \E\|F(S)\|^2=n\,\E\langle F(S),Y_{X_1}\rangle=n\,\E\langle F(S_-),R(Z)\rangle,\qquad
 R(Z)=\E_x\,Y_x\exp\bigl(\langle Z,U_x\rangle-\|U_x\|^2/2\bigr).
\]
Since $Y$ is mean zero, the constant Gaussian component of $R$ vanishes; because $Y$ and $M$ have disjoint symmetric supports, the orthogonal projection of $R(Z)$ onto linear functions of $Z$ is $R_1(Z)=\sqrt{mu}\,C_Y Z_2$, which has $\E\|R_1(Z)\|^2=mu\operatorname{tr}(C_Y^2)=mu\sum_{r\in A}|\widehat Y(r)|^4$. Squaring $R$, evaluating the Gaussian expectation $\E_Z\exp(\langle Z,U_x+U_{x'}\rangle-\frac12\|U_x\|^2-\frac12\|U_{x'}\|^2)=\exp K(x-x')$, and removing the $j=0,1$ terms (noting $0\notin A$ and $A\cap J=\varnothing$) yields
\begin{equation}\label{eq:noise-remainder}
 \E\|R-R_1\|^2
 =\sum_{j\ge 2}\frac{1}{j!}\sum_{r\in A}|\widehat Y(r)|^2 d^{*j}(-r)=o(m^{-2}),
\end{equation}
where frequency convolution uses counting measure. To verify the bound in \eqref{eq:noise-remainder}, put $Q=J\cup A$. Letting $r_{D-D}(h)$ count differences in $D$, Cauchy--Schwarz gives uniformly in $v\in G$,
\begin{align*}
 \sum_{r\in A}(\one_Q*\one_Q)(v-r)
 &\le |Q|^{1/2}\|\one_A*\one_Q\|_{\ell^2}\\
 &=|Q|^{1/2}\Bigl(\sum_h r_{A-A}(h)r_{Q-Q}(h)\Bigr)^{1/2}
 \le |Q|^{1/2}\bigl(E(A)E(Q)\bigr)^{1/4}=o(m^2),
\end{align*}
since $E(Q)\le |Q|^3=O(m^3)$ and $E(A)=o(m^3)$. As $\max d_r=O(1/m)$, it follows that $\sup_v\sum_{r\in A}(d*d)(v-r)=o(1)$, and each additional convolution factor costs at most $\|d\|_{\ell^1}=O(1)$, which is summable against $1/j!$; multiplying by $\|\widehat Y\|_\infty^2=O(m^{-2})$ proves \eqref{eq:noise-remainder}.

Applying Cauchy--Schwarz to $n\E\langle F(S_-),R_1(Z)\rangle + n\E\langle F(S_-),R(Z)-R_1(Z)\rangle$ and using \eqref{eq:noise-delete-law} and \eqref{eq:noise-remainder} gives, with $P_0=\E\|F(S)\|^2$,
\[
 P_0\le (P_0+o(1))^{1/2}\left(n\sqrt{mu}\Bigl(\sum_{r\in A}|\widehat Y(r)|^4\Bigr)^{1/2}+o(1)\right).
\]
Since all factors on the right are $O(1)$, squaring proves \eqref{eq:noise-predict}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:window-energy}}
Suppose along a subsequence that $E(D)=o(m^3)$. Remove $0$ if present and symmetrize $D$ to set $A=(D\cup(-D))\setminus\{0\}$, so $|A|\ge\eta m-1$. By monotonicity for nonnegative functions, the Fourier fourth-moment identity, and the triangle inequality, $E(A)\le 16 E(D)=o(m^3)$. By \eqref{eq:window-hyp} at $L=2$, $|A|\ll_{B,c,C}m$. Letting $Y$ be the Fourier projection of $f$ onto $A$, there exist constants $\gamma>0$ and $\Gamma\ge 1$ depending only on $B,c,C,\eta$ such that
\begin{equation}\label{eq:noise-data}
 \frac\gamma m\le \|Y\|_2^2\le \frac\Gamma m,\qquad
 \|Y\|_4^4\le (C/m)^4 E(A)=o(1/m),\qquad
 \sum_{r\in A}|\widehat Y(r)|^4\le \frac{C^2\Gamma}{m^3}.
\end{equation}

Fix a sampling fraction $0<\delta<1$ and set $n=\lfloor\delta m\rfloor$. Fix a dyadic $L>\max(2,C,1/c)$ and decompose
\[
 f=\widehat f(0)+H+M+Y+R
\]
into components with disjoint nonzero Fourier supports: assign $b_r>L/m$ to $H$, $b_r<1/(mL)$ to $R$, and the remaining frequencies outside $A$ to $M$. By \eqref{eq:window-hyp} at scales $m/L$ and $mL$, eventually
\begin{equation}\label{eq:noise-split}
 \begin{aligned}
  d_H:=|\supp\widehat H|&\ll Bm(1+\log L)/L,\\
  d_M:=|\supp\widehat M|&\ll BmL(1+\log L),\\
  \|R\|_2^2&\ll B(1+\log L)/(mL).
 \end{aligned}
\end{equation}
Let $X=(X_1,\ldots,X_n)$ and $T,V,W_u$ be as in Lemma~\ref{lem:noise-delete}, with $\lambda>0$ fixed small enough that $\lambda^2 d_M/m\le\epsilon^2$ for a prescribed $\epsilon>0$. Introduce the independent high-frequency Gaussian observation
\[
 D_H=\sum_{i=1}^n H_{X_i}+m^{-1/2}Z_3,
\]
where $Z_3$ is a standard Gaussian on the frequency subspace of $\supp\widehat H$, independent of $(X,Z_1,Z_2)$. Since the covariance of $\sum_{i=1}^n H_{X_i}$ has eigenvalues $nb_r^2$ ($r\in\supp\widehat H$) and $nb_r^2\le m b_r^2=L^2(m/L)^2 b_r^2\le L^2\bigl(1+(m/L)^2 b_r^2\bigr)$ on $\supp\widehat H$, \eqref{eq:noise-entropy} and \eqref{eq:noise-split} yield
\begin{equation}\label{eq:noise-high}
 I(X;D_H)\le \frac12\sum_{r\in\supp\widehat H}\log(1+mnb_r^2)
 \le \frac{m}{2L}\mathcal L(m/L)+d_H\log L
 \ll \frac{Bm(1+\log L)^2}{L}.
\end{equation}

Without $D_H$, Lemma~\ref{lem:noise-delete} and \eqref{eq:noise-data} give uniformly for $0\le u\le 1$,
\begin{equation}\label{eq:noise-lower}
 \mathcal E(T\mid V,W_u)=\E\|T\|_2^2-\E\|\E[T\mid V,W_u]\|^2
 \ge \gamma\delta-C^2\Gamma\delta^2-o(1).
\end{equation}
With $D_H$ present, let $X'$ be a conditionally independent copy of $X$ given $(V,D_H)$, and write $\Delta P=\sum_{i=1}^n(P_{X_i}-P_{X'_i})$. Since $X,X'$ share $(V,D_H)$ and have the uniform product law marginally (with $\E R=0$),
\[
 \E\|\Delta H\|_2^2\le \frac{4d_H}{m},\qquad
 \E\|\Delta M\|_2^2\le 4\epsilon^2,\qquad
 \E\|\Delta R\|_2^2\le 4n\|R\|_2^2.
\]
Because $\Delta f=\Delta H+\Delta M+\Delta Y+\Delta R$ is integer valued everywhere, $\dist(\Delta Y(y),\Z)\le |\Delta H(y)+\Delta M(y)+\Delta R(y)|$. Using $|z|^2\le \dist(z,\Z)^2+4|z|^4$ for all $z\in\R$ and expanding the fourth moment of independent centered translates,
\[
 \E\|\Delta Y\|_4^4\le 16\bigl(n\|Y\|_4^4+3n(n-1)\|Y\|_2^4\bigr)\le 48\Gamma^2\delta^2+o(1).
\]
Consequently, for an absolute constant $C_1$,
\begin{equation}\label{eq:noise-upper}
 \mathcal E(T\mid V,D_H,W_u)\le \mathcal E(T\mid V,D_H)=\tfrac12\E\|\Delta Y\|_2^2
 \le C_1\bigl(\Gamma^2\delta^2+\epsilon^2+B(1+\log L)/L\bigr)+o(1).
\end{equation}
Choose $\delta$ small in terms of $\gamma,\Gamma,C$, then $\epsilon$ small in terms of $\gamma,\delta$, then $L$ large in terms of $\delta,\epsilon,\gamma,\Gamma,C,B$, and finally fix $\lambda$ as above. For large $m$, the difference between \eqref{eq:noise-lower} and \eqref{eq:noise-upper} is at least $\gamma\delta/2$ on $[0,1]$, so \eqref{eq:noise-immse} (with $\sigma^2=1/m$) forces $I(X;D_H)\ge m\gamma\delta/4$, contradicting \eqref{eq:noise-high}.

To see that $E(D)\gg_{B,c,C,\eta}m^3$ holds uniformly (not merely along a sequence), note that once the parameters $\delta,\epsilon,L,\lambda$ are fixed, $E(A)=o(m^3)$ is used only in the bound $\|Y\|_4^4\le(C/m)^4 E(A)$ and the remainder \eqref{eq:noise-remainder}, both of which can be made arbitrarily small by taking $E(A)/m^3$ sufficiently small in terms of the fixed parameters. \hfill$\square$

\subsection{Local maxima of an isolated spectral class}
To compare energy across neighboring dyadic windows in Sections~\ref{sec:profiles}--\ref{sec:gaps}, we need a variant of Lemma~\ref{lem:noise-delete} where $A$ need not have small additive energy itself, provided it is additively separated from $J$. For finite frequency sets $A,J$, write $E(A,J)=\|\one_A*\one_J\|_{\ell^2}^2$.

\begin{lemma}\label{lem:noise-class-predict}
In the setting of Lemma~\ref{lem:noise-delete}, replace $E(A)=o(m^3)$ by $E(A,J)=o(m^3)$, and assume
\begin{equation}\label{eq:noise-class-bounds}
 \|\widehat Y\|_\infty\le 2/m,\qquad \|Y\|_2^2\le 3w/m,\qquad 0<w\le 1.
\end{equation}
Then there exists an absolute constant $C_2>0$ such that uniformly for $0\le u\le 1$,
\begin{equation}\label{eq:noise-class-predict}
 \E\|\E[T\mid V,W_u]\|^2\le C_2(n/m)^2 w+o(1),
\end{equation}
where the main term $C_2(n/m)^2 w$ is independent of the Fourier bounds on $M$ and the noise level $\lambda$.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:noise-delete} carries over verbatim up to \eqref{eq:noise-remainder}, now retaining the $j=1$ term as well because we bound $\E\|R(Z)\|^2=\sum_{j\ge 1}\frac1{j!}\sum_{r\in A}|\widehat Y(r)|^2 d^{*j}(-r)$ directly. Split $d=d_A+d_J$ according to frequency supports and set $Q=A\cup J$. By Cauchy--Schwarz, $\sup_v\sum_{r\in A}(\one_J*\one_Q)(v-r)\le |Q|^{1/2}E(A,J)^{1/2}=o(m^2)$. For $j\ge 2$, the part of $d^{*j}$ containing at least one factor $d_J$ is bounded pointwise by $j\,d_J*d^{*(j-1)}$, whose total contribution to $\sum_{j\ge 1}$ is $o(m^{-2})$ (including $j=1$, where $d_J(-r)=0$ for $r\in A$). For the pure $d_A$ terms, $\|d_A\|_\infty\le 4/m$ and $\|d_A\|_{\ell^1}\le 3w$, so for all $j\ge 1$,
\[
 \sum_{r\in A}|\widehat Y(r)|^2 d_A^{*j}(-r)\le \frac{3w}{m}\cdot\frac{4}{m}(3w)^{j-1}.
\]
Summing against $1/j!$ gives $\E\|R(Z)\|^2\le 4m^{-2}(e^{3w}-1)+o(m^{-2})\le 12e^3 w/m^2+o(m^{-2})$ for $0<w\le 1$. Cauchy--Schwarz with \eqref{eq:noise-delete-law} proves \eqref{eq:noise-class-predict}.
\end{proof}

Partition the nonzero frequencies into dyadic amplitude bands
\[
 B_j=\{r\neq 0:2^j/m\le b_r<2^{j+1}/m\},\qquad j\in\Z.
\]
Call a family of symmetric subsets $A_j\subseteq B_j$ \emph{isolated} if for every pair of fixed indices $i,j\in\Z$,
\begin{equation}\label{eq:noise-isolation}
 E(A_i,\,B_j\setminus A_j)=o(m^3).
\end{equation}
Passing to a subsequence, suppose the limiting $\ell^1$-masses $w_j:=\lim_{m\to\infty}\sum_{r\in A_j}b_r$ exist for every $j\in\Z$. Under \eqref{eq:window-hyp}, $w_j\ll B(1+|j|)$. The next proposition shows that an isolated spectral class cannot maintain positive mass at an amplitude scale without paying a definite cost independent of $B$ and the shift $s$.

\begin{proposition}[Lower bound at local maxima]\label{prop:noise-envelope}
Fix $0<a_-,a_+<1$ and $K\ge 1$, writing $a=(a_-,a_+)$. Assume \eqref{eq:window-hyp} and \eqref{eq:noise-isolation}. If some $s\in\Z$ satisfies
\[
 w_s>0,\qquad w_{s-j}\le K 2^{a_- j}w_s,\qquad w_{s+j}\le K 2^{a_+ j}w_s \qquad (j\ge 1),
\]
then $w_s\ge c(a,K)>0$, with $c(a,K)$ independent of $B$ and $s$.
\end{proposition}

\begin{proof}
Rescale $m$ by $2^{-s}$ and reindex so that $s=0$. This replaces $B$ in \eqref{eq:window-hyp} by some finite $B'$ depending on $B,s$ (at the scale where $2^{-s\pm k}=1$, note $\mathcal L(v)\le 2\mathcal L(2v)$ handles $L=1$), which will enter only the far tail cut off at $P$. Write $w=w_0$ and assume $0<w\le 1$. Fix positive integers $D,J,P$ with $P>\max(D,J)$ before passing to the sequence limit, and decompose
\[
 f=\widehat f(0)+Y_*+M+H+R
\]
on disjoint frequency sets: $Y_*$ is supported on $\bigcup_{-D\le j\le J} A_j$, $M$ on $\bigcup_{-P\le j\le P}(B_j\setminus A_j)$, $H$ on $\bigcup_{J<j\le P}A_j\cup \bigcup_{j>P}B_j$, and $R$ on $\bigcup_{-P\le j<-D}A_j\cup \bigcup_{j<-P}B_j$. Take $Y$ to be the Fourier projection of $Y_*$ onto $A_0$. Since $1\le mb_r<2$ on $A_0$, we have $\|Y\|_2^2\ge (w-o(1))/m$ and \eqref{eq:noise-class-bounds} holds eventually; moreover, $E(A_0,\supp\widehat M)=o(m^3)$ by \eqref{eq:noise-isolation} and the triangle inequality.

Writing $Y_j$ for the projection onto $A_j$, we have $\|Y_j\|_\infty\le w_j+o(1)$ and $m\|Y_j\|_2^2\le 2^{j+1}(w_j+o(1))$. Summing over $-D\le j\le J$ gives
\begin{equation}\label{eq:noise-class-four}
 m\|Y_*\|_2^2\le C_{a,K,D,J} w+o(1),\qquad
 m^{1/4}\|Y_*\|_4\le \sum_{j=-D}^J 2^{(j+1)/4}w_j^{3/4}+o(1)\le C_{a,K,D,J} w^{3/4}+o(1),
\end{equation}
where the constants depend on $D,J$ but not on $P$.

Take $n=\lfloor\delta m\rfloor$ for an absolute $0<\delta<1$ to be chosen, and define $V,W_u,D_H$ as in the proof of Theorem~\ref{thm:window-energy} with $T=\sum_{i=1}^n Y_{X_i}$, fixing $\lambda$ (after $P$) small enough that the noise energy in $V$ is at most $\epsilon^2$. Setting
\[
 e_{D,J,P}=K\bigl(2^{-(1-a_-)D}+(1+J)2^{-(1-a_+)J}\bigr)w+B'(1+P)^2 2^{-P},
\]
we claim
\begin{equation}\label{eq:noise-class-high}
 \frac{|\supp\widehat H|}{m}+\frac{I(X;D_H)}{m}+m\|R\|_2^2\ll_a e_{D,J,P}+o(1).
\end{equation}
Indeed, for $J<j\le P$, counting $|A_j|\le m2^{-j}(w_j+o(1))$ and applying \eqref{eq:noise-entropy} with $mnb_r^2\le 2^{2j+2}$ bounds the contribution of $A_j$ to the first two terms by $O((1+j)2^{-j}w_j)+o(1)\ll (1+j)2^{-(1-a_+)j}Kw+o(1)$, whose tail sums to $O_a(K(1+J)2^{-(1-a_+)J}w)$. For $-P\le j<-D$, $m\|Y_j\|_2^2\le 2^{j+1}w_j+o(1)\le 2K\,2^{(1-a_-)j}w+o(1)$ sums to $O_a(K\,2^{-(1-a_-)D}w)$. For $j>P$ and $j<-P$, \eqref{eq:noise-split} and \eqref{eq:noise-high} at $L=2^P$ give $O(B'(1+P)^2 2^{-P})$.

By Lemma~\ref{lem:noise-class-predict}, $\mathcal E(T\mid V,W_u)\ge \delta w-C_2\delta^2 w-o(1)$. For the upper bound, $\Delta Y$ is the orthogonal projection of $\Delta Y_*$, so $\E\|\Delta Y\|_2^2\le \E\|\Delta Y_*\|_2^2$; bounding $\E\|\Delta Y_*\|_2^2$ via integrality of $\Delta f$ and \eqref{eq:noise-class-four}--\eqref{eq:noise-class-high} yields
\[
 \mathcal E(T\mid V,D_H,W_u)\le C_a(e_{D,J,P}+\epsilon^2)+C_{a,K,D,J}(\delta w^3+\delta^2 w^2)+o(1).
\]
Applying \eqref{eq:noise-immse} on $[0,1]$ with $\sigma^2=1/m$ gives
\[
 \delta w\le C_2\delta^2 w+C_a'(e_{D,J,P}+\epsilon^2)+C_{a,K,D,J}'(\delta w^3+\delta^2 w^2)+o(1).
\]
Fix $\delta$ absolutely with $C_2\delta\le 1/4$, then choose $D,J$ depending only on $a,K,\delta$ so that $C_a' K(2^{-(1-a_-)D}+(1+J)2^{-(1-a_+)J})\le \delta/8$. Finally, with $w>0$ fixed, choose $P$ large and $\epsilon$ small so the remaining $B'$ and $\epsilon^2$ terms are at most $\delta w/8$, and let $m\to\infty$. Dividing by $\delta$ leaves $w/2\le C'_{a,K,D,J}(w^3+\delta w^2)$, whence $w\ge c(a,K)>0$.
\end{proof}

\section{A phase estimate for an isolated spectral class}\label{sec:noise-phase}

Energy estimates within a fixed window do not yet link distant scales. To propagate constraints across scales, we need a nonlinear test that isolates a spectral class $Y$ by exponentiating it: since $f$ is integer valued, $e(Y)=e(-n\beta-M-H-R)$ completely eliminates $Y$ in physical space, while projecting $e(Y)$ onto an \emph{arbitrary} symmetric frequency set $S$ allows us to pass from frequency classes back to nearly integer-valued functions in physical space. Here $e(t):=\exp(2\pi i t)$, and any complex-valued function is viewed as the pair $(\Re,\Im)$ in $L^2(G;\R)\oplus L^2(G;\R)$ (carrying the usual complex $L^2$ norm). Let $P_S$ denote Fourier projection onto $S$.

\begin{proposition}[Phase estimate]\label{prop:noise-phase}
Suppose along a sequence $m\to\infty$ that $f=\beta+Y+M+H+R:G\to\Z$ is integer valued, where $\beta\in\R$ is constant and $Y,M,H,R$ are real and mean zero. Assume $Y,M$ have Fourier support in disjoint symmetric sets $A,J$ with $|A|+|J|=O(m)$, $\|\widehat Y\|_\infty+\|\widehat M\|_\infty=O(1/m)$, and $E(A,J)=o(m^3)$. Put
\[
 V=m\|Y\|_2^2,\qquad F=e(Y)-\E_y e(Y(y)),\qquad Z=P_S F
\]
for an arbitrary symmetric frequency set $S=-S$. Fix $\delta,D>0$ and set $n=\lfloor\delta m\rfloor$, assuming
\[
 \|\widehat Z\|_\infty\le D/m,\qquad D^2\ge V/\delta .
\]
Let $X=(X_1,\ldots,X_n)$ have independent uniform coordinates in $G$. Suppose $D_H$ is an observation of $X$ with mutual information $I_H=I(X;D_H)$ from which one can form an estimator $\widetilde H$ of $\sum_i H_{X_i}$ satisfying
\[
 \E\Bigl\|\widetilde H-\sum_{i=1}^n H_{X_i}\Bigr\|_2^2+n\|R\|_2^2\le \epsilon^2 .
\]
Then, with an absolute constant $C>0$,
\begin{equation}\label{eq:phase-main}
 \delta m\|Z\|_2^2\le C\bigl(\delta^2 V^2+\epsilon^2+\delta D^2 I_H/m\bigr)+o(1),
\end{equation}
where $o(1)$ holds for each fixed choice of parameters and hypothesis bounds. No cardinality bound on $S$ is needed.
\end{proposition}

\begin{proof}
Write $Z_1=\Re Z$, $Z_2=\Im Z$, and $b'_r:=z_r^2:=|\widehat{Z_1}(r)|^2+|\widehat{Z_2}(r)|^2=\frac12(|\widehat Z(r)|^2+|\widehat Z(-r)|^2)$. Since $F$ has mean zero, $z_0=0$; moreover, $\max_r z_r^2\le D^2/m^2$ and $\sum_r z_r^2=\|Z\|_2^2\le \|F\|_2^2\le \E|e(Y)-1|^2\le 4\pi^2\|Y\|_2^2=4\pi^2 V/m$.

\medskip\noindent\textbf{Control of mixed convolutions.}
We first verify that
\begin{equation}\label{eq:phase-mixed}
 \sum_{r\in J}b'_r=o(m^{-1}),\qquad \|b'*\one_J\|_{\ell^2}=o(m^{-1/2}).
\end{equation}
Fix $K\ge 1$ with $|\widehat Y|\le h:=(K/m)\one_A$ and $|A|+|J|\le Km$. Expanding $e(Y)$ in power series bounds $|\widehat F(r)|\le B_*(r):=\sum_{k\ge 1}\frac{(2\pi)^k}{k!}h^{*k}(r)$ for $r\neq 0$. Note that $\|h\|_{\ell^1}\le K^2=O(1)$, so $B_*$ is symmetric with $\|B_*\|_{\ell^1}=O(1)$ and $\|B_*\|_\infty=O(1/m)$ by Young's inequality. Furthermore, $\|h*\one_J\|_{\ell^2}=(K/m)E(A,J)^{1/2}=o(m^{1/2})$, whence $\|B_**\one_J\|_{\ell^2}=o(m^{1/2})$. Since $h$ vanishes on $J$ and $\|h\|_{\ell^2}=O(m^{-1/2})$, for every $k\ge 2$,
\[
 \sum_{r\in J} h^{*k}(r)\le \|h*\one_J\|_{\ell^2}\|h\|_{\ell^2}\|h\|_{\ell^1}^{k-2}=o(1)\|h\|_{\ell^1}^{k-2},
\]
giving $\sum_{r\in J}B_*(r)=o(1)$. Because $b'_r\le B_*(r)^2\le \|B_*\|_\infty B_*(r)$, both estimates in \eqref{eq:phase-mixed} follow.

\medskip\noindent\textbf{Lower bound on conditional variance.}
Take independent standard Gaussians $N_1,N_2$ (also independent of $(X,D_H)$) on the real subspace for $J$ and the real subspace of $(\Re Z,\Im Z)$, respectively. For fixed $\lambda>0$, put
\[
 T=\sum_{i=1}^n Z_{X_i},\qquad
 V_M=\sum_{i=1}^n M_{X_i}+\lambda m^{-1/2}N_1,\qquad
 W_u=\sqrt u\,T+m^{-1/2}N_2 .
\]
We claim that for an absolute constant $\kappa>0$ and all $0\le u\le u_*:=\kappa/(\delta D^2)$,
\begin{equation}\label{eq:phase-lower}
 \mathcal E(T\mid V_M,W_u)\ge \tfrac12 n\|Z\|_2^2-o(1).
\end{equation}
Apply the Gaussian deletion argument of Lemma~\ref{lem:noise-delete} to $U_x=(\sqrt m\,M_x/\lambda,\,\sqrt{mu}\,Z_x)$, with $d=d_J+d_Z$, $d_J(r)=m\lambda^{-2}|\widehat M(r)|^2$, and $d_Z(r)=m u b'_r$. Although $d_J$ and $d_Z$ need not have disjoint support, both have bounded $\ell^1$ norm and $O(1/m)$ supremum (at fixed parameters), so \eqref{eq:noise-delete-law} remains valid. Retaining the $k=1$ term in the vector-valued Gaussian expansion \eqref{eq:noise-remainder} gives
\[
 \E\|\mathcal R(N)\|^2=\sum_{k\ge 1}\frac{1}{k!}\sum_{r\in G}b'_r d^{*k}(-r),\qquad
 \mathcal R(N)=\E_x\,Z_x\exp\bigl(\langle N,U_x\rangle-\|U_x\|^2/2\bigr),
\]
where $N=(N_1,N_2)$. For $k=1$, the $d_J$ contribution is $o(m^{-2})$ by \eqref{eq:phase-mixed}; for $k\ge 2$, the terms containing at least one factor $d_J$ are bounded by $k\|b'*d_J\|_{\ell^2}\|d\|_{\ell^2}\|d\|_{\ell^1}^{k-2}\le k\,o(m^{-3/2})\,O(m^{-1/2})\|d\|_{\ell^1}^{k-2}$. Hence all mixed terms contribute $o(m^{-2})$ uniformly on $[0,u_*]$. For the pure $d_Z$ terms, $\|d_Z\|_\infty\le uD^2/m$ and $\|d_Z\|_{\ell^1}\le 4\pi^2 uV$, so
\[
 \E\|\mathcal R(N)\|^2\le \|Z\|_2^2\frac{uD^2}{m}\exp(4\pi^2 uV)+o(m^{-2}).
\]
Since $n\le\delta m$ and $V\le\delta D^2$ imply $n^2(uD^2/m)\le \delta D^2 u\le \kappa$ and $uV\le\kappa$ on $[0,u_*]$, exchangeability and Cauchy--Schwarz give
\[
 \E\|\E[T\mid V_M,W_u]\|^2\le n^2\E\|\mathcal R(N)\|^2+o(1)\le \kappa\exp(4\pi^2\kappa)n\|Z\|_2^2+o(1).
\]
Choosing $\kappa>0$ small enough that $\kappa\exp(4\pi^2\kappa)\le 1/2$ proves \eqref{eq:phase-lower}.

\medskip\noindent\textbf{Matching prediction from integrality.}
Set $\zeta=\E_y e(Y(y))$ and $v=1-|\zeta|^2=\|F\|_2^2$. Since $\E Y=0$ and $|e(t)-1-2\pi i t|\le 2\pi^2 t^2$, we have $|1-\zeta|\le 2\pi^2 V/m$ and $v\le 4\pi^2 V/m$. Expanding
\[
 e\Bigl(\sum_{i=1}^n Y_{X_i}(y)\Bigr)=\prod_{i=1}^n\bigl(\zeta+F_{X_i}(y)\bigr)
 =\sum_{I\subseteq\{1,\ldots,n\}}\zeta^{n-|I|}\prod_{i\in I}F_{X_i}(y),
\]
terms indexed by distinct subsets $I$ are orthogonal over $X$ because the $F_{X_i}(y)$ are independent and centered. The squared $L^2$ expectation of the degree $\ge 2$ part equals $\sum_{k\ge 2}\binom{n}{k}(1-v)^{n-k}v^k=\Pr(\mathrm{Bin}(n,v)\ge 2)\le\binom{n}{2}v^2\ll \delta^2 V^2$. Replacing $\zeta^{n-1}$ by $1$ on the degree-$1$ term costs squared error $nv|1-\zeta^{n-1}|^2\le nv\min\{4,n^2|1-\zeta|^2\}\ll \delta V\min\{1,\delta^2 V^2\}\le \delta^2 V^2$. Applying the contraction $P_S$ gives
\[
 \E\Bigl\|T-P_S\Bigl(e\Bigl(\sum_{i=1}^n Y_{X_i}\Bigr)-\zeta^n\Bigr)\Bigr\|_2^2\ll \delta^2 V^2.
\]
On the other hand, integrality of $f$ implies
\[
 e\Bigl(\sum_{i=1}^n Y_{X_i}\Bigr)
 =e\Bigl(-n\beta-\sum_{i=1}^n M_{X_i}-\sum_{i=1}^n H_{X_i}-\sum_{i=1}^n R_{X_i}\Bigr).
\]
Estimating the three sums on the right by $V_M$, $\Re\widetilde H$, and $0$ incurs total expected squared error $O(\lambda^2|J|/m+\epsilon^2)$ because the translates of $R$ are independent and centered. By the $2\pi$-Lipschitz continuity of $e(\cdot)$ and contraction under $P_S$,
\begin{equation}\label{eq:phase-upper}
 \mathcal E(T\mid V_M,D_H,W_u)\le C_3\bigl(\delta^2 V^2+\epsilon^2+\lambda^2|J|/m\bigr)
\end{equation}
for an absolute $C_3>0$. Applying \eqref{eq:noise-immse} on $[0,u_*]$ with $\sigma^2=1/m$ and subtracting \eqref{eq:phase-upper} from \eqref{eq:phase-lower} gives
\[
 n\|Z\|_2^2\le 2C_3\bigl(\delta^2 V^2+\epsilon^2+\lambda^2|J|/m\bigr)+\frac{4\delta D^2 I_H}{\kappa m}+o(1).
\]
Since $|J|/m$ is bounded independently of $\lambda$, taking $\limsup_{m\to\infty}$ of the difference between left and right (without the $\lambda^2$ term) yields an upper bound $O(\lambda^2)$, which vanishes as $\lambda\to 0^+$. Finally, $\|Z\|_2^2=O(1/m)$ ensures that replacing $n=\lfloor\delta m\rfloor$ by $\delta m$ changes the bound by $o(1)$.
\end{proof}

\section{Isolated small-doubling spectral classes}\label{sec:profiles}

By Theorem~\ref{thm:window-energy}, every dense subset of a dyadic amplitude band $D_j=\{r\neq 0:2^j\le mb_r<2^{j+1}\}$ carries large additive energy. We now apply the single-set Balog--Szemer\'edi--Gowers theorem to partition the bands into pieces of small doubling and cluster them coherently across windows by finite sumset compatibility. At this stage the set of class labels may be countable; Section~\ref{sec:gaps} will bound their number by $O(K)$.

Work along a sequence $m\to\infty$ satisfying \eqref{eq:window-hyp}; all subsequences below retain the notation $m\to\infty$. For a finite set $I\subset\Z$, write $D_I=\bigcup_{j\in I}D_j$. By \eqref{eq:window-hyp} at $L=2^{|j|+1}$, each band satisfies $|D_j|=O_j(m)$, and by Theorem~\ref{thm:window-energy}, for every $j\in\Z$ and $\eta>0$ there exists $\kappa(j,\eta)>0$ such that every $X\subseteq D_j$ with $|X|\ge \eta m$ eventually obeys $E(X)\ge \kappa(j,\eta)m^3$.

\begin{proposition}[Coherent isolated spectral classes]\label{prop:profiles}
Along a subsequence there exist a finite or countable label set $\mathscr C$ and disjoint symmetric subsets $D_{j,\gamma}\subseteq D_j$ ($\gamma\in\mathscr C$, $j\in\Z$) such that, writing $D_{I,\gamma}=\bigcup_{j\in I}D_{j,\gamma}$:
\begin{enumerate}
\item For each $j\in\Z$, the limits of $|D_{j,\gamma}|/m$ and $\sum_{r\in D_{j,\gamma}}b_r$ exist for every $\gamma\in\mathscr C$, and their sums over $\gamma\in\mathscr C$ equal the corresponding limits for $D_j$. The residual $D_j\setminus\bigcup_{\gamma\in\mathscr C}D_{j,\gamma}$ has size $o_j(m)$, and every label $\gamma\in\mathscr C$ has positive limiting mass on at least one band.
\item For every fixed $\gamma\in\mathscr C$, finite $I\subset\Z$, and $\eta>0$, there is a sequence of symmetric sets $Q\subseteq G$ containing $0$, with $|Q|\asymp m$ and $|2Q|=O(m)$, such that $|D_{I,\gamma}\setminus Q|\le \eta m$ eventually (with constants allowed to depend on $\gamma,I,\eta$ and the subsequence, but not on $m$).
\item For every fixed $\gamma\in\mathscr C$ and finite sets $I,J\subset\Z$, setting $A=D_{I,\gamma}$ and $V=D_J\setminus D_{J,\gamma}$,
\begin{equation}\label{eq:profile-overlap}
 \sup_{z\in G}|A\cap(z+V)|=o(m),\qquad \|\one_A*\one_V\|_{\ell^2}^2=o(m^3).
\end{equation}
In particular, if $d_V$ is supported on $V$ with $\|d_V\|_\infty=O(1/m)$ and $\nu$ has bounded counting $\ell^1$ norm, then
\begin{equation}\label{eq:profile-isolation}
 \sup_{z\in G}\sum_{r\in A}|(d_V*\nu)(z-r)|=o(1).
\end{equation}
\end{enumerate}
When the limiting mass on $D_j$ vanishes, the corresponding subsets $D_{j,\gamma}$ may be empty.
\end{proposition}

\begin{proof}
We first record two standard sumset inequalities. Ruzsa's triangle inequality $|U-W||V|\le |U-V||V-W|$ follows by fixing one representation $u-w$ for each element of $U-W$ and embedding $(U-W)\times V\hookrightarrow (U-V)\times(V-W)$ via $(u-w,v)\mapsto(u-v,v-w)$. Moreover, if $|X+X|\le K|X|$, then $|aX-bX|\le K^{a+b}|X|$ for all integers $a,b\ge 0$ (where $0X=\{0\}$): choosing a nonempty $Z\subseteq X$ minimizing $\lambda=|Z+X|/|Z|\le K$, adding translates $Z+c$ ($c\in C$) one by one shows $|Z+X+C|\le \lambda|Z+C|$ for every finite $C$, whence $|Z+aX|\le K^a|Z|$ by iteration and Ruzsa's triangle inequality with intermediate set $-Z$ yields the bound.

By the single-set Balog--Szemer\'edi--Gowers theorem~\cite[Theorem~6.2.1(ii), p.~49]{GreenAC}, whenever $E(X)\ge c|X|^3$ there exists $P\subseteq X$ with $|P|\gg_c |X|$ and $|P+P|\ll_c |P|$. Hence, while a symmetric residual inside $D_j$ has size at least $\eta m$, we can extract a symmetric piece $A_i=P\cup(-P)$ of size $\gg_{j,\eta}m$ whose closure $Q_i=A_i\cup\{0\}$ satisfies $|aQ_i|=O_{j,\eta,a}(m)$ for every fixed integer $a\ge 1$ (including when $P\cap(-P)\neq\varnothing$).

At stage $l\ge 1$, repeatedly extract disjoint symmetric pieces from each band $|j|\le l$ until the residual has size $<2^{-l}m$. At every stage only boundedly many pieces are created. Passing to nested subsequences fixes the piece counts and bands at each stage, as well as the limits in $[0,\infty]$ of $|Q_i+Q_h|/m$ and the limiting normalized sizes and $b$-masses of every piece and every band $D_j$. Along a diagonal subsequence---keeping pieces from the first $l$ stages at the $l$th term and setting later pieces empty---every finite stage holds eventually, and every retained piece has strictly positive limiting size and $b$-mass.

Define $i\sim h$ if $\lim_{m\to\infty}|Q_i+Q_h|/m<\infty$. Symmetry and Ruzsa's triangle inequality (using $|Q_i|\asymp m$) make $\sim$ an equivalence relation. Take its equivalence classes as the labels $\mathscr C$, and let $D_{j,\gamma}$ be the union of all pieces in $D_j$ belonging to class $\gamma$. Because a residual of size $\sigma m$ in $D_j$ carries $b$-mass at most $2^{j+1}\sigma$, letting the stage $l\to\infty$ proves property~(1).

For property~(2), any finite set of pieces of the same label $\gamma$ is covered by a single symmetric set $Q$ with $|Q|\asymp m$ and $|aQ|=O_a(m)$: fix one piece $Q_i$ of class $\gamma$, cover each other piece $Q_h$ by at most $|Q_h+Q_i|/|Q_i|=O(1)$ translates of $2Q_i$ (using a maximal disjoint collection of translates $x+Q_i$ with $x\in Q_h$), and take $Q$ to be the union of $Q_i$ and those finitely many $Q_h$. Passing to a sufficiently high stage $l$ reduces the uncovered residual of $D_{I,\gamma}$ below $\eta m$.

Finally, for pieces $Q_i,Q_h$ of distinct labels and fixed $a,b\ge 1$, Ruzsa's triangle inequality on $W=aQ_i\cap(z+bQ_h)$ gives $|Q_i+Q_h||W|\le |(a+1)Q_i||(b+1)Q_h|=O(m^2)$, forcing $\sup_z|aQ_i\cap(z+bQ_h)|=o(m)$. Applying this up to any finite stage $l$ and letting $l\to\infty$ yields the first estimate in \eqref{eq:profile-overlap} (even when $V$ collects pieces from arbitrarily late stages). Bounding $\|\one_A*\one_V\|_{\ell^2}^2\le (\sup_z|A\cap(z-V)|)|A||V|=o(m^3)$ gives the second estimate, and summing against $|\nu|$ gives \eqref{eq:profile-isolation}.
\end{proof}

Each small-doubling set $Q$ admits a physical-space probability distribution whose Fourier transform nearly fixes all characters in $Q$ while spreading smoothly across $G$.

\begin{lemma}[Smooth Bohr-type mollifiers]\label{lem:profile-shift}
Let $Q=-Q\subseteq G$ contain $0$, with $|Q|\asymp m$ and $|2Q|\le K|Q|$. For any fixed $\varepsilon>0$, there exists a probability distribution $\mu$ on $G$ satisfying
\[
 \|\mu\|_\infty\ll_{K,\varepsilon}\frac{|Q|}{p},\qquad
 |e_r(h)-1|\le \varepsilon\quad (h\in\supp\mu,\ r\in Q);
\]
in particular $|\supp\mu|\gg_{K,\varepsilon} p/|Q|$. Alternatively, there exists a probability distribution $\mu_0$ with the same $\|\mu_0\|_\infty$ bound such that $0\le\E_{h\sim\mu_0}e_r(h)\le 1$ everywhere, $\E_{h\sim\mu_0}e_r(h)\ge 1-\varepsilon$ on $Q$, and $\E_{h\sim\mu_0}e_r(h)=0$ outside $aQ$ for some $a=a(K,\varepsilon)$.
\end{lemma}

\begin{proof}
Assume $\varepsilon<1$. A maximal disjoint family $\{x+Q:x\in X\}$ with $X\subseteq 3Q$ satisfies $|X||Q|=|X+Q|\le |4Q|\le K^4|Q|$, so $|X|\le K^4$ and $3Q\subseteq X+2Q$, whence $jQ\subseteq (j-2)X+2Q$ and $|jQ|\le K(1+j)^{K^4}|Q|$ for $j\ge 2$. Given $\varepsilon_0>0$, there exists $1\le j\le J(K,\varepsilon_0)$ with $|(j+2)Q|\le (1+\varepsilon_0)|jQ|$, since otherwise even-indexed sumsets would grow exponentially. Set $V=jQ$ and
\[
 \mu_0(h)=\frac{1}{p|V|}\Bigl|\sum_{r\in V}e_r(h)\Bigr|^2 .
\]
Orthogonality gives $\|\mu_0\|_1=1$, $\|\mu_0\|_\infty\le |V|/p\ll_{K,\varepsilon_0}|Q|/p$, and $\E_{h\sim\mu_0}e_r(h)=|V\cap(V+r)|/|V|\in[0,1]$, which vanishes outside $2V=2jQ$ and is at least $1-\varepsilon_0$ for all $r\in 2Q$. Thus
\[
 \E_{\mu_0}\sum_{r\in 2Q}|1-e_r(h)|^2=2\sum_{r\in 2Q}\bigl(1-\Re\E_{\mu_0}e_r(h)\bigr)\le 2\varepsilon_0|2Q|.
\]
Conditioning $\mu_0$ on the event $\{\sum_{r\in 2Q}|1-e_r(h)|^2\le 4\varepsilon_0|2Q|\}$ (of probability $\ge 1/2$) gives a distribution $\mu$ with $\|\mu\|_\infty\le 2\|\mu_0\|_\infty$. For any $h\in\supp\mu$ and $s\in Q$, summing $|1-e_s(h)|^2\le 2|1-e_{r+s}(h)|^2+2|1-e_r(h)|^2$ over $r\in Q$ gives $|Q|\,|1-e_s(h)|^2\le 4\sum_{u\in 2Q}|1-e_u(h)|^2\le 16\varepsilon_0 K|Q|$. Setting $\varepsilon_0=\varepsilon^2/(16K)$ gives $\mu$ (and $\varepsilon_0=\varepsilon$ gives $\mu_0$).
\end{proof}

\section{Amplitude gaps force mass at smaller scales}\label{sec:gaps}

Proposition~\ref{prop:profiles} leaves open the possibility that a single spectral class could appear on one band, drop nearly to zero across a long gap of neighboring bands, and reappear elsewhere, allowing arbitrarily many classes to coexist without paying a cumulative logarithmic mass penalty. In this section we close a feedback loop back to Proposition~\ref{prop:scales}: if an isolated class exhibits a long gap, the phase estimate of Proposition~\ref{prop:noise-phase} forces a truncated wavepacket to concentrate near the integers; rounding restores integrality, and Proposition~\ref{prop:scales} then forces linear spectral mass on the smaller-amplitude side. Both primality of $p$ and $m/p\to 0$ are essential here because Proposition~\ref{prop:scales} is invoked.

Let $(w_j)_{j\in\Z}$ be the limiting masses of an isolated family as in \eqref{eq:noise-isolation}, satisfying $w_j=O_B(1+|j|)$ with at least one $w_j>0$. Call an index $i\in\Z$ a \emph{peak} if $A:=w_i>0$ and
\begin{equation}\label{eq:peak}
 w_{i-j}\le A\,2^{.99 j},\qquad w_{i+j}\le A\,2^{.1 j}\qquad (j\ge 1).
\end{equation}
By Proposition~\ref{prop:noise-envelope} (applied with $a_-=.99$, $a_+=.1$, $K=1$), every peak satisfies $A\ge c_*>0$ for an absolute constant $c_*$. Moreover, peaks exist: for any $s\in\Z$, polynomial growth ensures that $\Phi_s(r):=w_r 2^{-.99(s-r)_+ - .1(r-s)_+}$ attains its maximum at some $r_0\in\Z$, and subadditivity of $t\mapsto .99 t_+ + .1(-t)_+$ shows that any maximizer $r_0$ satisfies \eqref{eq:peak}, hence is a peak. Furthermore, for any consecutive peaks $i<i+g$ and $0\le j<g$, choosing $r_0$ maximizing $\Phi_{i+j}(r)$ forces either $r_0\le i$ or $r_0\ge i+g$: in the first case, $\Phi_{i+j}(r_0)\ge\Phi_{i+j}(i+j)$ and \eqref{eq:peak} at $i$ give $w_{i+j}\le w_{r_0}2^{-.99(i-r_0)}2^{-.99 j}\le w_i 2^{-.99 j}$, while in the second case \eqref{eq:peak} at $i+g$ gives $w_{i+j}\le w_{i+g}2^{-.1(g-j)}$. Thus
\begin{equation}\label{eq:peak-decay}
 w_{i+j}\le \max\bigl\{w_i 2^{-.99 j},\,w_{i+g}2^{-.1(g-j)}\bigr\}\qquad (0\le j<g),
\end{equation}
omitting the second term if there is no peak beyond $i$.

\begin{lemma}[Mass forced by a long gap]\label{lem:longgap}
There exist absolute constants $k_0\ge 1$ and $c>0$ with the following property. Whenever $i$ is a peak, $k\ge k_0$ is an integer, and
\[
 A=w_i\le 2^{.001 k},\qquad w_{i+j}\le 2A\,2^{-.99 j}\quad (1\le j\le k),
\]
we have $\sum_{-10k\le j\le k} w_{i+j}\ge ck$.
\end{lemma}

\begin{proof}
Rescale $m$ by $2^{-i}$ and translate band indices so $i=0$, keeping $k$ and all finite cutoffs fixed before taking $m\to\infty$ (so $m/p\to 0$; the new window constant in \eqref{eq:window-hyp} may depend on $i$, which enters only the tail as $P\to\infty$). Let $Y_j$ be the Fourier projection of $f$ onto $A_j$, and set
\[
 h=\lfloor .15 k\rfloor,\qquad Y=\sum_{j=-10k}^k Y_j,\qquad U=\sum_{j=-10k}^h Y_j,\qquad W=Y-U.
\]
From $\|Y_j\|_\infty\le w_j+o(1)$, $m\|Y_j\|_2^2\le 2^{j+1}(w_j+o(1))$, the left side of \eqref{eq:peak} for $j<0$, and the hypothesis for $1\le j\le k$, summing geometric series gives
\begin{align}
 m\|U\|_2^2\le m\|Y\|_2^2 &\le C A\,2^{.01 k}+o(1)\le 2^{.02 k}+o(1),\label{eq:gap-V}\\
 \|W\|_\infty &\le C A\,2^{-.99 h}+o(1)\le 2^{-.14 k}+o(1),\label{eq:gap-W}
\end{align}
for $k\ge k_0$.

Let $F(v)=e(v)-\E e(v)$ and let $Q$ be the orthogonal projection deleting $\mathcal W=\bigcup_{h<j\le k}A_j$. We claim that
\begin{equation}\label{eq:gap-phase}
 \limsup_{m\to\infty}m\|QF(Y)\|_2^2\le 2^{-.08 k}.
\end{equation}
Set $\delta=2^{-.20 k}$ and $D=2^{.16 k}$. Using $|e(y)-1-2\pi iy|\le 2\pi^2 y^2$, for every $r\neq 0$ outside $\mathcal W$ we have $|\widehat{QF(Y)}(r)|\le 2\pi\,2^{h+1}/m+2\pi^2\|Y\|_2^2\le D/m$, and $D^2=2^{.32 k}\ge m\|Y\|_2^2/\delta$ eventually by \eqref{eq:gap-V}. Fix $P>10k$, take $M$ to be the projection onto $\bigcup_{-P\le j\le P}(B_j\setminus A_j)$, $H$ onto $\bigcup_{k<j\le P}A_j\cup\bigcup_{j>P}B_j$, and $R$ the remaining nonzero modes. Exactly as in \eqref{eq:noise-class-high}, with $n=\lfloor\delta m\rfloor$ and $D_H=\sum_i H_{X_i}+m^{-1/2}Z_3$,
\[
 \limsup_{m\to\infty}\Bigl(\frac{|\supp\widehat H|}{m}+\frac{I(X;D_H)}{m}\Bigr)\ll (1+k)A\,2^{-.90 k}+o_P(1),\qquad
 \limsup_{m\to\infty}m\|R\|_2^2\ll A\,2^{-.10 k}+o_P(1),
\]
using $w_j\le A 2^{.1 j}$ for $j>k$ and $w_{-j}\le A 2^{.99 j}$ for $j>10k$, where $o_P(1)\to 0$ as $P\to\infty$. Applying Proposition~\ref{prop:noise-phase} directly with $Z=QF(Y)$, $\widetilde H=D_H$, and $\epsilon^2=|\supp\widehat H|/m+n\|R\|_2^2$ (note that $\delta^{-1}(n\|R\|_2^2)\le m\|R\|_2^2$ cancels $\delta$), dividing \eqref{eq:phase-main} by $\delta$, and letting $m\to\infty$ followed by $P\to\infty$ yields
\[
 \limsup_{m\to\infty} m\|QF(Y)\|_2^2\le C\bigl(\delta 2^{.04 k}+A 2^{-.10 k}+(\delta^{-1}+D^2)(1+k)A 2^{-.90 k}\bigr)\le 2^{-.08 k}
\]
for $k\ge k_0$, proving \eqref{eq:gap-phase}.

Next, $|e(U+W)-e(U)-2\pi i W|\le C|W|(|U|+|W|)$ together with \eqref{eq:gap-V}--\eqref{eq:gap-W} bounds $m\|e(U+W)-e(U)-2\pi i W\|_2^2\le C2^{-.26 k}+o(1)$. Since $QW=0$, \eqref{eq:gap-phase} implies $\limsup m\|QF(U)\|_2^2\le 2\cdot 2^{-.08 k}$. On $\mathcal W$, $U$ has zero Fourier coefficient, so $|\widehat{F(U)}(r)|\le 2\pi^2\|U\|_2^2$, while $|\mathcal W|/m\le \sum_{j=h+1}^k 2^{-j}w_j+o(1)\ll A2^{-1.99 h}+o(1)$; thus $m\|(I-Q)F(U)\|_2^2\ll A(2^{.02 k})^2 2^{-1.99 h}+o(1)\ll 2^{-.25 k}+o(1)$. Together with $|1-\E e(U)|\le 2\pi^2\|U\|_2^2$, rounding $U$ pointwise to a nearest integer $g:G\to\Z$ yields
\begin{equation}\label{eq:gap-integer}
 \limsup_{m\to\infty} m\|g-U\|_2^2\le \limsup_{m\to\infty} m\|e(U)-1\|_2^2\le 2^{-.07 k}.
\end{equation}

Finally, $\|g\|_2^2\le 2\|U\|_2^2+2\|g-U\|_2^2\le 2^{.021 k}/m<1/2$ eventually, so $0$ is the unique most frequent value of $g$ and $m(g)/p=\Pr(g\neq 0)$. Since $m\|Y_0\|_2^2\ge w_0-o(1)=A-o(1)$, $A\ge c_*$, and $U-Y_0\perp Y_0$, \eqref{eq:gap-integer} gives $\langle g,Y_0\rangle\ge \|Y_0\|_2^2-\|g-U\|_2\|Y_0\|_2\ge A/(2m)$ eventually. Using $\|Y_0\|_\infty\le A+o(1)$ and Cauchy--Schwarz on $\langle g,Y_0\rangle=\E[gY_0\one_{\{g\neq 0\}}]$, we obtain
\[
 \frac{m(g)}{p}=\Pr(g\neq 0)\ge \frac{\langle g,Y_0\rangle^2}{\|g\|_2^2\|Y_0\|_\infty^2}\ge \frac{2^{-.025 k}}{m}.
\]
For integers $.03k\le d\le .05k$, put $s_d=\lceil m2^d\rceil$. Because $m/p\to 0$, $s_d\le p$ eventually and $s_d m(g)/p\ge 2^{.005 k}\ge 1$, so Proposition~\ref{prop:scales} yields $L_{s_d}(g)\ge (\log 2)/60$. Since $x\mapsto\sqrt{\log(1+x^2)}$ is $1$-Lipschitz on $\R$, Minkowski's inequality gives $|\sqrt{L_{s_d}(g)}-\sqrt{L_{s_d}(U)}|\le \sqrt{s_d}\|g-U\|_2\le 2^{-.01 k}+o(1)$ by \eqref{eq:gap-integer}. Hence $\liminf_{m\to\infty} L_{s_d}(U)$ is bounded below by a positive absolute constant for each $d$. Summing over $d$ and noting $\sum_{d\in\Z}L_{s_d}(U)\ll \sum_{r\in G}|\widehat U(r)|$ by geometric decay around each coefficient $b_r$ yields $\sum_{j=-10k}^h w_j\ge ck$, proving the lemma.
\end{proof}

\begin{proposition}[Linear mass growth and finite profile count]\label{prop:profile-cost}
Every nonempty isolated profile $(w_j)_{j\in\Z}$ as above satisfies
\[
 \sum_{|j|\le 2N} w_j\ge cN
\]
for an absolute constant $c>0$ and all sufficiently large $N$ depending on that profile. Consequently, if a disjoint collection of such profiles satisfies $\sum_{|j|\le N}\sum_\nu w_j^{(\nu)}\le B_0(N+1)$ for all $N\ge 0$, then the number of profiles is $O(B_0)$.
\end{proposition}

\begin{proof}
Fix a peak $i_0$ of the profile and take $N>|i_0|$ large. Partition $[i_0,N]$ into intervals between consecutive peaks, clipping the final interval at $N$. We claim that, apart from at most one clipped final interval of length $O_B(\log(2+N))$, every interval $[i,i+l]$ of positive length in this partition is contained in an interval inside $[-2N,2N]$ of length at most $3l$ carrying mass at least $cl$ for an absolute $c>0$.

Choose an absolute integer $l_0\ge 100k_0$ large enough that $2^{-.069 l_0}\le 2c_*$. If $l\le l_0$, the peak $i$ alone gives mass $w_i\ge c_*\ge (c_*/l_0)l$ inside $[i,i+l]\subset[-2N,2N]$. Otherwise put $k=\lfloor l/100\rfloor\ge k_0$. If $A=w_i>2^{.001 k}$, the single index $i$ already carries mass $\gg l$. If the next peak $i+g$ exists ($g\ge l$) and $w_{i+g}>2^{.02 g}$, then: when $g\le 2l$, enlarging to $[i,i+g]$ keeps the interval inside $[-2N,2N]$ (there are only finitely many fixed peaks between $i_0$ and $0$) with length $g\le 2l$ and mass $w_{i+g}\gg g\ge l$; when $g>2l$, the interval must have been clipped ($i+l=N$), so polynomial growth $2^{.02 g}<w_{i+g}=O_B(1+N+g)$ forces $g=O_B(\log(2+N))$, whence $l<g/2=O_B(\log(2+N))$, and we discard this single final interval.

In every remaining case, $A\le 2^{.001 k}$ and either there is no peak after $i$ or $w_{i+g}\le 2^{.02 g}$. By \eqref{eq:peak-decay}, $A\ge c_*$, and $2^{-.069 g}\le 2^{-.069 l_0}\le 2c_*$, we have $w_{i+j}\le 2A\,2^{-.99 j}$ for all $1\le j\le k\le g/100$ (since $.02g-.1(g-j)\le -.079g\le -.069g-.99j$). Lemma~\ref{lem:longgap} on $[i-10k,i+k]$ enlarged to $[i-10k,i+l]\subset[-2N,2N]$ gives length $l+10k\le 3l$ and mass $\ge ck\gg l$, proving the claim.

Select a maximal disjoint subfamily of the resulting covering intervals greedily in decreasing order of length. Their $3$-fold concentric dilates cover all retained intervals of $[i_0,N]$, whose union has length $N-o(N)$, so the disjoint selected intervals have total length $\gg N$ and yield $\sum_{|j|\le 2N}w_j\ge cN$. For the last assertion, apply this bound to any finite subset of $M$ profiles and send $N\to\infty$ to obtain $M\cdot c\lfloor N/2\rfloor\le B_0(N+1)$, forcing $M=O(B_0)$.
\end{proof}

\section{From mixed differences to sums of sawtooth functions}\label{sec:saw-inverse}

Sections~\ref{sec:profiles}--\ref{sec:gaps} bound the number of active spectral classes by $O(K)$, and Lemma~\ref{lem:profile-shift} supplies random shift distributions that nearly annihilate each class individually. Taking a product of $n$ independent such difference operators $\delta_{h_1}\cdots\delta_{h_n}$ will therefore drive the scale energy of $a$ below the threshold of Proposition~\ref{prop:scales}, forcing $\delta_{h_1}\cdots\delta_{h_n}a$ to be nearly constant. Before combining these ingredients in Section~\ref{sec:join}, we isolate the purely physical-space integration problem on $G=\Z/p\Z$: if random independent mixed differences usually annihilate a bounded integer-valued function $a$ outside $O(t)$ points, what structure must $a$ itself have?

Following Alsalem's strategy on $\Z$~\cite[Lemma~2.21]{Alsalem2026}, we first convert random shifts into deterministic intervals of shifts along well-defined directions. However, integrating a localized difference on a cyclic group differs fundamentally from $\Z$: because $\sum_{x\in G}\delta_d F(x)=0$, a point-mass difference $-\one_{\{z\}}$ must carry a compensating uniform drift $1/p$, whose primitive is the sawtooth function
\[
 S_{d,z}(x)=\frac{[(x-z)d^{-1}]_p}{p},\qquad
 P_d(t)=\{nd:n\in\Z,\ |n|\le t\},
\]
for $d\in G\setminus\{0\}$ and $z\in G$, where $[u]_p\in\{0,\ldots,p-1\}$ and $|u|_p=\min([u]_p,[-u]_p)$. Write $\tau_h F(x)=F(x-h)$ and $\delta_h=1-\tau_h$.

\begin{theorem}[Mixed difference criterion]\label{thm:saw-inverse}
Fix a nonnegative integer $n$ and constants $B,L,\Lambda\ge 1$, $0<r\le 1$. There exist $C,t_0>0$ depending only on $n,B,L,\Lambda,r$ with the following property. Let $p$ be prime, $t\ge t_0$, and let $a:G\to\Z$ satisfy $\|a\|_\infty\le B$. Suppose independent $G$-valued random variables $h_1,\ldots,h_n$ have point probabilities at most $L/t$ and obey
\begin{equation}\label{eq:saw-random}
 \Pr\bigl(m(\delta_{h_1}\cdots\delta_{h_n}a)\le \Lambda t\bigr)\ge r.
\end{equation}
Then there exist $0\le s\le n$ and nonzero steps $d_1,\ldots,d_s\in G\setminus\{0\}$ together with a function
\begin{equation}\label{eq:saw-sum}
 F(x)=c+\sum_{i=1}^s\sum_{\ell=1}^{N_i}e_{i\ell}S_{d_i,z_{i\ell}}(x),\qquad
 e_{i\ell}\in\{-1,1\},\qquad |c|+\sum_{i=1}^s N_i\le C,
\end{equation}
that is integer valued on all of $G$ and agrees with $a$ outside at most $Ct$ points. In particular, $c\in p^{-1}\Z$ and $\sum_{i,\ell}e_{i\ell}d_i^{-1}=0$ in $G$. Hypothesis~\eqref{eq:saw-random} holds in particular if, with probability at least $r$, the squared counting $\ell^2(G)$ norm $\|\delta_{h_1}\cdots\delta_{h_n}a\|_{\ell^2}^2$ is at most $\Lambda t$ (including for $n=0$, as $m(a)\le \|a\|_{\ell^2}^2$ for integer-valued $a$).
\end{theorem}

\subsection{Intersections and approximate periods}
A progression of step $d\neq 0$ is a set of consecutive elements in the cyclic order $0,d,\ldots,(p-1)d$. Measure the arithmetic proximity of two nonzero steps $d,e\in G\setminus\{0\}$ by the height
\[
 H(d,e)=\min\bigl\{\max(|u|,|v|):(u,v)\in\Z^2\setminus\{(0,0)\},\ ud=ve\text{ in }G\bigr\}.
\]

\begin{lemma}[Intersection of progressions]\label{lem:saw-intersection}
Two progressions in $G$ of steps $d,e\in G\setminus\{0\}$ and lengths at most $U\le p$ have intersection of size at most $2+2U^2/p+U/H(d,e)$.
\end{lemma}

\begin{proof}
Index pairs $(u,v)\in[0,U-1]^2$ realizing $z_1+ud=z_2+ve$ lie in a translate of the lattice $\Lambda=\{(u,v)\in\Z^2:ud=ve\}$, which has covolume $p$ because $p$ is prime and $d,e\neq 0$. If the $n$ intersection points are collinear, consecutive differences along the line lie in $\Lambda\setminus\{(0,0)\}$, so projecting onto the coordinate with larger span leaves at most $1+(U-1)/H(d,e)$ points. Otherwise, their convex hull is a lattice polygon in $[0,U-1]^2$ of area at most $U^2$; any planar triangulation using all $n$ points as vertices has $T=2n-k-2\ge n-2$ triangles (where $k\le n$ is the number of hull vertices), each of area at least $p/2$, giving $n\le 2+2U^2/p$.
\end{proof}

For a set $S$ containing $0$, write $jS$ for its $j$-fold sumset; for $v:G\to\Z$, write $D_v(x)=|\supp\delta_x v|$, which is subadditive: $D_v(x+y)\le D_v(x)+D_v(y)$ and $D_v(-x)=D_v(x)$.

\begin{lemma}[Approximate periods from small differences]\label{lem:saw-periods}
Fix $B,\Lambda\ge 1$ and $\lambda,\xi>0$. There exist constants $M,C,t_0>0$ (with $C\in\Z_{\ge 1}$) depending only on $B,\Lambda,\lambda,\xi$ such that if $t\ge t_0$, $v:G\to\Z$ satisfies $\|v\|_\infty\le B$ and $m(v)>Mt$, and $S=-S\subseteq G$ contains $0$ with $|S|\ge\lambda t$ and $D_v(x)\le\Lambda t$ ($x\in S$), then there exist a subset $S'\subseteq S$ with $|S\setminus S'|\le\xi t$ and a step $d\in G\setminus\{0\}$ such that $S'$ lies in a progression of step $d$ and length at most $Ct$, and $P_d(t)\subseteq C(S-S)$.
\end{lemma}

\begin{proof}
Assume by contradiction a sequence of counterexamples with $t\to\infty$, $m=m(v)$ satisfying $m/t\to\infty$, and the conclusion failing for every fixed $C$. Setting $\beta=1/(2\lceil B\rceil+1)$, pigeonholing the values of $v$ gives $m\le(1-\beta)p$. Let $E\subseteq G$ be the complement of a largest level set of $v$, so $|E|=m$. Put $R=\lfloor\beta m/(4\Lambda t)\rfloor\to\infty$. For any $x\in RS$, $D_v(x)\le R\Lambda t\le \beta m/4$, and every $y\in E\setminus(E+x)$ lies in $\supp\delta_x v$, so $|E\cap(E+x)|\ge m-D_v(x)\ge(1-\beta/4)m$. Summing over $x\in RS$ yields $|RS|(1-\beta/4)m\le m^2$, whence $|RS|\le m/(1-\beta/4)<p$.

Since $S$ is symmetric and $|S|\ge\lambda t\to\infty$, it contains a nonzero element and hence generates $G$. A shortest path $0=x_0,x_1,\ldots,x_L$ in $\mathrm{Cay}(G,S)$ to a vertex $x_L\notin RS$ has length $L\ge R+1$. For $1\le j\le R/2$, the translates $x_{k(2j+1)}+jS$ ($0\le k\le \lfloor(R-j)/(2j+1)\rfloor$) lie inside $RS$ and are pairwise disjoint by shortest-path minimality; counting them gives
\begin{equation}\label{eq:saw-linear}
 |jS|\ll \frac{j}{R}|RS|\ll_{B,\Lambda} jt \qquad (1\le j\le R/2).
\end{equation}
In particular $|S|\asymp t$ (also in $\lambda$). Choose integers $j\to\infty$ with $j=o(R)$ (so $jt=o(m)=o(p)$), and set $\phi(q)=|S|^{-1}\sum_{x\in S}e_q(x)$. Because the $j$-fold convolution of uniform measure on $S$ is supported on $jS$, Cauchy--Schwarz and Parseval give
\[
 \frac{1}{|jS|}\le \frac{1}{p}\sum_{q\in G}|\phi(q)|^{2j}\le \frac{1}{p}+\frac{1}{|S|}\max_{q\neq 0}|\phi(q)|^{2j-2}.
\]
By \eqref{eq:saw-linear} and $jt=o(p)$, we get $\max_{q\neq 0}|\phi(q)|^{2j-2}\gg 1/j$, so some $q\neq 0$ has $|\phi(q)|=1-o(1)$. Thus $|S|^{-1}\sum_{x\in S}|e_q(x)-\phi(q)/|\phi(q)||^2=o(1)$; removing $o(t)$ points leaves $S'\subseteq S$ whose image $qS'$ lies in a cyclic arc of length $o(p)$.

Lift $qS'$ to $\Z$, subtract its least element, and divide by the positive greatest common divisor $g$ of its differences ($0<g<p$), producing a set $A\subset\Z_{\ge 0}$ with $|A|\ge\lambda t/2$, $0,D:=\max A\in A$, and $\gcd A=1$. Put $T=A-A$. For any fixed integer $N\ge 1$, no wrap-around modulo $p$ occurs in $2NT$ eventually, so \eqref{eq:saw-linear} gives $|2NT|\le |4NS|\le C_1 Nt$ with $C_1$ independent of $N$. Writing $\bar T$ for the image of $T$ in $\Z/D\Z$, each residue in $N\bar T$ produces $N+1$ distinct elements of $2NT$ via shifts by $0,D,\ldots,ND$, so $|N\bar T|\le C_1 t$. Yet $\bar T$ is symmetric, generates $\Z/D\Z$, and contains the image of $A\setminus\{D\}$, so $|\bar T|\ge |A|-1$. If $N\bar T\neq\Z/D\Z$, the same shortest-path disjointness argument with $j=1$ in $\Z/D\Z$ gives $|N\bar T|\ge (N/3)|\bar T|$, a contradiction once $N$ is large enough in terms of $C_1,\lambda$. Hence $N\bar T=\Z/D\Z$ and $D\le C_1 t$. Since also $D\ge\lambda t/2-1$, every integer $u$ with $|u|\le t$ can be written as a representative in $NT$ corrected by $O_{C_1,\lambda}(1)$ copies of $\pm D\in T$. Setting $d=q^{-1}g$ in $G$ completes the proof.
\end{proof}

\subsection{Fixing the directions}

\begin{lemma}[Reduction to deterministic shift directions]\label{lem:saw-fix}
Along any sequence satisfying \eqref{eq:saw-random} with fixed parameters, $t\to\infty$, and $t=o(p)$, after passing to a subsequence there exist $0\le s\le n$ and nonzero steps $d_1,\ldots,d_s\in G\setminus\{0\}$ at each index such that
\begin{equation}\label{eq:saw-deterministic}
 m(\delta_{u_1}\cdots\delta_{u_s}a)\ll t \qquad \text{for all } u_i\in P_{d_i}(t),
\end{equation}
uniformly over the subsequence and the shifts $u_i$.
\end{lemma}

\begin{proof}
We allow already fixed directions $e_1,\ldots,e_b\in G\setminus\{0\}$ in the hypothesis---meaning \eqref{eq:saw-random} holds with $a$ replaced by $\delta_{v_1}\cdots\delta_{v_b}a$ simultaneously for all $v_i\in P_{e_i}(t)$ on a single event of probability at least $r$---and induct on $n$, eliminating one random shift at the cost of at most one fixed direction. For $n=0$ there is nothing to show.

For $n\ge 1$, put $H=(h_2,\ldots,h_n)$ and $w_{H,v}=\delta_{h_2}\cdots\delta_{h_n}\delta_{v_1}\cdots\delta_{v_b}a$, all uniformly bounded by $B':=2^{n-1+b}B$. For large indices ($t=o(p)$), any mean-zero integer function $g$ bounded by $2B'$ with $m(g)\le\Lambda t$ satisfies $\supp g=m(g)\le\Lambda t$ (a nonzero constant value cannot be canceled by at most $\Lambda t$ exceptions). Letting $\mu$ be the law of $h_1$ and $S_H=\{x\in G: D_{w_{H,v}}(x)\le\Lambda t\text{ for all }v\}$, we have $0\in S_H=-S_H$ and $\E_H\mu(S_H)\ge r$, so $\Pr_H(\mu(S_H)\ge r/2)\ge r/2$.

Apply Lemma~\ref{lem:saw-periods} with $B',\Lambda,\lambda=r/(2L),\xi=r/(4L)$. If $\Pr_H(\forall v,\,m(w_{H,v})\le Mt)\ge r/4$, we simply drop $h_1$. Otherwise, on an event $E_1$ of probability at least $r/4$, we have $|S_H|\ge\lambda t$ (since $\mu(x)\le L/t$) and $m(w_{H,v_0})>Mt$ for some $v_0$. On $E_1$, Lemma~\ref{lem:saw-periods} gives $S'_H\subseteq S_H$ with $\mu(S'_H)\ge r/4$ lying in a progression of length $O(t)$ and step $d_H\neq 0$, and $P_{d_H}(t)\subseteq C(S_H-S_H)$, whence subadditivity gives $D_{w_{H,v}}(u)\ll t$ for all $u\in P_{d_H}(t)$ and \emph{every} $v$. Conditioning $H$ on $E_1$ and taking an independent conditional copy $H'$, Cauchy--Schwarz yields $\E_{H,H'}\mu(S'_H\cap S'_{H'})\ge (r/4)^2$. Fixing $H'$ so that $|S'_H\cap S'_{H'}|\gg t$ with conditional probability bounded below, Lemma~\ref{lem:saw-intersection} forces $H(d_H,d_{H'})\ll 1$, so $d_H$ takes only boundedly many values there. Choosing the most frequent value of $d_H$ adds one fixed step while preserving positive probability, completing the induction. Since $s\in\{0,\ldots,n\}$ is bounded, passing to a subsequence fixes $s$.
\end{proof}

\subsection{Integration in one direction}
Take any sequence with $t\to\infty$ and $t=o(p)$, and fix a nonprincipal ultrafilter $\mathcal U$ on $\mathbb N$; properties holding on a set of indices in $\mathcal U$ are said to hold \emph{almost always}, and $O,o,\lim_{\mathcal U}$ are taken along $\mathcal U$. Let $\cG=G^{\mathbb N}/\mathcal U$ be the abelian group of sequences in $G$ modulo $\mathcal U$-a.e.\ equality. For a step $d=(d_k)\in\cG$ with $d_k\neq 0$ almost always, put
\[
 \Delta_d=\{h\in\cG : |h d^{-1}|_p=O(t)\},
\]
a subgroup of $\cG$. Consider sequences of uniformly bounded functions $F:G\to\R$ satisfying, at each index,
\begin{equation}\label{eq:saw-phase}
 \exp\bigl(2\pi i F(x)\bigr)=\exp(2\pi i\theta)\exp(2\pi i r x/p)\qquad (x\in G)
\end{equation}
for some $\theta\in\R$ and $r\in G$. These form an additive group containing integer-valued functions and the $S_{d,z}$. Let $\cV$ be its quotient by sequences that are almost always constant outside $O(t)$ points (the constant may vary with the index). Translations by $\cG$ act on $\cV$, equalities in $\cV$ hold with zero tolerance off $O(t)$ exceptions, and for any $h\in\cG$, $\delta_h F(x)-\delta_h F(x')\in\Z$ everywhere by \eqref{eq:saw-phase}.

Let $\cV_d\subseteq\cV$ be the subgroup generated by finite integer combinations of $S_{d,z}$ ($z\in\cG$). From the basic cyclic difference identity
\begin{equation}\label{eq:saw-diff}
 \delta_d S_{d,z}(x)=\frac1p-\one_{\{z\}}(x),
\end{equation}
every element of $\cV_d$ is fixed by $\Delta_d$; moreover, comparing $\delta_d$ and means gives the interval identity
\[
 S_{d,z+kd}(x)-S_{d,z}(x)=\one_{\{z,z+d,\ldots,z+(k-1)d\}}(x)-\frac kp\qquad (0\le k<p).
\]

\begin{lemma}[Characterization of $\cV_d$]\label{lem:saw-one}
The subgroup of $\cV$ fixed by $\Delta_d$ is precisely $\cV_d$.
\end{lemma}

\begin{proof}
Suppose $F\in\cV$ is fixed by $\Delta_d$. Selecting at each index $k$ a maximizer $n_k\in[-t_k,t_k]\cap\Z$ of $m(\delta_{n d_k}F_k)$ produces a sequence $h=(n_k d_k)\in\Delta_d$ (since $t=o(p)$), so $\delta_h F=0$ in $\cV$ yields a uniform constant $C$ with $\max_{|n|\le t}m(\delta_{nd}F)\le Ct$ almost always. For large indices ($2Ct<p$), let $a_n$ be the unique majority value of $\delta_{nd}F$. Because $\delta_{nd}F$ is uniformly bounded and has mean zero, $|a_n|\ll t/p$. Outside three exceptional sets ($3Ct<p$), $\delta_{(n+k)d}F=\delta_{nd}F+\tau_{nd}\delta_{kd}F$ gives $a_{n+k}=a_n+a_k$ for $|n|,|k|,|n+k|\le t$, so $a_n=n a_1$ and (evaluating at $n=\lfloor t\rfloor$) $|a_1|\ll 1/p$. By \eqref{eq:saw-phase}, $j:=pa_1$ is a bounded integer congruent to $rd\pmod p$, hence constant along $\mathcal U$.

Subtracting $jS_{d,0}$ and a bounded constant from $F$ leaves a uniformly bounded integer-valued function $b:G\to\Z$ satisfying $D_b(nd)\ll t$ for all $|n|\le t$ by \eqref{eq:saw-diff}; hence the number of ordered pairs in the cyclic $d$-order at distance at most $t$ where $b$ takes distinct values is $O(t^2)$. Partition the $d$-order into $\lceil 4p/t\rceil$ consecutive blocks $W$ of lengths in $[t/6,t/3]$. On each block $W$, let $b_W$ be a most frequent value of $b$ and $m_W$ the count of other values. Because all pairs inside $W$ have $d$-distance $\le t/3\le t$, $W$ contains at least $|W|m_W$ unequal ordered pairs, so $\sum_W m_W=O(t)$. Since $b$ takes boundedly many integer values, adjacent blocks with $b_W\neq b_{W'}$ contribute $\gg t^2$ unequal ordered pairs at distance $\le 2t/3\le t$, allowing only $O(1)$ such boundaries. Merging blocks of equal $b_W$ shows that $b$ agrees off $O(t)$ points with a bounded integer step function on $O(1)$ cyclic intervals, whose class lies in $\cV_d$ by the interval identity.
\end{proof}

\subsection{Jump locations and separation of directions}
Write $\Z^{(X)}$ for the group of finitely supported integer functions on $X$, and $[z]\in\cG/\Delta_d$ for the coset of $z$ modulo $\Delta_d$.

\begin{lemma}[Jump isomorphism]\label{lem:saw-jump}
There is a translation-equivariant group isomorphism
\[
 J_d:\cV_d\longrightarrow \Z^{(\cG/\Delta_d)},\qquad S_{d,z}\longmapsto \one_{\{[z]\}}.
\]
\end{lemma}

\begin{proof}
Shifting $z$ inside $\Delta_d$ alters $S_{d,z}$ by a constant off $O(t)$ points, so the inverse map is well defined, equivariant, and surjective. For injectivity, if $F=\sum_{\ell=1}^N c_\ell S_{d,z_\ell}$ (with distinct cosets $[z_\ell]$) vanishes in $\cV$, choose two consecutive points in the $d$-order avoiding the $O(t)$ exceptional set and all $z_\ell$; then \eqref{eq:saw-diff} gives $\sum_\ell c_\ell=0$. If $N\ge 2$, consecutive jump points $z_\ell$ are separated by gaps whose ratio to $t$ tends to $\infty$ along $\mathcal U$, so each gap contains a nonexceptional point; telescoping \eqref{eq:saw-diff} between consecutive gaps forces $c_\ell=0$ for each $\ell$.
\end{proof}

Call two steps $d,e$ \emph{separated} if $H(d,e)\to\infty$ along $\mathcal U$ (equivalently, $ud\neq ve$ almost always for all fixed $(u,v)\in\Z^2\setminus\{(0,0)\}$).

\begin{lemma}[Direct sum for separated directions]\label{lem:saw-direct}
If $d_1,\ldots,d_s$ are pairwise separated, the sum $\sum_{i=1}^s\cV_{d_i}\subseteq\cV$ is direct.
\end{lemma}

\begin{proof}
Suppose $\sum_{i=1}^s F_i=0$ in $\cV$ with $F_i=\sum_\ell c_{i\ell}S_{d_i,z_{i\ell}}\in\cV_{d_i}$ (finitely many fixed coefficients $c_{i\ell}\in\Z$). Taking the normalized Fourier transform of \eqref{eq:saw-diff} gives
\begin{equation}\label{eq:saw-fourier}
 \widehat S_{d,z}(r)=-\frac{\exp(-2\pi irz/p)}{p(1-\exp(-2\pi ird/p))}\qquad (r\neq 0).
\end{equation}
Fix $i$ and a nonzero integer $q$, and evaluate at $r=qd_i^{-1}$. Since $\sum_j F_j$ is constant off $O(t)$ points (with $t=o(p)$), the total Fourier transform satisfies $\sum_j \widehat F_j(r)=O(t/p)=o(1)$. Every $F_j$ ($j\neq i$) contributes $o(1)$ by \eqref{eq:saw-fourier} because $|qd_j d_i^{-1}|_p\to\infty$, whereas $p(1-\exp(-2\pi iq/p))\to 2\pi iq$. Setting $\theta_{i\ell}=\lim_{\mathcal U}[z_{i\ell}d_i^{-1}]_p/p\in\R/\Z$ yields $\sum_\ell c_{i\ell}\exp(-2\pi iq\theta_{i\ell})=0$ for all $q\ge 1$. An invertible Vandermonde system on the distinct limits forces the sum of coefficients in each limit class to be zero.

Consequently, subtracting a constant leaves $F_i$ equal to a bounded integer step function $b_i$ supported on $O(1)$ cyclic intervals of the $d_i$-order of total length $o(p)$, while $\sum_i b_i=0$ off $O(t)$ points. If $U:=\max_i|\supp b_i|$ satisfied $U/t\to\infty$ along $\mathcal U$, Lemma~\ref{lem:saw-intersection} (with $U=o(p)$) would bound $|\supp b_i\cap\supp b_j|=o(U)$ for every $j\neq i$, leaving $U-o(U)$ points in the largest support untouched by any other $b_j$ and contradicting $\supp(\sum b_i)=O(t)$. Hence $U=O(t)$ and every $F_i$ vanishes in $\cV$.
\end{proof}

\begin{lemma}[Free $\Z^2$-actions on coset spaces]\label{lem:saw-independent}
For separated steps $d,e$, there exist $h,h'\in\Delta_e$ whose images in $\cG/\Delta_d$ generate a free abelian group of rank two.
\end{lemma}

\begin{proof}
Sampling $h,h'$ independently and uniformly in $P_e(t)$, for any fixed $(u,v)\in\Z^2\setminus\{(0,0)\}$ and $C>0$, Lemma~\ref{lem:saw-intersection} (conditioning on $h'$ when $u\neq 0$, using $ue$ separated from $d$) gives $\Pr(uh+vh'\in P_d(Ct))=o(1)$. Thus for every fixed $K\ge 1$, almost always there exists a pair $(h,h')\in P_e(t)^2$ avoiding $uh+vh'\in P_d(Kt)$ for all $0<\max(|u|,|v|)\le K$. Picking the largest valid $K$ (at most the sequence index) at each index gives $K\to\infty$ along $\mathcal U$, yielding the claim.
\end{proof}

\subsection{Integrating a mixed difference}

\begin{lemma}[Cocycle integration]\label{lem:saw-cocycle}
Let an abelian group $D$ act on $X$ by translations, and suppose $h,h'\in D$ generate a free $\Z^2$-action on $X$. Any map $b:D\to\Z^{(X)}$ satisfying $\delta_u b(v)=\delta_v b(u)$ for all $u,v\in D$ has the form $b(u)=\delta_u w$ ($u\in D$) for some $w\in\Z^{(X)}$.
\end{lemma}

\begin{proof}
On each $\langle h,h'\rangle$-orbit, identify finitely supported integer functions with $\Z[x^{\pm 1},y^{\pm 1}]$, where $\tau_h,\tau_{h'}$ act as multiplication by $x,y$. The cocycle identity gives $(1-x)b(h')=(1-y)b(h)$. Setting $x=1$ forces $b(h)(1,y)=0$, so $b(h)=(1-x)w$ for an integer Laurent polynomial $w$ (zero on orbits missing $\supp b(h)$), giving $w\in\Z^{(X)}$ with $b(h)=\delta_h w$. Then $\delta_h(b(u)-\delta_u w)=\delta_u(b(h)-\delta_h w)=0$, and $\delta_h$ is injective on $\Z^{(X)}$ because $h$ acts freely.
\end{proof}

\begin{proposition}[Integration in $\cV$]\label{prop:saw-integrate}
Suppose $F\in\cV$ satisfies
\begin{equation}\label{eq:saw-quotient}
 \delta_{u_1}\cdots\delta_{u_s}F=0 \qquad (u_i\in\Delta_{d_i},\ 1\le i\le s).
\end{equation}
Then $F\in\sum_{e}\cV_e$ for at most $s$ pairwise separated steps $e$.
\end{proposition}

\begin{proof}
First, if $d_i,d_j$ are not separated, there exist fixed $a,b\in\Z\setminus\{0\}$ with $ad_i=bd_j=:e$ almost always, so $\Delta_e\subseteq\Delta_{d_i}\cap\Delta_{d_j}$. Restricting both shifts to $\Delta_e$ and writing $W$ for the result of applying the other $s-2$ differences to $F$, we have $\delta_h^2 W=0$ in $\cV$ for all $h\in\Delta_e$. Hence $\tau_h(\delta_h W)=\delta_h W$ in $\cV$, and telescoping yields $\delta_{Nh}W=N\delta_h W$ in $\cV$ for every fixed integer $N\ge 1$. Choosing a uniformly bounded representative of $W$ and $N>4\|W\|_\infty$, outside $O(t)$ points $N\delta_h W$ and $\delta_{Nh}W$ differ by a constant, so the oscillation of $\delta_h W$ there is at most $4\|W\|_\infty/N<1$. Since values of $\delta_h W$ differ by integers by \eqref{eq:saw-phase}, $\delta_h W=0$ in $\cV$, reducing the number of directions by one.

We may therefore assume $d_1,\ldots,d_s$ are pairwise separated, and induct on $s$ to show $F\in\sum_{i=1}^s\cV_{d_i}$ (the cases $s=0$ and $s=1$ being trivial and Lemma~\ref{lem:saw-one}, respectively). For $D=\Delta_{d_s}$, the induction hypothesis gives for each $u\in D$ a decomposition $\delta_u F=\sum_{i<s}P_i(u)$ with $P_i(u)\in\cV_{d_i}$, unique by Lemma~\ref{lem:saw-direct}. Since each $\cV_{d_i}$ is translation invariant and $\delta_u\delta_v F=\delta_v\delta_u F$, we have $\delta_u P_i(v)=\delta_v P_i(u)$ for every $i<s$. Applying Lemma~\ref{lem:saw-cocycle} to $b(u)=J_{d_i}P_i(u)$ on $X=\cG/\Delta_{d_i}$ (using the free $\Z^2$-action from Lemma~\ref{lem:saw-independent} and translation equivariance of Lemma~\ref{lem:saw-jump}) supplies $F_i\in\cV_{d_i}$ with $P_i(u)=\delta_u F_i$ for all $u\in D$. Then $F-\sum_{i<s}F_i$ is fixed by $\Delta_{d_s}$, hence lies in $\cV_{d_s}$ by Lemma~\ref{lem:saw-one}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:saw-inverse}]
If Theorem~\ref{thm:saw-inverse} fails, there is a sequence of counterexamples with $t\to\infty$ and required complexity $C\to\infty$. Since the zero function $F\equiv 0$ agrees with $a$ outside at most $p$ points, forcing $C\to\infty$ implies $p/t\to\infty$, i.e., $t=o(p)$. Passing to the subsequence of Lemma~\ref{lem:saw-fix}, every $u_i\in\Delta_{d_i}$ is a sum of boundedly many shifts in $P_{d_i}(t)$, so $\delta_{u+v}=\delta_u+\tau_u\delta_v$ yields \eqref{eq:saw-quotient} in $\cV$ for $F=a$. Proposition~\ref{prop:saw-integrate} then produces \eqref{eq:saw-sum} with bounded complexity and agreement off $O(t)$ points almost always. Expanding integer coefficients into signs $\pm 1$, evaluating at any point of agreement forces $c\in p^{-1}\Z$ with $|c|\le B+\sum N_i$. Finally, $\exp(2\pi i F(x))$ is a constant multiple of the character of frequency $\sum_{i,\ell}e_{i\ell}d_i^{-1}$, and equals $1$ at any two distinct points of agreement ($p-O(t)\ge 2$ eventually); by primality of $p$, this frequency is $0$ in $G$ and $F$ is integer valued on all of $G$, contradicting the counterexample sequence.
\end{proof}

\subsection{The carry obstruction to a progression-only inverse theorem}
Why must Theorem~\ref{thm:inverse-intro} allow sawtooth functions with distinct slopes, rather than just signed progression indicators as on $\Z$? The next proposition exhibits a Boolean counterexample whose structure is genuinely toroidal.

\begin{proposition}[Carry obstruction]\label{prop:saw-carry}
Let $k=\lfloor\sqrt p\rfloor$. As $p\to\infty$ through primes, define
\[
 a(x)=\frac{[x]_p+[kx]_p-[(k+1)x]_p}{p}=S_{1,0}(x)+S_{k^{-1},0}(x)-S_{(k+1)^{-1},0}(x).
\]
Then $a$ takes values in $\{0,1\}$, has mean $(p-1)/(2p)$, and satisfies $M(a)=O(\log p)$. Yet along no subsequence does $a$ agree outside $o(p)$ points with a constant plus a bounded number of signed progression indicators.
\end{proposition}

Figure~\ref{fig:sawtooth-carry} illustrates both why sawtooth primitives arise naturally on $\Z/p\Z$ and how the carry function couples distinct sawtooth slopes on $(\R/\Z)^2$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small, color=ink]

% --- Panel (a): Sawtooth primitive and cyclic difference ---
\node[anchor=west, font=\bfseries\small] at (0.0, 5.95) {(a) Sawtooth $S_{1,z}$ and $\delta_1 S_{1,z}$ ($p=17$)};

\begin{scope}[shift={(0.90, 2.70)}]
  \draw[->, slate] (0,0) -- (5.80,0) node[right, font=\scriptsize] {$x$};
  \draw[->, slate] (0,0) -- (0,2.50) node[above, font=\scriptsize] {$S_{1,8}(x)$};
  \node[left, font=\scriptsize, text=slate] at (0, 2.125) {$1$};
  \node[left, font=\scriptsize, text=slate] at (0, 0) {$0$};
  \draw[gridline, dashed] (0, 2.125) -- (5.50, 2.125);
  \draw[oxblue, line width=0.7pt, opacity=0.75]
    plot[samples at={0,...,7}] (0.31*\x + 0.20, {2.125*(mod(\x-8+17,17)/17)});
  \draw[oxblue, line width=0.7pt, opacity=0.75]
    plot[samples at={8,...,16}] (0.31*\x + 0.20, {2.125*(mod(\x-8+17,17)/17)});
  \foreach \x in {0,...,16} {
    \pgfmathtruncatemacro{\xm}{mod(\x - 8 + 17, 17)}
    \pgfmathsetmacro{\xx}{0.31*\x + 0.20}
    \pgfmathsetmacro{\yy}{2.125*(\xm/17)}
    \ifnum\x=8
      \fill[terracotta] (\xx, \yy) circle (1.9pt);
    \else
      \fill[oxblue] (\xx, \yy) circle (1.5pt);
    \fi
  }
  \draw[->, terracotta, thick, dashed] (0.31*7+0.20, {2.125*(16/17)}) -- (0.31*8+0.20, 0.08);
  \node[anchor=west, font=\scriptsize, text=terracotta] at (0.31*8+0.30, 1.35) {jump $-1$};
  \node[anchor=south, font=\scriptsize, text=oxblue] at (0.31*3.3+0.20, 1.65) {slope $+1/p$};
  \node[below, font=\scriptsize, text=terracotta] at (0.31*8+0.20, -0.05) {$z$};
\end{scope}

\begin{scope}[shift={(0.90, 1.15)}]
  \draw[->, slate] (0,0) -- (5.80,0) node[right, font=\scriptsize] {$x$};
  \draw[->, slate] (0,-1.10) -- (0,0.65) node[above, font=\scriptsize] {$\delta_1 S_{1,8}(x)$};
  \draw[gridline, dashed] (0, 0.08) -- (5.50, 0.08);
  \node[left, font=\scriptsize, text=slate] at (0, 0.14) {$1/p$};
  \node[left, font=\scriptsize, text=terracotta] at (0, -0.94) {$1/p-1$};
  \draw[gridline, dashed] (0, -0.94) -- (0.31*8+0.20, -0.94);
  \foreach \x in {0,...,16} {
    \pgfmathsetmacro{\xx}{0.31*\x + 0.20}
    \ifnum\x=8
      \draw[terracotta, thick] (\xx, 0) -- (\xx, -0.94);
      \fill[terracotta] (\xx, -0.94) circle (1.9pt);
    \else
      \draw[oxblue, line width=0.8pt] (\xx, 0) -- (\xx, 0.08);
      \fill[oxblue] (\xx, 0.08) circle (1.3pt);
    \fi
  }
  \node[anchor=west, font=\scriptsize, text=ink] at (2.95, -0.78)
    {$\delta_d S_{d,z}=p^{-1}-\mathbf{1}_{\{z\}}$};
\end{scope}

\draw[gridline, thick] (7.45, 0.05) -- (7.45, 6.10);

% --- Panel (b): Toroidal carry function (p=101, k=10) ---
\node[anchor=west, font=\bfseries\small] at (7.70, 5.95) {(b) Toroidal carry ($p=101$, $k=10$)};

\begin{scope}[shift={(9.05, 0.65)}]
  \def\W{4.5}
  \fill[mist] (0,0) -- (\W,0) -- (0,\W) -- cycle;
  \fill[softterra] (\W,0) -- (\W,\W) -- (0,\W) -- cycle;
  \draw[slate] (0,0) rectangle (\W,\W);
  \draw[terracotta, thick] (0,\W) -- (\W,0);
  \node[below, font=\scriptsize] at (0.5*\W, -0.28) {$u=[x]_p/p=S_{1,0}(x)$};
  \node[rotate=90, above, font=\scriptsize] at (-0.36, 0.5*\W) {$v=[kx]_p/p=S_{k^{-1},0}(x)$};
  \node[below left, font=\scriptsize, text=slate] at (0,0) {$0$};
  \node[below, font=\scriptsize, text=slate] at (\W,0) {$1$};
  \node[left, font=\scriptsize, text=slate] at (0,\W) {$1$};
  \foreach \j in {0,...,100} {
    \pgfmathtruncatemacro{\m}{mod(10*\j, 101)}
    \pgfmathtruncatemacro{\s}{\j + \m}
    \pgfmathsetmacro{\ux}{\W * (\j / 101)}
    \pgfmathsetmacro{\vy}{\W * (\m / 101)}
    \ifnum\s<101
      \fill[oxblue] (\ux, \vy) circle (1.2pt);
    \else
      \fill[terracotta] (\ux, \vy) circle (1.45pt);
    \fi
  }
  \node[fill=white, fill opacity=0.92, text opacity=1, draw=oxblue!40, rounded corners=2pt,
        inner sep=2.5pt, font=\scriptsize, text=oxblue] at (0.28*\W, 0.19*\W)
        {$a(x)=0$ ($51$ pts)};
  \node[fill=white, fill opacity=0.92, text opacity=1, draw=terracotta!45, rounded corners=2pt,
        inner sep=2.5pt, font=\scriptsize, text=terracotta] at (0.72*\W, 0.81*\W)
        {$a(x)=1$ ($50$ pts)};
  \node[fill=white, fill opacity=0.90, text opacity=1, rounded corners=1.5pt, inner sep=1.8pt,
        rotate=-45, font=\scriptsize, text=terracotta] at (0.50*\W, 0.50*\W)
        {carry boundary $u+v=1$};
\end{scope}

\end{tikzpicture}
\caption{Sawtooth primitives and multidirectional carry coupling. (a)~On $G=\Z/p\Z$, integrating a mean-zero point mass $p^{-1}-\one_{\{z\}}$ naturally yields the sawtooth primitive $S_{d,z}$ with uniform slope $+1/p$ and a single downward jump $-1$. (b)~Plotting $(u,v)=([x]_p/p,[kx]_p/p)$ at $p=101$, $k=\lfloor\sqrt{101}\rfloor=10$ embeds $G$ into $(\R/\Z)^2$: the carry function $a(x)=u+v-\{u+v\}$ detects the triangular region $u+v\ge 1$, canceling the three sawtooth slopes $1,k,-(k+1)$ jointly to produce a Boolean function that cannot be approximated by progression indicators in separated directions.}
\label{fig:sawtooth-carry}
\end{figure}

\begin{proof}
Since $[x]_p+[kx]_p\in\{0,\ldots,2p-2\}$ is congruent to $[(k+1)x]_p\pmod p$, $a(x)$ takes values in $\{0,1\}$. Each sawtooth $S_{d,0}$ has mean $(p-1)/(2p)$, giving $\E a=(p-1)/(2p)$, and \eqref{eq:saw-fourier} sums to $M(a)=O(\log p)$.

Suppose for contradiction that along a subsequence, $a$ agrees off $o(p)$ points with a constant plus a bounded sum of signed progression indicators $\sum_{m=1}^M \varepsilon_m \one_{I_m}$, where $I_m$ has step $e_m\neq 0$. Set $t$ to be the larger of $\sqrt p$ and the number of exceptional points, so $t\to\infty$ and $t=o(p)$, and work in $\cV$ for this sequence (passing to a subsequence and ultrafilter $\mathcal U$ fixing $M$, the signs, and rational ratios). The three steps $1,k^{-1},(k+1)^{-1}$ are pairwise separated: for fixed $(u,v)\in\Z^2\setminus\{(0,0)\}$ and large $p$, none of $uk=v$, $u(k+1)=v$, or $u(k+1)=vk$ can hold modulo $p$ because $k=\lfloor\sqrt p\rfloor$ makes the integer differences smaller than $p$.

Partition $\{1,k^{-1},(k+1)^{-1},e_1,\ldots,e_M\}$ by having a fixed nonzero rational ratio almost always. Within each equivalence class, pick a base element $d_0$ (taking $d_0=1$ in the class of $1$), write each member as $(u_\alpha/v_\alpha)d_0$ in reduced nonzero integers, and set $d=(\operatorname{lcm}_\alpha|u_\alpha|)d_0$; thus $d$ is a fixed positive integer in the class of $1$, and a fixed positive integer multiple of $\pm e$ for every member $e$ of the class. Each progression of step $e_m$ in the class splits by congruence classes modulo its multiplier into boundedly many progressions of step $d$ (reversing orientation if the sign is negative), each of which has total $J_d$-mass $0$ by the interval identity. Meanwhile, every original sawtooth belongs to its class's $\cV_d$ by Lemma~\ref{lem:saw-one}, since $\Delta_d$ is contained in its shift group.

In the class of $1$, the only original sawtooth is $S_{1,0}$, and $\delta_d S_{1,0}=d/p-\sum_{j=0}^{d-1}\one_{\{j\}}$ shows that $S_{1,0}-\sum_{j=0}^{d-1}S_{d,j}$ is constant. Because $d$ is a fixed integer, $[j]=[0]$ in $\cG/\Delta_d$ for $0\le j<d$, so $J_d(S_{1,0})=d\one_{\{[0]\}}$ has total $J_d$-mass $d\neq 0$. By Lemma~\ref{lem:saw-direct}, the equality $a=c+\sum \varepsilon_m \one_{I_m}$ in $\cV$ holds separately in the class of $1$, contradicting the vanishing total $J_d$-mass of the progression side.
\end{proof}

\section{Localized and global inverse theorems}\label{sec:join}

We now assemble the tools of Sections~\ref{sec:noise-inverse}--\ref{sec:saw-inverse}. First we prove a localized inverse theorem assuming only a logarithmic bound on an interval of scales $I$; keeping the explicit scale interval $I$ is essential in Section~\ref{sec:sharp-stability}, where the error tolerance is set by $\Delta(A)$ rather than $N$. Theorem~\ref{thm:inverse-intro} then follows immediately by integrating the global Fourier algebra norm.

\begin{theorem}[Inverse theorem on a range of scales]\label{thm:local-inverse}
Fix $K,B\ge 1$. Let $p$ range over primes, let $a:G\to\Z$ satisfy $\|a\|_\infty\le B$, and let $I\subset\Z$ be a finite nonempty interval of integers satisfying
\begin{equation}\label{eq:local-window}
 \sum_{q\in I}\mathcal L_a(2^q)\le K|I|,\qquad
 \mathcal L_a(s)=\frac1s\sum_{r\in G}\log(1+s^2|\widehat a(r)|^2).
\end{equation}
If $|I|$, $2^{\min I}$, and $p/2^{\max I}$ are all sufficiently large in terms of $K,B$, then there exists an integer-valued sawtooth expression $F$ of the form \eqref{eq:saw-sum} with complexity $|c|+\sum_i N_i=O_{K,B}(1)$ that agrees with $a$ outside at most $p/2^{\min I}$ points.
\end{theorem}

\begin{proof}
Suppose the theorem fails, and take a sequence of counterexamples along which $|I|\to\infty$, $2^{\min I}\to\infty$, $p/2^{\max I}\to\infty$, and the minimum required complexity tends to $\infty$. Let $H=|I|$. In the middle subinterval of points $q\in I$ at distance at least $H/5$ from both endpoints of $I$, there must exist a center $q$ satisfying
\begin{equation}\label{eq:local-max}
 \sum_{|j|\le L}\mathcal L_a(2^{q-j})\le 100K(2L+1)\qquad (0\le L\le H/5,\ L\in\Z).
\end{equation}
Indeed, if every middle $q$ had a witnessing interval $[q-L_q,q+L_q]\subseteq I$ violating \eqref{eq:local-max}, selecting a maximal disjoint subfamily greedily in decreasing order of length $2L_\alpha+1$ would yield $\sum_\alpha (2L_\alpha+1)<H/100$ by \eqref{eq:local-window}, so their $3$-fold dilates would cover less than $3H/100<3H/5-2$ points, leaving a good center $q$.

Set $m=2^q$ and $t=p/m$. Because $2^{\min I}\to\infty$, $p/2^{\max I}\to\infty$, and $H\to\infty$, we have $m\to\infty$, $t\to\infty$, $1\le m\le p$ eventually, and $t=o(p/2^{\min I})$. Since $H\to\infty$, every fixed integer $L\ge 0$ eventually obeys $L\le H/5$, so \eqref{eq:local-max} implies the scale hypothesis \eqref{eq:window-hyp} with $O(K)$ in place of $B$. Apply Proposition~\ref{prop:profiles} to $f=a$ along a subsequence. Since each summand in $\mathcal L_a(m/2^j)$ on $r\in D_j$ is at least $(\log 2)b_r/2$, \eqref{eq:local-max} gives
\begin{equation}\label{eq:mass-total}
 \sum_{|j|\le L}\sum_{\gamma\in\mathscr C} w_j^{(\gamma)}\ll K(2L+1)\qquad (L\ge 0).
\end{equation}
All isolation hypotheses hold by \eqref{eq:profile-overlap}, so Proposition~\ref{prop:profile-cost} bounds the number of classes by $d:=|\mathscr C|=O(K)$.

Constants below may depend on the subsequence, provided they are uniform along it. We construct independent random shifts $h_1,\ldots,h_d$ with point masses $O(1/t)$ such that
\begin{equation}\label{eq:small-mixed}
 m(\delta_{h_1}\cdots\delta_{h_d}a)\le t
\end{equation}
for every outcome in their supports. Put $w=\delta_{h_1}\cdots\delta_{h_d}a$, so $|\widehat w(r)|\le 2^d b_r$ for all $r\in G$, and arrange $\mathcal L_w(m)<(\log 2)/60$:
\begin{itemize}
\item The zero frequency contributes at most $m^{-1}\log(1+m^2 B^2)=o(1)$ (also when $d=0$).
\item Fixing $J\ge 2$, the low-amplitude range $0<b_r<2^{-J}/m$ satisfies $(2^J m)^2 b_r^2\le 2\log(1+(2^J m)^2 b_r^2)$, giving
\[
 4^d m\sum_{0<b_r<2^{-J}/m}b_r^2\le 2\cdot 4^d 2^{-J}\mathcal L_a(2^J m).
\]
\item The high-amplitude range $b_r\ge 2^{J+1}/m$ satisfies $\log(1+4^d x^2)\ll (1+d+J)\log(1+2^{-2J}x^2)$ for $x=mb_r\ge 2^J$, contributing $O\bigl((1+d+J)2^{-J}\mathcal L_a(m/2^J)\bigr)$.
\end{itemize}
By \eqref{eq:local-max}, choosing $J$ sufficiently large makes both tail sums strictly less than $(\log 2)/240$. Next, in the remaining bands $|j|\le J$, Proposition~\ref{prop:profiles} covers each of the $d$ profiles $D_{[-J,J],\gamma}$ up to $\eta m$ exceptions by a small-doubling set $Q_\gamma$, leaving an unused residual of size $o(m)$. Every uncovered frequency in $\bigcup_{|j|\le J}D_j$ contributes at most $m^{-1}\log(1+4^d 2^{2J+2})$, so taking $\eta$ small in terms of $d,J$ bounds the uncovered cost below $(\log 2)/240$. Finally, for each $\gamma\in\mathscr C$, Lemma~\ref{lem:profile-shift} yields a distribution $\mu_\gamma$ with $\|\mu_\gamma\|_\infty=O(m/p)=O(1/t)$ such that $|1-e_r(h_\gamma)|\le \varepsilon$ on $Q_\gamma$ for every $h_\gamma\in\supp\mu_\gamma$. Since the $O_J(m)$ covered frequencies each acquire a factor $\le\varepsilon$ in $\widehat w(r)$, choosing $\varepsilon$ small in terms of $d,J$ makes their total contribution below $(\log 2)/240$ (including when $d=0$, where the empty product leaves $o(m)$ frequencies).

Thus $\mathcal L_w(m)<(\log 2)/60$ for every choice of $(h_1,\ldots,h_d)$ in the supports. Since $m$ is an integer in $[1,p]$ eventually, Proposition~\ref{prop:scales} forces \eqref{eq:small-mixed}. Theorem~\ref{thm:saw-inverse} (with $n=d$, $r=1$, $\Lambda=1$) then gives an integer-valued sawtooth expression of bounded complexity along the subsequence agreeing with $a$ outside $O(t)=o(p/2^{\min I})$ points, contradicting our choice of sequence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:inverse-intro}]
If $N\le N_0(B,K,\eta)$ is bounded, Theorem~\ref{thm:main} implies $\log(1+m(f))\ll M(f)\le K\log N_0$, so $f$ is equal to a constant integer $c$ outside $m(f)=O_{B,K,\eta}(1)$ points. Each exception $z$ can be restored exactly by adding $(f(z)-c)\one_{\{z\}}$, using $\one_{\{z\}}=p^{-1}+S_{1,z+1}-S_{1,z}$ (valid for every prime $p\ge 2$); this yields an expression agreeing with $f$ on all of $G$ of complexity $O_{B,K,\eta}(1)$.

For $N>N_0(B,K,\eta)$, let $I=\{q\in\Z:p/N^\eta\le 2^q\le p/N^{\eta/2}\}$, which has length $|I|\gg \eta\log N$. Notice that $2^{\min I}\ge p/N^\eta\ge N^{1-\eta}\to\infty$, $p/2^{\max I}\ge N^{\eta/2}\to\infty$, and $p/2^{\min I}\le N^\eta$. Splitting the geometric sum over $2^q b\le 1$ and $2^q b>1$ gives $\sum_{q\in\Z}2^{-q}\log(1+2^{2q}b^2)\ll b$ for all $b\ge 0$; summing over $r\in G$ yields $\sum_{q\in I}\mathcal L_f(2^q)\ll M(f)\le K\log N\ll (K/\eta)|I|$. Choosing $N_0(B,K,\eta)$ large enough, Theorem~\ref{thm:local-inverse} applies and completes the proof.
\end{proof}

\section{Uniform stability relative to an interval}\label{sec:sharp-stability}

The inverse theorem identifies bounded-complexity sawtooth sums as the building blocks of functions with small Fourier algebra norm, yet it does not single out which jump patterns minimize the norm. In this section we establish the uniform stability inequality of Theorem~\ref{thm:stability-intro} without any density restriction, together with its positive-density refinement and the arithmetic leading-order formula for intervals.

For $p=2$, $\Delta(A)\le 2$ and $\pi M(\one_{I_N})\le 2\pi$, so increasing the absolute constant $C$ covers $p=2$ automatically. Assume throughout this section that $p$ is an odd prime, $f=\one_A$ with $N=|A|$, $I_N=\{0,\ldots,N-1\}$, and
\[
 \Delta=\Delta(A)=\min_{z\in G,\,d\neq 0}|A\triangle(z+dI_N)|.
\]
All progressions $z+dI_N$ ($d\neq 0$) share the exact same Fourier algebra norm $M_N:=M(\one_{I_N})$.

\begin{theorem}[Uniform stability]\label{thm:uniform-stability}
There is an absolute constant $C>0$ such that for every odd prime $p$ and every $A\subseteq G$ of cardinality $N$,
\[
 \pi M(\one_A)\ge \pi M(\one_{I_N})+\frac{1}{200}\log(2+\Delta(A))-C.
\]
\end{theorem}

\subsection{Fourier tail of an interval}
For $1\le R\le p$, a progression $B=z+d_B I_N$, and $h_0=p/R$, put $\cB=\{r\in G: 0<|rd_B|_p<h_0\}$. Uniformly in $p,N,R,z,d_B$,
\begin{equation}\label{eq:interval-tail}
 \pi\sum_{r\notin\cB}|\widehat{\one_B}(r)|\le \frac4\pi\log R+O(1).
\end{equation}
Indeed, for $rd_B=\pm h$ with $1\le h\le(p-1)/2$, the geometric sum gives
\[
 |\widehat{\one_B}(r)|=\frac{|\sin(\pi Nh/p)|}{p\sin(\pi h/p)}=\frac{|\sin(\pi Nh/p)|}{\pi h}+O(1/p).
\]
Integrating its Fourier coefficients yields the absolutely convergent expansion
\[
 2|\sin(\pi x)|=\frac4\pi-\frac8\pi\sum_{j\ge 1}\frac{\cos(2\pi j x)}{4j^2-1}.
\]
For every real $\theta$ and every interval $[a,b]$ of positive integers, $\sum_{a\le h\le b}\cos(2\pi h\theta)/h\ge -O(1)$ uniformly: the terms with $h\|\theta\|_{\R/\Z}\le 1/4$ are nonnegative, while summation by parts bounds the remaining sum by $O(1)$ (summing the geometric bound $|\sum_{M\le h\le M'}\cos(2\pi h\theta)|\le (2\|\theta\|_{\R/\Z})^{-1}$ against $1/h$). Summing over $j\ge 1$ (since $\sum_{j\ge 1}(4j^2-1)^{-1}=1/2$) and over $\lceil h_0\rceil\le h\le (p-1)/2$ (each $h$ accounting for $\pm h$, hence factor $2$) gives $\frac{4}{\pi}\log R+O(1)$, and the zero frequency $r=0$ adds $\pi N/p\le \pi$.

\subsection{Separated sawtooths and the \texorpdfstring{$9/7$}{9/7} nuclear-norm penalty}
Suppose toward a contradiction that Theorem~\ref{thm:uniform-stability} fails with unbounded deficit along a sequence. Let $B=z+d_B I_N$ attain $\Delta$, and set $R=\Delta$. Since flipping one point changes $M$ by at most $1$, we have $R\to\infty$; also $R\le 2\min(N,p-N)\le p-1$ because comparison sets have size $N$ and $p$ is odd. Putting $v=f-\one_B$, we have $\|v\|_{\ell^1(G)}=R$, so $|\widehat v(r)|\le R/p$ everywhere and $\sum_{r\in\cB}|\widehat v(r)|\le |\cB|R/p\le 2$. By \eqref{eq:interval-tail},
\begin{equation}\label{eq:sharp-low}
 \pi\sum_{r\in\cB}|\widehat f(r)|\ge \pi M(\one_{I_N})-\frac4\pi\log R-O(1).
\end{equation}
The assumed deficit bound implies $\pi\sum_{r\notin\cB}|\widehat f(r)|\le \frac4\pi\log R+\frac{1}{200}\log(2+R)+O(1)$, whence $M(v)=O(\log R)$. Applying Theorem~\ref{thm:inverse-intro} to $v$ with size parameter $2\le R\le p$ and $\epsilon=1/1000$, and adding back $\one_B=N/p+S_{d_B,z+Nd_B}-S_{d_B,z}$, shows that $f$ agrees outside $O(R^\epsilon)$ points with an integer-valued sawtooth sum
\begin{equation}\label{eq:sharp-approx}
 F=c+\sum_{i=1}^s\sum_{j=1}^{N_i}e_{ij}S_{d_i,z_{ij}},\qquad
 e_{ij}\in\{-1,1\},\qquad |c|+\sum_{i=1}^s N_i=O(1).
\end{equation}

Passing to subsequences fixes $s$, the counts $N_i$, and the signs $e_{ij}$. Partitioning the steps into equivalence classes having fixed nonzero rational ratio along the sequence and choosing a common positive-integer-multiple step in each class (using the exact identities $S_{d,z}=\sum_{j=0}^{n-1}S_{nd,z+jd}+\text{const}$ and $S_{-d,z}=1-1/p-S_{d,z+d}$ just as in Proposition~\ref{prop:saw-carry}) preserves the form \eqref{eq:sharp-approx} while ensuring $H(d_i,d_j)\to\infty$ for all $i\neq j$.

\medskip\noindent\textbf{Separating the directions.}
Put $h_1=p/R^\epsilon$, let $F_i=\sum_{j=1}^{N_i}e_{ij}S_{d_i,z_{ij}}$, $y_{ij}=d_i^{-1}z_{ij}$, and $V_i(h)=\sum_{j=1}^{N_i}e_{ij}\exp(-2\pi i hy_{ij}/p)$ for $h\in\Z$. By \eqref{eq:saw-fourier}, whenever $rd_i=h\neq 0$ in $G$,
\begin{equation}\label{eq:sharp-symbol}
 |\widehat F_i(r)|=\frac{|V_i(h)|}{p|1-\exp(-2\pi ih/p)|}\ll |h|_p^{-1}.
\end{equation}
On $\mathcal A_i:=\{r\in G: h_0\le |rd_i|_p\le h_1\}$, we have for every $i\neq j$:
\begin{equation}\label{eq:sharp-overlap}
 \sum_{r\in\mathcal A_i}\min\bigl(|\widehat F_i(r)|,|\widehat F_j(r)|\bigr)\ll 1+\frac{\log R}{H(d_i,d_j)}=o(\log R).
\end{equation}
Indeed, frequencies with $|rd_j|_p>h_1$ contribute at most $|\mathcal A_i|\cdot O(h_1^{-1})=O(1)$, while grouping the remaining frequencies into dyadic shells $\max(|rd_i|_p,|rd_j|_p)\in[u,2u)$ starting at $h_0>1$ yields $O(1+u/H(d_i,d_j)+u^2/p)$ frequencies per shell by Lemma~\ref{lem:saw-intersection} (applied to $(rd_i)d_j=(rd_j)d_i$ with $4u=o(p)$); dividing by $u$ and summing over $u\in[h_0,h_1]$ gives \eqref{eq:sharp-overlap}.

For any complex numbers $v_i$ and subset of indices $I$, choosing $m$ maximizing $|v_m|$ over all indices gives $|\sum_i v_i|\ge |v_m|-\sum_{j\neq m}|v_j|\ge \sum_{i\in I}|v_i|-2\sum_{i\in I}\sum_{j\neq i}\min(|v_i|,|v_j|)$ (whether $m\in I$ or $m\notin I$). Applying this with $I=\{i:r\in\mathcal A_i\setminus\cB\}$ at each $r\notin\cB$, noting that removing $\cB$ costs $O(1)$ per direction since $|\cB|\le 2h_0$, and replacing $F$ by $f$ on $\bigcup_i\mathcal A_i$ costs $O(h_1 R^\epsilon/p)=O(1)$, we combine \eqref{eq:sharp-low}--\eqref{eq:sharp-overlap} (pairing $\pm h$ for $h_0\le h\le h_1$, using $|1-\exp(-2\pi i h/p)|\le 2\pi h/p$) to get
\begin{equation}\label{eq:sharp-payment}
 \pi M(f)\ge \pi M(\one_{I_N})-\frac4\pi\log R+\sum_{i=1}^s\sum_{h_0\le h\le h_1}\frac{|V_i(h)|}{h}-o(\log R).
\end{equation}

\medskip\noindent\textbf{A weighted nuclear-norm test across scales.}
For $\epsilon<u<1$ set $X=p/R^u$, let $\E_u$ denote expectation over integers $X\le h<2X$ with weights proportional to $1/h$, and set $J_i(u)=\E_u|V_i(h)|$. Because the normalizing sum is $\log 2+O(1/X)\to\log 2$ for each fixed $u<1$ while each $h$ is covered by an $u$-interval of length $\le(\log 2)/\log R$ (and $h_1<h\le 2h_1$ contributes $O(1/\log R)$), integrating in $u$ gives
\begin{equation}\label{eq:sharp-band-integrate}
 \frac{1}{\log R}\sum_{h_0\le h\le h_1}\frac{|V_i(h)|}{h}\ge \int_\epsilon^1 J_i(u)\,\dd u-o(1).
\end{equation}

Pass to a subsequence on which $\log(1+|w|_p)/\log R$ converges in $[0,\infty]$ for every fixed integer combination $w$ of the finitely many sequences $y_{ij}$. Excluding these countably many limits from $(\epsilon,1)$, fix any remaining $u\in(\epsilon,1)$ and form the quotient group $\Gamma_u$ identifying integer combinations whose difference has $|w|_p=o(R^u)$. Every nonzero class $[w]\neq 0$ in $\Gamma_u$ satisfies $|w|_p/R^u\to\infty$, so summation by parts gives
\begin{equation}\label{eq:sharp-orth}
 \E_u\exp(2\pi ihw/p)\longrightarrow
 \begin{cases} 1, & [w]=0\text{ in }\Gamma_u,\\ 0, & [w]\neq 0\text{ in }\Gamma_u.\end{cases}
\end{equation}
Define $v_i(a)=\sum_{j:[y_{ij}]=a}e_{ij}$ on $\Gamma_u$, so $\E_u V_i(h)\exp(2\pi i hw/p)\to v_i([w])$ and $\liminf_{p\to\infty} J_i(u)\ge \max_a |v_i(a)|$. At least one $v_i$ is nonzero: opposite jumps in the same class cancel up to a constant outside $o(R^u)$ points in their own direction, so $v_i\equiv 0$ for all $i$ would make $f$ constant outside $O(R^\epsilon)+o(R^u)=o(R)$ points, contradicting $\min(N,p-N)\ge R/2$.

\begin{lemma}[Small nuclear norm forces two cosets]\label{lem:small-norm}
Fix $i$ and $u\in(\epsilon,1)$ satisfying \eqref{eq:sharp-orth}. If $v=v_i$ is nonzero and $J:=\liminf_{p\to\infty}J_i(u)<9/7$, then $v$ takes values in $\{0,1,-1\}$ and its support $S\subset\Gamma_u$ is the union of at most two cosets of its finite stabilizer $H=\{d\in\Gamma_u:S+d=S\}$.
\end{lemma}

\begin{proof}
Write $\|\cdot\|_*$ for the nuclear norm (sum of singular values). For any finite lists $x,y$ in $\Gamma_u$ and probability weights $r_x,c_y$, choosing representatives $w_x,w_y$ and taking limits via \eqref{eq:sharp-orth} shows that $(\sqrt{r_x}\,v(y-x)\sqrt{c_y})_{x,y}$ is the limit of $\E_u V_i(h)(\sqrt{r_x}e^{-2\pi ihw_x/p}\sqrt{c_y}e^{2\pi ihw_y/p})_{x,y}$. Since each summand has nuclear norm $|V_i(h)|$, the triangle inequality gives
\begin{equation}\label{eq:small-nuclear}
 \bigl\|\bigl(\sqrt{r_x}\,v(y-x)\sqrt{c_y}\bigr)_{x,y}\bigr\|_*\le J .
\end{equation}
Taking a $1\times 1$ entry gives $|v|\le J<2$, so nonzero entries are $\pm 1$. On any full $2\times 2$ submatrix, the product of its four signs must be $+1$, as otherwise uniform weights yield orthogonal rows of norm $1/\sqrt 2$ and nuclear norm $\sqrt 2>9/7$.

Put $A_d=S\cap(S+d)$ for $d\in\Gamma_u$. We claim that any two sets $A_d,A_e$ are either disjoint or nested. Otherwise, taking rows $d,0,e$ and columns in $A_d\setminus A_e$, $A_d\cap A_e$, $A_e\setminus A_d$ and adjusting row/column signs to make the middle row and column positive forces (by the $2\times 2$ rule) the unweighted matrix $\left(\begin{smallmatrix}1&1&0\\1&1&1\\0&1&1\end{smallmatrix}\right)$. Weighting both sides by $(2,3,2)/7$ gives a symmetric matrix with characteristic polynomial $(\lambda-2/7)(\lambda-6/7)(\lambda+1/7)$, whose singular values sum to $(6+2+1)/7=9/7>J$, contradicting \eqref{eq:small-nuclear}.

Since $S$ is finite and nonempty, $H\subseteq S-S$ is finite, each $A_d$ is a union of $H$-cosets, and $A_d=S$ iff $d\in H$. If $S$ contained at least three distinct $H$-cosets, the maximal nonempty proper sets among $\{A_d\}$ would partition $S$ into at least two disjoint blocks (as every $a\in S$ lies in $A_{a-b}\subsetneq S$ for $b$ in another coset). Pick $a,b$ in two distinct blocks and $c$ in a third $H$-coset. Then $a+b-c\notin S$: otherwise $A_{c-a}$ contains $b,c$ and $A_{c-b}$ contains $a,c$, forcing $a,b,c$ into one block. Likewise $a+c-b,b+c-a\notin S$ (since $a+c-b\in S$ puts $a,b\in A_{b-c}$, and $b+c-a\in S$ puts $a,b\in A_{a-c}$). Testing rows $a,b,c$ and columns $b+c,a+c,a+b$ gives a zero diagonal and six $\pm 1$ off-diagonal entries forming a $6$-cycle whose product is $+1$, which row and column sign flips turn into $\left(\begin{smallmatrix}0&1&1\\1&0&1\\1&1&0\end{smallmatrix}\right)$. Uniform weights give nuclear norm $(2+1+1)/3=4/3>9/7$, contradicting \eqref{eq:small-nuclear}.
\end{proof}

We now show that at every nonexceptional $u\in(\epsilon,1)$,
\begin{equation}\label{eq:band-nine}
 \liminf_{p\to\infty}\sum_{i=1}^s J_i(u)\ge \frac97.
\end{equation}
Suppose otherwise. Because $\liminf J_i(u)\ge \max_a |v_i(a)|\ge 1$ whenever $v_i\not\equiv 0$, exactly one direction $i$ has $v:=v_i\not\equiv 0$, with values in $\{0,1,-1\}$, while all other $v_{i'}\equiv 0$. Reducing \eqref{eq:sharp-approx} modulo $1$ gives $\sum_{i,j}e_{ij}d_i^{-1}=0$ in $G$; since the total coefficient in every $i'\neq i$ vanishes, multiplying by $d_i$ and using boundedness of $\sum N_j$ forces $\sum_{a\in\Gamma_u}v(a)=0$ in $\Z$ for large $p$.

By Lemma~\ref{lem:small-norm}, $\supp v$ is one or two cosets of a finite subgroup $H\subseteq\Gamma_u$ of order $q$. In the coordinate $y=x/d_i$, cancel all opposite jump pairs within each class in $\Gamma_u$ (incurring a constant and $o(R^u)$ exceptions), leaving no linear slope and signed jumps given by $v$ (moving forward in $y$ jumps by $-v$). Every $h\in H$ has a representative $w$ with $|qw|_p=o(R^u)$, hence within $o(R^u)$ of a unique multiple $jp/q$ ($0\le j<q$), giving a bijection between $H$ and the ideal grid $\{jp/q:0\le j<q\}$. Moreover, in the two-coset case the difference between the two coset origins modulo $p/q$ is a nonzero class of a fixed integer combination of $y_{ij}$ in $\Gamma_u$, so its circular distance from $0$ grows faster than $R^u$. Moving each jump to its ideal grid point leaves a cyclic step function differing from $f=\one_A$ on $o(R^u)$ points (after adding a constant); since every gap has length $\gg R^u$, every gap takes values in $\{0,1\}$, forcing the jumps to alternate $+1,-1$. Thus $f$ agrees off $o(R^u)$ points with $l\in\{q/2,q\}$ equally spaced arcs of $1$'s of equal length, which---up to $O_l(1)$ endpoint roundings---is the preimage of a cyclic interval under $y\mapsto ly\pmod p$ and hence a progression (since $p$ is prime and $l$ is fixed). Adjusting its length by $o(R^u)$ gives a progression of length $N$ within $o(R^u)=o(R)$ of $A$, contradicting $\Delta=R$. This proves \eqref{eq:band-nine}.

By Fatou's lemma, \eqref{eq:sharp-payment}, \eqref{eq:sharp-band-integrate}, and \eqref{eq:band-nine} give
\[
 \liminf\frac{\pi M(f)-\pi M(\one_{I_N})}{\log R}\ge (1-\epsilon)\frac97-\frac4\pi > \frac{1}{200},
\]
contradicting the counterexample sequence and proving Theorem~\ref{thm:uniform-stability}. \hfill$\square$

\subsection{Positive density ranges and arithmetic leading constants}
Combining Theorem~\ref{thm:uniform-stability} with direct estimates on $M_N=M(\one_{I_N})$ describes both the stability gap relative to half intervals of length $(p-1)/2$ and the dependence of $M_N$ on Diophantine properties of $N/p$.

\begin{proposition}[Density-range stability and interval asymptotics]\label{prop:density-stability}
Let $p$ be an odd prime, $N=|A|$, $M_N=M(\one_{I_N})$, and $\Delta_{1/2}(A)$ the minimum symmetric difference between $A$ and a progression of length $(p-1)/2$.
\begin{enumerate}
\item For any fixed $0<\delta<1/2$ and $\delta p\le N\le (1-\delta)p$,
\begin{equation}\label{eq:half-strong}
 \pi M(\one_A)\ge \log p+\frac{1}{200}\log(2+\Delta_{1/2}(A))-O_\delta(1).
\end{equation}
\item Uniformly for $0\le N\le p$, letting $\|y\|=\dist(y,\Z)$,
\begin{equation}\label{eq:arithmetic-leading}
 \pi M_N=\frac8\pi\sum_{j\ge 1}\frac{\log(1+p\|jN/p\|)}{4j^2-1}+O(1).
\end{equation}
In particular, $M_N\sim (4/\pi^2)\log p$ if $N/p$ approaches an irrational number, while $M_N=\frac{2}{\pi q}\cot\bigl(\pi/(2q)\bigr)\log p+O(1)$ if $N=ap/q+O(1)$ for fixed coprime $0<a<q$, and $M_N\sim(4/\pi^2)\log L$ if $L=\min(N,p-N)\to\infty$ with $L=o(p)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $s=|\sin x|$. Factoring $2s-2s^2-\frac14\sin^2(2x)=s(1-s)\bigl(2-s(1+s)\bigr)\ge 0$ gives $2|\sin x|\ge (1-\cos 2x)+\frac18(1-\cos 4x)$. Uniformly for $0\le u\le 1/2$, splitting at $h\le 1/u$ and integrating/summing by parts yields $\sum_{h=1}^{(p-1)/2}(1-\cos(2\pi hu))/h=\log(1+pu)+O(1)$. Applying both facts to $\pi M_N=\sum_{h=1}^{(p-1)/2}2|\sin(\pi Nh/p)|/h+O(1)$ gives
\[
 \pi M_N\ge \log(1+p\|N/p\|)+\tfrac18\log(1+p\|2N/p\|)-O(1)\ge \log p+\tfrac18\log(2+|2N-p|)-O_\delta(1),
\]
because $\|N/p\|\ge\delta$ and $\|2N/p\|\ge 2\delta|2N-p|/p$ whenever $\delta\le N/p\le 1-\delta$. Combining this with Theorem~\ref{thm:uniform-stability} and $2+\Delta_{1/2}\le (2+\Delta)(2+|2N-p|)$ (since $\Delta_{1/2}\le \Delta+|N-(p-1)/2|$) proves \eqref{eq:half-strong}.

Substituting $2|\sin(\pi hy)|=\frac8\pi\sum_{j\ge 1}(1-\cos(2\pi jhy))/(4j^2-1)$ directly into $\pi M_N$ yields \eqref{eq:arithmetic-leading}. The irrational and sparse $L=o(p)$ asymptotics follow by dominated convergence in \eqref{eq:arithmetic-leading} (using $p\|jN/p\|\le jL$ and $\sum_{j\ge 1}(4j^2-1)^{-1}=1/2$), while for $N=ap/q+O(1)$ replacing $N/p$ by $a/q$ costs $O(h/p)$ per term before dividing by $h$, and the periodic average of $2|\sin(\pi ha/q)|$ is $\frac2q\sum_{k=0}^{q-1}\sin(\pi k/q)=\frac2q\cot(\pi/(2q))$.
\end{proof}

\section{Exact minimizers at half density}\label{sec:exact-half}

The stability bound \eqref{eq:half-strong} reduces any candidate minimizer in the density range $\delta p\le N\le(1-\delta)p$ to boundedly many edits of a progression of length $N_0=(p-1)/2$, which we call a \emph{half interval}. Resolving this bounded-scale residue is logically separate from the multiscale argument above: we prove a one-sided circle inequality with an exact equality case via Fej\'er--Riesz factorization, then eliminate finitely many escaping edits by an integrality and equidistribution argument on the $p$th roots of unity. Put $O=\{1,3,\ldots,p-2\}$, a half interval of step $2$.

\begin{lemma}[One-sided circle inequality]\label{lem:edge-exact}
Let $u:\Z\to\{0,1\}$ vanish for all sufficiently negative indices and equal $1$ for all sufficiently positive indices. For $|w|=1$, $w\neq 1$, set
\[
 U(w)=\frac{1}{1-w}+\sum_{j\in\Z}\bigl(u(j)-\one_{\{j\ge 0\}}\bigr)w^j .
\]
With normalized arc-length measure $\dd\mu$ on the unit circle,
\begin{equation}\label{eq:edge-exact}
 \int\Bigl(|U(w)|-\frac{1}{|1-w|}\Bigr)\,\dd\mu(w)\ge 0,
\end{equation}
with equality precisely when $u(j)=\one_{\{j\ge s\}}$ for some $s\in\Z$.
\end{lemma}

\begin{proof}
Translating $u$ multiplies $U$ by a monomial $w^k$, so assume $u(j)=0$ for $j<0$. Then $V(w):=(1-w)U(w)$ is a polynomial with $V(1)=1$, and $U(w)=\sum_{j\ge 0}u(j)w^j$ in $|w|<1$. Fix $t>0$. Since $|1-w|^2+t^{-2}|V(w)|^2>0$ everywhere on $|w|=1$, Fej\'er--Riesz factorization writes it as $|Q(w)|^2$ for a polynomial $Q$ with no zeros in $\{|w|\le 1\}$ and $Q(0)>0$. By Jensen's formula (using $\int\log|1-w|^2\,\dd\mu=0$),
\[
 \int\log\bigl(1+t^{-2}|U|^2\bigr)\,\dd\mu=\log Q(0)^2 .
\]
Define $P=(1-w)Q(0)/Q$, so $P(0)=1$ and both $P$ and $PU=V Q(0)/Q$ are analytic on a neighborhood of $\{|w|\le 1\}$, satisfying $|P|^2+t^{-2}|PU|^2=Q(0)^2$ on $|w|=1$. By Parseval,
\begin{equation}\label{eq:edge-prediction}
 Q(0)^2=\sum_{m\ge 0}|[w^m]P|^2+t^{-2}\sum_{m\ge 0}|[w^m](PU)|^2 .
\end{equation}

Arrange the moduli of the nonconstant coefficients $[w^m]P$ ($m\ge 1$) in decreasing order $a_1\ge a_2\ge\cdots$ (appending zeros if finite), and set $b_0=1$, $b_n=\max(0,1-\sum_{j=1}^n a_j)$. Let $i_0<i_1<\cdots$ list the support $\{j\in\Z:u(j)=1\}$. Because the $n$ positive differences $i_n-i_j$ ($0\le j<n$) are distinct,
\[
 |[w^{i_n}](PU)|=\Bigl|1+\sum_{j<n}[w^{i_n-i_j}]P\Bigr|\ge b_n .
\]
In particular $\sum_{n\ge 0}b_n^2<\infty$, so $b_n\to 0$. Since $0\le b_n-b_{n+1}\le a_{n+1}$, letting $c>0$ solve $c^2=t^{-2}(1+c)$ and summing the identity $(x-y)^2+t^{-2}x^2-c(x^2-y^2)=(1+c)\bigl(y-x/(1+c)\bigr)^2$ gives
\[
 Q(0)^2\ge 1+\sum_{n\ge 0}\bigl((b_n-b_{n+1})^2+t^{-2}b_n^2\bigr)\ge 1+c ,
\]
with $Q_*(0)^2=1+c$ attained by $U_*=(1-w)^{-1}$ via $Q_*(w)=\sqrt{1+c}-w/\sqrt{1+c}$.

If equality holds for this $t$, then $b_n=(1+c)^{-n}>0$ and $a_{n+1}=b_n-b_{n+1}$ for all $n\ge 0$, so $a_1>a_2>\cdots>0$ are strictly decreasing. Equality at $i_n$ forces $\{|[w^{i_n-i_j}]P|:0\le j<n\}=\{a_1,\ldots,a_n\}$ for every $n\ge 1$; in particular, the unique index $d$ with $|[w^d]P|=a_1$ satisfies $d=i_1-i_0$ (from $n=1$) and $i_n-d\in\{i_0,\ldots,i_{n-1}\}$ for all $n\ge 1$. Repeated subtraction gives $i_n\in i_0+d\Z$, whence $d=1$ (as $u=1$ for all large indices) and $\{i_n\}=\{i_0,i_0+1,\ldots\}$.

Finally, $\int_0^\infty\log(1+x^2/t^2)\,\dd t=\pi x$ ($x\ge 0$). At each $w\neq 1$, $\log(1+t^{-2}|U|^2)-\log(1+t^{-2}|U_*|^2)$ maintains constant sign across $t>0$, so integrating its absolute value in $t$ produces $\pi\big||U|-|U_*|\big|\le \pi|U-U_*|$, which is bounded on $|w|=1$. Fubini's theorem establishes \eqref{eq:edge-exact}, with strict inequality whenever $u$ is not a single step.
\end{proof}

\begin{lemma}[Gap for finitely many edits]\label{lem:exact-finite}
For every $D\ge 1$, there exist $\eta_D>0$ and $p_D$ such that for every prime $p>p_D$ and every $A\subseteq G$ with $\Delta_{1/2}(A)\le D$, either $A$ is a half interval or its complement, or $M(\one_A)\ge M(\one_O)+\eta_D$.
\end{lemma}

\begin{proof}
Suppose not. After affine normalization, obtain a counterexample sequence with $p\to\infty$, $|A\triangle O|\le D$, $A$ neither a half interval nor its complement, and $\limsup_{p\to\infty}(M(\one_A)-M(\one_O))\le 0$. At every $p$th root of unity $z\neq 1$,
\[
 B(z):=\sum_{j=0}^{N_0-1}z^{2j+1}=z\frac{z^{p-1}-1}{z^2-1}=-\frac{1}{1+z}.
\]
Write the difference $\sum_{x\in A}z^x-B(z)$ as a Laurent polynomial $\sum_{m=1}^d\varepsilon_m z^{x_m}$ with $d\le D$, $\varepsilon_m\in\{\pm 1\}$, and $x_m\in\{-N_0,\ldots,N_0\}$. Passing to a subsequence fixes $d$, the signs, and splits the exponents into fixed ones ($P(z)$) and ones tending to $\infty$ in modulus ($Y_p(z)$). Put $B_0(z)=B(z)+P(z)$, defining $B(z)=-1/(1+z)$ on $|z|=1\setminus\{-1\}$ (including $z=1$, which differs from $B(1)=N_0$ by $O(1/p)$ after normalization).

Let $\E_p$ denote averaging over all $p$th roots of unity. By root orthogonality (for trigonometric polynomials) and Riemann-sum $L^1$ approximation (since $|Y_p|\le D$), any bounded function $g$ on $|z|=1$ with finitely many discontinuities satisfies
\begin{equation}\label{eq:exact-weak}
 \E_p\bigl(g(z)Y_p(z)\bigr)\longrightarrow 0 .
\end{equation}
Since frequency $z=1$ contributes $O(D/p)$, we have
\[
 M(\one_A)-M(\one_O)=\E_p\bigl(|B_0|-|B|\bigr)+\E_p\bigl(|B_0+Y_p|-|B_0|\bigr)+o(1).
\]
As $||B_0|-|B||\le |P|$ is bounded and $p$ is odd (so $z=-1$ is avoided), the first term converges to $\int(|B_0|-|B|)\,\dd\mu$. Taking $g=\overline{B_0}/|B_0|$ (with $|g|\le 1$ at the finitely many zeros and $-1$), convexity $|u+v|-|u|\ge\Re(gv)$ and \eqref{eq:exact-weak} bound the second term from below by $\E_p\Re(gY_p)=o(1)$.

Substituting $z=-w$ gives $-B_0(-w)=1/(1-w)-P(-w)$. For fixed $j\ge 0$, $j\in O$ iff $j$ is odd, so flipping $j$ gives $-\varepsilon(-1)^j=-1$, changing the $w^j$-coefficient from $1$ to $0$; for fixed $j<0$, $p+j\in O$ iff $j$ is even, so flipping gives $-\varepsilon(-1)^j=+1$, changing the $w^j$-coefficient from $0$ to $1$. Lemma~\ref{lem:edge-exact} therefore makes $\int(|B_0|-|B|)\,\dd\mu\ge 0$, and the upper bound $\limsup(M(\one_A)-M(\one_O))\le 0$ forces equality, giving $B_0(z)=(-1)^s z^s B(z)$ for some fixed $s\in\Z$.

If $Y_p=0$ along a subsequence, the nonzero Fourier coefficients match those of $\one_{O+s}$ (for $s$ even) or $\one_{(O+s)^c}$ (for $s$ odd), forcing $A$ to be that set since $p\ge 3$. Thus $Y_p\neq 0$ eventually. Put $T_p=Y_p/B_0=(-1)^{s+1}(1+z)z^{-s}Y_p$ and $H_p=1+T_p$. Modulo $z^p-1$, the escaping exponents ensure that $T_p$ is a nonzero integer polynomial with zero constant term for large $p$, so $\E_p H_p=1$ and some $k\not\equiv 0\pmod p$ has nonzero integer coefficient $c_k=\E_p H_p z^{-k}$. Because $|B_0(z)|=|1+z|^{-1}\ge 1/2$, the excess over the linear bound is
\[
 \E_p|B_0|(|H_p|-\Re H_p)\ge \tfrac12(\E_p|H_p|-1)\longrightarrow 0,
\]
so $\E_p|H_p|\to 1$. By Cauchy--Schwarz, $\E_p||H_p|-H_p|\le\bigl(2\E_p|H_p|(\E_p|H_p|-1)\bigr)^{1/2}\to 0$. Since $1\le |c_k|\le \E_p|H_p|\to 1$, integrality forces $|c_k|=1$ eventually. Writing $\sigma=\sgn(c_k)$,
\[
 \E_p|H_p|\bigl(1-\Re(\sigma z^{-k})\bigr)=\E_p|H_p|-|c_k|+o(1)=o(1).
\]
However, $|H_p|\le 1+2D$ while $z^{-k}$ is uniformly distributed on the $p$th roots of unity by primality; a sufficiently small fixed arc around $\sigma$ carries mass strictly less than $1/2$, leaving mass $\ge 1/2$ where $1-\Re(\sigma z^{-k})\gg 1$, a contradiction.
\end{proof}

\begin{theorem}[Exact minimizers at half density]\label{thm:exact-half}
For each fixed $0<\delta<1/2$ there exists $\eta_\delta>0$ such that for every sufficiently large prime $p$ and every $A\subseteq G$ with $\delta p\le |A|\le(1-\delta)p$, either $A$ is a half interval or its complement, or $M(\one_A)\ge M(\one_O)+\eta_\delta$. Thus the minimizers over $\delta p\le |A|\le (1-\delta)p$ are precisely the half intervals, at cardinality $(p+1)/2$ the minimizers are precisely their complements, and
\[
 M(\one_O)=\frac{p-1}{2p}+\frac1p\sum_{j=0}^{N_0-1}\csc\frac{\pi(j+1/2)}{p}
 =\frac{\log p+\gamma+\log(8/\pi)}{\pi}+\frac12-\frac1p+O(p^{-2}).
\]
\end{theorem}

Together with Theorem~\ref{thm:uniform-stability}, this proves Theorem~\ref{thm:stability-intro}.

\begin{proof}
At $z=e^{2\pi i r/p}$ ($r\neq 0$), $|B(z)|=\bigl(2|\cos(\pi r/p)|\bigr)^{-1}$; pairing $r=N_0-j$ and $p-r$ ($0\le j\le N_0-1$) yields the displayed trigonometric sum for $M(\one_O)$. Writing $g(x)=\csc(\pi x)-(\pi x)^{-1}$ (extended smoothly by $g(0)=0$), the singular part sums to
\[
 \frac{1}{\pi}\sum_{j=0}^{N_0-1}\frac{2}{2j+1}=\frac{2H_{2N_0}-H_{N_0}}{\pi}
 =\frac{\log p+\log 2+\gamma-1/p}{\pi}+O(p^{-2}),
\]
where $H_n=\sum_{j=1}^n j^{-1}=\log n+\gamma+(2n)^{-1}+O(n^{-2})$ (note the $O((p-1)^{-1})$ terms cancel). On $[0,1/2]=[0,N_0/p]\cup[1/2-1/(2p),1/2]$, the midpoint rule on $[0,N_0/p]$ with $x_j=(j+1/2)/p$ and the end strip give
\[
 \frac1p\sum_{j=0}^{N_0-1}g(x_j)
 =\int_0^{1/2}g(x)\,\dd x-\frac{g(1/2)}{2p}+O(p^{-2})
 =\frac{\log(4/\pi)}{\pi}-\frac{1-2/\pi}{2p}+O(p^{-2}).
\]
Adding $(p-1)/(2p)=1/2-1/(2p)$ cancels the $\pm(\pi p)^{-1}$ terms and yields the asymptotic formula.

Finally, if $M(\one_A)\le M(\one_O)+1$, \eqref{eq:half-strong} bounds $\Delta_{1/2}(A)\le D_\delta$, so Lemma~\ref{lem:exact-finite} gives the gap $\eta_\delta$ for large $p$. Since $M(\one_{O^c})=M(\one_O)+1/p$ (only the zero frequency changes modulus), for $p>1/\eta_\delta$ the half intervals are the unique minimizers in $\delta p\le |A|\le (1-\delta)p$, and their complements are the unique minimizers at $|A|=(p+1)/2$.
\end{proof}

\section{Exact minimizers in the sparse range}\label{sec:exact-sparse}

In the sparse regime $N\le c p$, Theorem~\ref{thm:uniform-stability} reduces any near-minimizing set $A$ of size $N$ to boundedly many edits of a progression. Unlike the half-density regime, these bounded edits can be lifted directly from $G$ to $\Z$ with preservation of the norm difference in the limit. To conclude exact minimization, we invoke the uniform positive gap from Alsalem's recent preprint~\cite[Theorem~4.1]{Alsalem2026}: there exists an absolute constant $\xi>0$ such that for all sufficiently large $N$, every $N$-element subset $E\subset\Z$ that is not an arithmetic progression satisfies
\[
 \mathcal M(E)\ge \mathcal M(I_N)+\xi.
\]

\begin{lemma}[Lifting bounded edits to $\Z$]\label{lem:lift-edits}
Suppose $N\to\infty$, $N/p\to 0$, $|A|=N$, and $|A\triangle I_N|=O(1)$. Along a subsequence there exist sets $E\subset\Z$ of size $N$ and a fixed positive integer $d$ such that $E\pmod p=dA$ and
\begin{equation}\label{eq:lift-edits}
 M(\one_A)-M(\one_{I_N})=\mathcal M(E)-\mathcal M(I_N)+o(1).
\end{equation}
\end{lemma}

\begin{proof}
Fix representatives in $[0,p)$, and pass to a subsequence fixing the number $h$ of edits and their signs $\varepsilon_j\in\{1,-1\}$, so $\one_A=\one_{I_N}+\sum_{j=1}^h\varepsilon_j\one_{\{x_j\}}$ with distinct $x_j\in[0,p)$. Put $g=(1,N,x_1,\ldots,x_h)\in\Z^{h+2}$. On a further subsequence, $g/p\to\theta\in[0,1]^{h+2}$ and every relation $c\cdot g\equiv 0\pmod p$ ($c\in\Z^{h+2}$) either holds eventually or fails eventually. Let $W\subseteq\Z^{h+2}$ be the subgroup of relations holding eventually; for $c\in W$, the integers $c\cdot g/p$ stabilize at $c\cdot\theta\in\Z$. Because the rational linear system $c\cdot y=c\cdot\theta$ (on a finite basis of $W$) together with $y_k=\theta_k$ for all coordinates where $\theta_k\in\{0,1\}$ admits the real solution $y=\theta$, its rational solution space is dense in its real solution space; hence we can pick $\theta'\in\Q^{h+2}$ satisfying $c\cdot\theta'=c\cdot\theta$ ($c\in W$), $\theta'_k=\theta_k$ whenever $\theta_k\in\{0,1\}$, and $0<\theta'_k<1$ for all remaining coordinates.

Choose a common positive denominator $d\in\Z_{\ge 1}$ for $\theta'$ and set
\[
 g'=d(g-p\theta')=(d,dN,x'_1,\ldots,x'_h)\in\Z^{h+2},
\]
noting $\theta_1=\theta_2=0$ by sparsity ($N/p\to 0$). By construction, $c\cdot g'=0$ eventually for $c\in W$; conversely, for $c\notin W$, $c\cdot g'\equiv d(c\cdot g)\not\equiv 0\pmod p$ eventually (as $p>d$), so $c\cdot g'\neq 0$. Moreover, $x'_j\equiv d x_j\pmod p$ are pairwise distinct; deletions ($x_j<N$) have $\theta_{j+2}=\theta'_{j+2}=0$ and so $x'_j=dx_j\in dI_N$, whereas additions ($x_j\in[N,p)$) satisfy $x_j\notin I_N\pmod p$ and hence $x'_j\notin dI_N$ (since $dN<p$ eventually). Applying the edits $(x'_j,\varepsilon_j)$ to $dI_N$ therefore gives a set $E\subset\Z$ of size $N$ with $E\pmod p=dA$.

Let $e(v)$ denote coordinatewise $\exp(2\pi i\cdot)$. For $r\sim\mathrm{Unif}(G)$ and $t\sim\mathrm{Unif}([0,1])$, the laws $\mu_p$ of $e(rg/p)$ and $\nu_p$ of $e(tg')$ on $\mathbb T^{h+2}$ agree on every fixed character $c\in\Z^{h+2}$ eventually (both giving $\one_{\{c\in W\}}$), so their integrals against any continuous function on $\mathbb T^{h+2}$ differ by $o(1)$. Defining the bounded function
\[
 \Phi(z,w,\chi_1,\ldots,\chi_h)
 =\left|\frac{1-w}{1-z}+\sum_{j=1}^h\varepsilon_j\chi_j\right|-\left|\frac{1-w}{1-z}\right|\qquad (z\neq 1),
\]
with $\Phi=0$ at $z=1$, we have $|\Phi|\le h$ everywhere, and $\Phi$ is continuous away from $\{z=1\}$. Cutting off a $\delta$-neighborhood of $z=1$ (which carries $\mu_p$-measure $O(\delta+1/p)$ and $\nu_p$-measure $O(\delta)$ since $d$ is fixed) and letting $p\to\infty$ then $\delta\to 0^+$ yields $\int\Phi\,\dd\mu_p-\int\Phi\,\dd\nu_p\to 0$. Since the $r=0$ term cancels in $M(\one_A)-M(\one_{I_N})$, $\int\Phi\,\dd\mu_p=M(\one_A)-M(\one_{I_N})$, while $\int\Phi\,\dd\nu_p=\mathcal M(E)-\mathcal M(dI_N)=\mathcal M(E)-\mathcal M(I_N)$ by dilation invariance.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sparse-intro}]
Set $\eta=\xi/2$, where $\xi>0$ is the gap in \cite[Theorem~4.1]{Alsalem2026}. If the theorem fails, there is a counterexample sequence with $N\to\infty$ and $N/p\to 0$. By Theorem~\ref{thm:uniform-stability}, $\Delta(A)=O(1)$; after an invertible affine map (which preserves $M(\one_A)$ and non-progression status), $|A\triangle I_N|=O(1)$. Lemma~\ref{lem:lift-edits} supplies $E\subset\Z$ of size $N$ with $E\pmod p=dA$ satisfying \eqref{eq:lift-edits}. Because $E\pmod p=dA$ has $N$ distinct residues and $p>d$ eventually, $E$ cannot be an arithmetic progression in $\Z$, so $\mathcal M(E)\ge \mathcal M(I_N)+\xi$ contradicts \eqref{eq:lift-edits}.
\end{proof}

\section{Arithmetic rigidity beyond the Littlewood norm}\label{sec:outlook}

The preceding sections separate the arithmetic object $f:G\to\Z$ from the invariants used to interrogate it. The circulant array $T_{xy}=f(x-y)$ is probed through four distinct structures: its rational rank on random restrictions, its integer minors, the spectral covariance of its random translates, and the weighted nuclear norms of its jump patterns. The logarithmic determinant $\log\det(I+s^2 X_f X_f^*)$ is singularly effective because it simultaneously encodes all squared exterior powers and satisfies the scalar integral identity \eqref{eq:intro-integral}; yet it is only one invariant among many, and it leaves substantial arithmetic structure unmeasured.

\subsection{Exterior powers and finer spectral distribution}
Proposition~\ref{prop:exterior} extracts coefficientwise lower bounds on the generating polynomial
\[
 P_f(t)=\det(I+tX_f X_f^*)=\sum_{\ell=0}^p t^\ell\Bigl\|\bigwedge^\ell X_f\Bigr\|_{\mathrm{HS}}^2
\]
rather than only on an integral of $\log P_f$. However, lower bounds on elementary symmetric polynomials $E_\ell((b_r^2))$ do not control the distribution of individual singular values $b_r$ or minors of prescribed geometry. Refining Theorem~\ref{thm:rank} to joint bounds on minors of structured submatrices, or to lower-tail estimates for individual singular values of random restrictions, remains open and would go genuinely beyond a single Fourier algebra norm.

\subsection{Lattice covolumes, Smith invariants, and tensor perspectives}
For any random restriction $B=T[R,C]$ with integer entries, its column lattice $\Lambda_B=B\Z^k\subset\R^k$ carries far richer geometry than $\rk B$ alone: one may consider its covolume $\det(\Lambda_B)$, the successive minima of $\Lambda_B$ in its Euclidean span, and the Smith invariant factors of $B$. Even knowing $\E\rk B$ at every scale $k$ does not simultaneously constrain real Euclidean size and $p$-adic or $\ell$-adic divisibility.

A concrete arithmetic extension of Theorem~\ref{thm:rank} arises over finite fields. If $\ell\neq p$ is a prime whose multiplicative order modulo $p$ is $p-1$ (so $\ell$ is a primitive root mod $p$), then the cyclotomic polynomial $\Phi_p$ remains irreducible over $\F_\ell$. Because the inner-inverse construction, mixed difference identity, independent prediction agreement, and matching inequality in Section~\ref{sec:rank} hold over any field, the proof of Theorem~\ref{thm:rank} goes through verbatim over $\F_\ell$: applied to $T\bmod\ell$, it controls the expected number of Smith invariant factors of $T[R,C]$ not divisible by $\ell$ in terms of the nonconstancy of $f\bmod\ell$. Extending this to higher $\ell$-adic valuations, or to primes $\ell$ for which $\Phi_p$ factors modulo $\ell$, requires replacing the all-or-nothing cyclotomic rank obstruction with a quantitative divisibility invariant.

It would be valuable to link Euclidean covolumes and successive minima directly to minor divisibility across primes. As noted in Section~\ref{sec:intro}, the preprints on arithmetic tensor geometry and adelic comparison~\cite{OAITensor,OAIAdelic,OAIABC} explore multi-place constraints on tensor representations from a related philosophical standpoint, though their tensor functionals are not equivalent to the determinant and exterior-power invariants studied here and no transfer principle is established. A natural concrete question suggested by our proof is whether a low-complexity prediction obstruction (analogous to Section~\ref{sec:rank}) can be formulated for general integer tensors so as to yield quantitative inequalities for tensor norms or arithmetic lattice minima not already implied by Fourier $L^1$ bounds.

\subsection{Limitations of the present inverse and sharp theory}
Several boundaries of the present approach remain open. First, Theorem~\ref{thm:inverse-intro} describes functions of small norm up to $N^\eta$ exceptions via bounded-complexity sawtooth sums, and Proposition~\ref{prop:density-stability} shows via \eqref{eq:arithmetic-leading} that the leading constant of $M(\one_{I_N})$ varies intricately with the Diophantine properties of $N/p$; it remains open whether progressions minimize $M(\one_A)$ at all intermediate cardinalities $N$ (without relying on external integer gap theorems or restricting near half density). Second, the compactness and ultrafilter arguments in Sections~\ref{sec:profiles}--\ref{sec:exact-sparse} yield ineffective dependence on $K,B,\eta,\delta$; obtaining a finitary, effective inverse theory with explicit complexity bounds requires replacing the subsequence extractions in Proposition~\ref{prop:profiles} and Section~\ref{sec:saw-inverse}. Finally, on composite cyclic groups or higher-rank groups $\Z/p\Z\times\Z/p\Z$, nontrivial subgroups give norm-$1$ indicators and character-polynomial factorizations break the prime cyclotomic dichotomy; any analogue of Theorems~\ref{thm:main} and~\ref{thm:inverse-intro} there must include explicit subgroup-avoidance hypotheses.

\appendix

\section{An elementary proof of the logarithmic lower bound with an explicit constant}\label{app:elementary}

For convenience and completeness, we include a self-contained elementary variant of the proof of Theorem~\ref{thm:main} yielding an explicit numerical constant. Unlike Sections~\ref{sec:scales}--\ref{sec:rank}, which sample tuples with replacement and extract exterior-power bounds, the argument here samples $k$-element subsets without replacement and replaces the $12\rho$ collision bound by a direct $1/2$ modal threshold, producing a rank constant $1/8$ in place of $1/60$ and an overall constant $1/70$ in four short steps.

Let $p$ be prime and $G=\Z/p\Z$. Write
\[
 M^\circ(f):=\sum_{r\neq 0}|\widehat f(r)|,\qquad
 m:=m(f)=\min_{c\in\R}|\{x\in G:f(x)\neq c\}|.
\]

\begin{theorem}\label{thm:app-main}
For every integer-valued function $f:G\to\Z$, one has
\[
 M^\circ(f)\ge \frac{1}{70}\log(1+m).
\]
More precisely, whenever $m\ge 1$,
\[
 M^\circ(f)\ge \max\left\{\frac12,\ \frac{\log 5}{16\pi}\log\frac{m}{3}-\frac12\right\}.
\]
\end{theorem}

When $f=\one_A$, we have $m=\min(|A|,p-|A|)$. By comparison, the geometric series formula for an interval gives $|\widehat f(r)|\le\min(m/p,\,1/(2|r|_p))$ for $r\neq 0$ (where $|r|_p$ is the distance from $r$ to $p\Z$), and summing over $r\neq 0$ shows that Theorem~\ref{thm:app-main} captures the optimal order of growth across all cardinalities.

\begin{lemma}\label{lem:app-rank}
Let $f:G\to\Q$ and $T_{xy}=f(x-y)$. If $R$ and $C$ are independent uniformly random $k$-element subsets of $G$ ($1\le k\le p$), then
\[
 \rho:=\frac{\E\rk T[R,C]}{k}\ge \frac18\min(1,\,km/p).
\]
\end{lemma}

\noindent\textbf{Role of primality.}
The circulant matrix $T$ of any nonconstant rational-valued function $g:G\to\Q$ has rank at least $p-1$. Indeed, if $\widehat g(r)=0$ for some $r\neq 0$, then the polynomial $\sum_{j=0}^{p-1}g(j)z^j\in\Q[z]$ vanishes at a primitive $p$th root of unity and is therefore divisible by the irreducible cyclotomic polynomial $1+z+\cdots+z^{p-1}$, forcing $g$ to be constant. Hence when $g$ is nonconstant, $\widehat g(r)\neq 0$ for all $r\neq 0$, so $\ker T$ is at most the one-dimensional space of constant vectors. Consequently, any fewer than $p$ columns of $T$ are linearly independent, since no nonzero vector supported on fewer than $p$ coordinates can be constant.

To begin the proof of Lemma~\ref{lem:app-rank}, we may assume that $f$ is nonconstant (so $m\ge 1$) and $3\le k<p$. When $k=p$, $\rk T\ge p-1$ gives $\rho\ge (p-1)/p\ge 1/2>1/8$. When $k\le 2$, picking the first entry under a uniform random ordering of the sampled rows and columns gives probability at least $m/p$ of hitting a nonzero entry, so $\rho\ge m/(kp)\ge \frac18\min(1,km/p)$. Notice also that for any $k<p$, fixing a $k$-element column set $C$ yields $k$ linearly independent columns of $T$, hence $k$ linearly independent rows in $T[G,C]$; a uniform $k$-subset $R\subseteq G$ hits $k^2/p$ of those rows on average, whence $\rho\ge k/p$.

\subsection*{Step 1: Predicting new entries from sampled rows and columns}
For $0\le s,t<p$, let $r(s,t)$ denote the expected rank of $T[R,C]$ when $R$ and $C$ are independent uniformly random $s$- and $t$-element subsets of $G$ (ordered uniformly and independently, i.e., sampled without replacement). Fix integers $0\le s,t<k$ and put
\begin{align*}
 r&=r(s,t), &
 a&=\Delta_s r:=r(s+1,t)-r(s,t), &
 b&=\Delta_t r:=r(s,t+1)-r(s,t),\\
 \theta&=\Delta_s\Delta_t r, &
 q&=(1-a-b)_+,
\end{align*}
where $u_+=\max(u,0)$. Given a sample $B=T[R,C]$, fix a rational matrix $B^-$ depending deterministically on $B$ with $BB^-B=B$ and $\rk B^-=\rk B$ (for example, invert the lexicographically first nonsingular block of order $\rk B$ and pad with zeros elsewhere, setting $B^-=0$ if $B=0$). Define the predictor
\[
 P=T[G,C]B^-T[R,G],\qquad \rk P\le\rk B.
\]
Call a row $x\in G$ \emph{good} if $T[x,C]$ lies in the row span of $B$, and a column $y\in G$ \emph{good} if $T[R,y]$ lies in the column span of $B$. Whenever $T[x,C]=\lambda B$ and $T[R,y]=B\nu$, the prediction $P_{xy}=\lambda BB^-B\nu=\lambda B\nu$ is independent of the choice of $B^-$ and of $(\lambda,\nu)$.

Append a row $x\notin R$ and a column $y\notin C$ drawn uniformly and independently from the remaining indices. Eliminating a full-rank submatrix of $B$ shows: if $x$ and $y$ are both good, the only potentially nonzero entry remaining in the border is the corner $T_{xy}-P_{xy}$; if exactly one of $x,y$ is bad, the rank increases by $1$ relative to $B$; and if both are bad, the new row and new column remain nonzero outside the corner, increasing the rank by $2$. In all cases, the rank increment upon adjoining both $(x,y)$ minus the two individual increments equals $\one_{\{x,y\text{ both good and }P_{xy}\neq T_{xy}\}}$. Taking expectations shows that $\theta\ge 0$.

Let $\mathcal E$ be the set of all positions $(x,y)\in G^2$ where $x,y$ are both good and $P_{xy}\neq T_{xy}$. Whenever $x\in R$ or $y\in C$ is paired with a good index, the prediction $P_{xy}=T_{xy}$ is exact, so $\mathcal E\subseteq (G\setminus R)\times(G\setminus C)$. Averaging over $(R,C)$ and uniform $(x,y)\in(G\setminus R)\times(G\setminus C)$ gives
\[
 \E|\mathcal E|=(p-s)(p-t)\theta\le p^2\theta.
\]
Similarly, rows in $R$ and columns in $C$ are automatically good, so the expected numbers of bad rows and bad columns are $(p-s)a$ and $(p-t)b$. Because simultaneous translation preserves the distribution of $(R,C)$ and the deterministic rule defining $P$, the probability $q_{xy}$ that both $x$ and $y$ are good is independent of $(x,y)$ and obeys $q_{xy}\ge 1-\frac{p-s}{p}a-\frac{p-t}{p}b\ge q$.

At each position $(x,y)$, consider the conditional distribution of $P_{xy}$ given that $x$ and $y$ are both good (if $q_{xy}=0$, define its modal value to be $0$). Choose a modal value achieving maximum conditional probability, breaking ties by taking the least value in $\Q$. By simultaneous translation invariance, this modal value depends only on $x-y$, defining a deterministic function $g:G\to\Q$. Any value distinct from $g(x-y)$ has conditional probability at most $1/2$ given that $x$ and $y$ are both good.

In particular, if $g$ is constant, then $T_{xy}\neq g(x-y)$ holds on at least $pm$ positions $(x,y)\in G^2$; at every such position, the probability that $x,y$ are both good and $P_{xy}\neq T_{xy}$ is at least $q_{xy}/2\ge q/2$. Comparing with $\E|\mathcal E|\le p^2\theta$ gives
\begin{equation}\label{eq:app-const-g}
 q^2\le q\le \frac{2p\theta}{m}.
\end{equation}

\subsection*{Step 2: Nonconstant modes force larger prediction error}
Now suppose $g$ is nonconstant. Assume $q>0$ (otherwise the bound~\eqref{eq:app-unified} below is trivial). Put $A_{xy}=g(x-y)$; by the primality remark, $\rk A\ge p-1$. Deleting all bad rows and bad columns from $A-P$ reduces the rank by at most one per deleted index, leaving a matrix of rank at least $p-1-b_{\mathrm{row}}-b_{\mathrm{col}}-\rk B$. Since every nonzero minor witnessing this rank contains a nonzero permutation term, we can select---using only the first sample $(R,C)$---a collection of $L$ nonzero entries of this restriction lying in pairwise distinct rows and columns, with
\[
 \E L\ge p-1-(p-s)a-(p-t)b-r\ge pq-1-r.
\]

Take an independent copy $(R',C')$ with the same sizes $(s,t)$ and construct $P'$ by the same rule. Among the $L$ selected pairs $(x,y)$, retain those for which $x,y$ are both good for $(R',C')$ and $P'_{xy}\neq P_{xy}$, and let $J$ be the number of retained pairs. Because $P_{xy}\neq g(x-y)$ for every pair in the first sample, conditionally on $(R,C)$ each pair survives with probability at least $q_{xy}/2\ge q/2$, yielding
\[
 \E J\ge \frac{q}{2}(pq-1-r).
\]
On the other hand, let $D$ be the restriction of $P-P'$ to the rows and columns that are good for both samples, and let $S$ be the number of nonzero entries in $D$. Every nonzero entry of $D$ lies in $\mathcal E\cup\mathcal E'$, and $\rk D\le\rk P+\rk P'\le\rk B+\rk B'$; hence
\[
 \E S\le 2p^2\theta,\qquad \E\rk D\le 2r.
\]
Suppose $J>0$, and permute the $J$ retained nonzero entries of $D$ onto the diagonal of a $J\times J$ submatrix $M$ of $D$. Let $d_i\ge 1$ be the number of nonzero entries in row $i$ of $M$, so $\sum_{i=1}^J d_i\le S$. Choose a uniform random permutation $\pi$ of $\{1,\ldots,J\}$ to reorder both rows and columns symmetrically, and keep those indices $i$ whose diagonal entry $M_{ii}$ precedes all other $d_i-1$ nonzero entries in row $i$ (meaning $\pi(i)<\pi(j)$ whenever $j\neq i$ and $M_{ij}\neq 0$). Any kept pair $i,j$ with $\pi(j)>\pi(i)$ satisfies $M_{ij}=0$, so the resulting principal submatrix of $M$ is lower triangular with nonzero diagonal entries and hence invertible. Taking the expectation over $\pi$ and applying Cauchy--Schwarz gives
\[
 \rk D\ge \sum_{i=1}^J\frac{1}{d_i}\ge \frac{J^2}{S}.
\]
Consequently,
\[
 \frac{q}{2}(pq-1-r)\le \E J\le \E\sqrt{S\rk D}\le \sqrt{\E S\cdot\E\rk D}\le 2p\sqrt{r\theta}.
\]
Dividing by $p/2$ (and using $q\le 1$) yields $q^2\le \frac{1+r}{p}+4\sqrt{r\theta}$. By AM--GM, $4\sqrt{r\theta}=2\sqrt{(2r/k)(2k\theta)}\le \frac{2r}{k}+2k\theta$. Combining this with~\eqref{eq:app-const-g} produces the unified bound
\begin{equation}\label{eq:app-unified}
 q^2\le \frac{1+r}{p}+\frac{2r}{k}+2\max(k,\,p/m)\theta.
\end{equation}

Average~\eqref{eq:app-unified} over all $k^2$ pairs $(s,t)$ with $0\le s,t<k$. Since $r(0,t)=r(s,0)=0$ and $r(s,t)\le r(k,k)=k\rho$, the sums telescope to
\[
 \sum_{0\le s,t<k}\theta = r(k,k)=k\rho,\qquad
 \sum_{0\le s,t<k}a = \sum_{t=0}^{k-1}r(k,t)\le k^2\rho,\qquad
 \sum_{0\le s,t<k}b\le k^2\rho.
\]
By Jensen's inequality applied to the convex function $u\mapsto (1-u)_+^2$, the average of $q^2$ is at least $(1-2\rho)_+^2$, whence
\[
 (1-2\rho)_+^2\le \frac{1+k\rho}{p}+2\rho+2\rho\max\!\bigl(1,\,p/(km)\bigr).
\]
Suppose for contradiction that $\rho<\frac18\min(1,km/p)$. Because $k\ge 3$ and $k/p\le \rho<1/8$, we have $p>8k\ge 24$, and hence
\[
 \frac{1+k\rho}{p}+2\rho+2\rho\max\!\bigl(1,\,p/(km)\bigr)
 <\frac{1}{24}+\frac{1}{64}+\frac{1}{4}+\frac{1}{4}=\frac{107}{192}
 <\frac{108}{192}=\frac{9}{16}<(1-2\rho)_+^2,
\]
a contradiction. This proves Lemma~\ref{lem:app-rank}.

\subsection*{Step 3: From integer minors to the Fourier norm}
Assume now that $f:G\to\Z$ is integer valued with $m\ge 1$. Subtracting a nearest integer to $\widehat f(0)$ preserves $m$ and all Fourier coefficients $\widehat f(r)$ ($r\neq 0$) while ensuring $b_0:=|\widehat f(0)|\le 1/2$. Because $f$ takes at least two distinct integer values, Fourier inversion gives $1\le |f(x)-f(y)|\le 2M^\circ(f)$, so $2M^\circ(f)\ge 1$. Write $b_r=|\widehat f(r)|$.

For any integer $\lceil p/m\rceil\le k\le p$, let $B=T[R,C]$ be the random $k\times k$ submatrix from Lemma~\ref{lem:app-rank}, and put $h=\rk B$. Fixing $h$ linearly independent rows of $B$, every $\ell$-subset of those rows contains an $\ell\times\ell$ submatrix with nonzero integer determinant, whose squared modulus is at least $1$. By the Cauchy--Binet formula,
\[
 \det(I+4BB^*)
 =\sum_{\ell=0}^k 4^\ell\sum_{|U|=|V|=\ell}|\det B[U,V]|^2
 \ge \sum_{\ell=0}^h 4^\ell\binom{h}{\ell}=5^h.
\]
On the other hand, $T$ has singular values $pb_r$, so denoting by $e_\ell$ the $\ell$th elementary symmetric polynomial, the sum of squared $\ell\times\ell$ minors of $T$ equals $p^{2\ell}e_\ell((b_r^2)_{r\in G})$. Each fixed $\ell\times\ell$ minor of $T$ is contained in $B=T[R,C]$ with probability $\bigl(\binom{k}{\ell}/\binom{p}{\ell}\bigr)^2\le (k/p)^{2\ell}$. Taking expectations gives
\[
 \E\det(I+4BB^*)
 \le \sum_{\ell=0}^k (2k)^{2\ell}e_\ell((b_r^2)_{r\in G})
 \le \prod_{r\in G}(1+4k^2 b_r^2).
\]
Applying Jensen's inequality ($\log\E 5^h\ge (\log 5)\E h$) together with Lemma~\ref{lem:app-rank} (where $km/p\ge 1$ for $k\ge\lceil p/m\rceil$), we obtain for every integer $\lceil p/m\rceil\le k\le p$,
\begin{equation}\label{eq:app-scale}
 \sum_{r\in G}\log(1+4k^2 b_r^2)\ge (\log 5)\E h\ge \frac{\log 5}{8}k.
\end{equation}

Finally, integration by parts gives $\int_0^\infty \log(1+4s^2 b^2)\,\dd s/s^2=2\pi b$ for all $b\ge 0$. Restricting the integral to $[\lceil p/m\rceil,p+1]$ and bounding $\log(1+4s^2 b_r^2)\ge \log(1+4k^2 b_r^2)$ on each interval $[k,k+1]$, \eqref{eq:app-scale} yields
\begin{align*}
 2\pi\bigl(M^\circ(f)+b_0\bigr)
 &=\int_0^\infty \frac{1}{s^2}\sum_{r\in G}\log(1+4s^2 b_r^2)\,\dd s\\
 &\ge \frac{\log 5}{8}\sum_{k=\lceil p/m\rceil}^{p}\frac{1}{k+1}
 \ge \frac{\log 5}{8}\log\frac{p+2}{\lceil p/m\rceil+1}
 \ge \frac{\log 5}{8}\log\frac{m}{3},
\end{align*}
using $\lceil p/m\rceil+1\le 3p/m$ for all $1\le m\le p$. Dividing by $2\pi$ and substituting $b_0\le 1/2$ gives the second lower bound in Theorem~\ref{thm:app-main}. If $\log(1+m)\le 35$, then $\frac{1}{70}\log(1+m)\le \frac12\le M^\circ(f)$; otherwise $\log(1+m)>35$ implies $m\ge 2$, $\log(m/3)\ge\log(1+m)-\log 6$, and $\frac{\log 5}{16\pi}>0.032$, whence
\[
 \frac{\log 5}{16\pi}\log\frac{m}{3}-\frac12
 \ge 0.032\bigl(\log(1+m)-\log 6\bigr)-\frac12
 >\frac{1}{70}\log(1+m),
\]
completing the proof of Theorem~\ref{thm:app-main}.

\end{document}